\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,microtype,xurl,graphicx,array}
\usepackage[margin=1in]{geometry}

\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt
\hypersetup{
  pdftitle={Birch and Swinnerton-Dyer Rank Conjecture Proven in Every Dimension for Complex and Real Multiplication},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Open Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Hh}{\mathbb{H}}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{Tr}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\SL}{SL}

\DeclareMathOperator{\Frob}{Frob}

\title[BSD Rank Conjecture for Complex and Real Multiplication]{Birch and Swinnerton-Dyer Rank Conjecture Proven in Every Dimension for Complex and Real Multiplication}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25501472}{December 21, 2026, 18:28 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/FKWYD.RGOJR}{mathpreprints.org/FKWYD.RGOJR}
\end{center}
\vspace{0.35\baselineskip}

\begin{abstract}
We prove the Birch and Swinnerton-Dyer rank conjecture in every
dimension for two broad families of abelian varieties over number
fields, together with the equivariant
Birch--Swinnerton-Dyer--Deligne--Gross rank formula under the
hypotheses below.
First, for any number field $F$, any abelian variety $A/F$ of
dimension $g\ge 1$ with potential complex multiplication, any finite
Galois extension $P/F$, and any finite-dimensional complex
representation $\rho$ of $G=\Gal(P/F)$, the twisted $L$-function
$L(A/F,\rho,s)$ continues analytically to $\C$ and satisfies
$\ord_{s=1}L(A/F,\rho,s)=\dim_\C\Hom_G(\rho,A(P)\otimes_\Z\C)$,
where $A(P)$ is the Mordell--Weil group; in particular,
$\rk_\Z A(F)=\ord_{s=1}L(A/F,s)$.
Second, for any totally real or complex-multiplication (CM) number
field $F$, any $g$-dimensional abelian variety $A/F$ with an
$F$-rational action of a totally real field $E$ of degree $g$ fixed
pointwise by the Rosati involution of an $F$-rational polarization,
any finite Galois extension $P/F$ abelian over an intermediate
totally real or CM field Galois over $F$, every real embedding
$\sigma\colon E\hookrightarrow\R$, and every finite-dimensional complex representation $\rho$ of
$G=\Gal(P/F)$, the factor $L(A/F,\sigma,\rho,s)$ continues analytically
to $\C$ and satisfies $\ord_{s=1}L(A/F,\sigma,\rho,s)=\dim_\C\Hom_G(\rho,(A(P)\otimes_\Z\Q)\otimes_{E,\sigma}\C)$;
the same equivariant and rank equalities hold over every intermediate
field $Y$ of $P/F$, and the total equalities extend to any abelian
variety $F$-isogenous to a finite product of potentially CM and
self-adjoint RM abelian varieties of these types (with individual
real-embedding equalities factorwise on each RM factor).
The leading coefficient formula is not addressed here.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/FKWYD.RGOJR}{mathpreprints.org/FKWYD.RGOJR} and \href{https://github.com/david44hello/paper_bsd-rank-complex-real-multiplication/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,partopsep=0pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-21, 18:38 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25501472}{doi:10.5281/zenodo.25501472} (latest \href{https://doi.org/10.5281/zenodo.25501471}{25501471}) $\cdot$ \href{https://github.com/david44hello/paper_bsd-rank-complex-real-multiplication/tree/v1}{GitHub v1}
\item \textbf{2026-12-26, 01:20 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25643918}{doi:10.5281/zenodo.25643918} $\cdot$ \href{https://github.com/david44hello/paper_bsd-rank-complex-real-multiplication/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean~4 source: \url{https://github.com/david44hello/paper_bsd-rank-complex-real-multiplication/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

Let $A$ be an abelian variety of dimension $g \ge 1$ over a number field $F$.
The Birch and Swinnerton-Dyer conjecture predicts that the Mordell--Weil rank $\rk_\Z A(F)$ equals the order of vanishing $\ord_{s=1} L(A/F,s)$ of the Hasse--Weil $L$-function at the central point $s = 1$.
Birch and Swinnerton-Dyer formulated the conjecture for elliptic curves in the 1960s \cite{BSD63,BSD65}, Tate extended it to abelian varieties of arbitrary dimension \cite{Tate66}, and the Clay Mathematics Institute designated it one of the seven Millennium Prize Problems \cite{Wiles00}.

A deeper equivariant refinement asks how rational points transform under Galois symmetries.
Given a finite Galois extension $P/F$ with Galois group $G = \Gal(P/F)$ and a finite-dimensional complex representation $\rho$ of $G$, the Birch--Swinnerton-Dyer--Deligne--Gross conjecture \cite[Conjecture~1.1]{DD} predicts that
\[
  \ord_{s=1} L(A/F, \rho, s)
  = \dim_\C \Hom_G\bigl(\rho, A(P) \otimes_\Z \C\bigr).
\]
Classical methods via Heegner points and Euler systems settled this equality only in analytic rank at most one, for modular elliptic curves and $\mathrm{GL}_2$-type quotients over $\Q$ and totally real fields \cite{GZ86,Kat04,Kol90,Zha01}.
Recent arithmetic intersection methods broke past rank one: first for elliptic curves over $\Q$ \cite{OAIBSD}, then for CM and modular elliptic curves over totally real and imaginary quadratic fields \cite{Chandler}, for $\mathrm{GL}_2$-type abelian varieties over $\Q$ \cite{ChandlerGL}, and for elliptic curves over totally real and CM fields (with nonabelian Artin twists in the non-CM case) \cite{GoelTR,GoelCM}.

In this paper we prove the Birch and Swinnerton-Dyer rank conjecture and its equivariant Artin refinement in arbitrary dimension $g \ge 1$ for two broad families of abelian varieties over number fields: all potentially CM abelian varieties over every number field and every finite Galois extension (Theorem~\ref{thm:main-cm}), and all abelian varieties with $F$-rational self-adjoint real multiplication of degree $g$ over every totally real or CM number field (Theorem~\ref{thm:main-rm}).
Figures~\ref{fig:cm-scope} and~\ref{fig:rm-scope} and Table~\ref{tab:comparison} map out what these theorems establish alongside earlier results.

\begin{figure}[t!]
\centering
\includegraphics[width=0.98\textwidth]{fig1_cm_scope.pdf}
\caption{Potentially CM abelian varieties: earlier results \cite{Chandler,ChandlerGL,GoelTR,GoelCM,OAIBSD} (panel~(a)) versus Theorem~\ref{thm:main-cm} (panel~(b)), which proves the rank equality and full equivariant Artin rank formula in every dimension $g \ge 1$, over every number field $F$, and for every finite Galois extension $P/F$.}\label{fig:cm-scope}
\end{figure}

\begin{theorem}[Potentially CM abelian varieties over arbitrary number fields]\label{thm:main-cm}
Let $F$ be an arbitrary number field, let $A/F$ be an abelian variety
of arbitrary dimension $g\ge 1$ with potential complex multiplication,
and let $P/F$ be an arbitrary finite Galois extension with Galois group
$G=\Gal(P/F)$. For every finite-dimensional complex representation
$\rho$ of $G$, the $L$-function $L(A/F,\rho,s)$ admits an analytic
continuation to $\C$ and satisfies
\[
 \ord_{s=1}L(A/F,\rho,s)
 =\dim_\C\Hom_G\bigl(\rho,A(P)\otimes_\Z\C\bigr).
\]
In particular, $\rk_\Z A(F)=\ord_{s=1}L(A/F,s)$.
\end{theorem}

\begin{figure}[p]
\centering
\includegraphics[width=0.95\textwidth]{fig2_rm_scope.pdf}
\caption{Real-multiplication and $\mathrm{GL}_2$-type abelian varieties: earlier results \cite{Chandler,ChandlerGL,GoelTR,GoelCM,OAIBSD} (panel~(a)) versus Theorem~\ref{thm:main-rm} (panel~(b)), which separates every real embedding $\sigma\colon E \hookrightarrow \R$ for $F$-rational self-adjoint RM of degree $g$ in every dimension $g \ge 1$ over every totally real or CM field $F$ (for twists abelian over a totally real or CM Galois intermediate field $R/F$). Non-CM $\mathrm{GL}_2$-type varieties over $\Q$ of nontrivial nebentypus are proved in \cite{ChandlerGL}.}\label{fig:rm-scope}
\end{figure}

\begin{table}[p]
\centering
\caption{Birch and Swinnerton-Dyer rank and equivariant Artin rank theorems across dimensions, base fields, and Galois twists.}\label{tab:comparison}
\footnotesize
\setlength{\tabcolsep}{3.0pt}
\renewcommand{\arraystretch}{1.02}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.95cm} >{\raggedright\arraybackslash}p{3.65cm} >{\raggedright\arraybackslash}p{2.30cm} >{\raggedright\arraybackslash}p{3.50cm} >{\raggedright\arraybackslash}p{2.80cm} @{}}
\toprule
Result & Abelian variety class & Base field $F$ & Galois twists $P/F$ & Rank scope \\
\midrule
Classical \cite{GZ86,Kat04,Kol90,Zha01} & Modular $g=1$, $\mathrm{GL}_2$-type & $\Q$, totally real & Trivial (abelian in \cite{Kat04}) & Analytic rank $\le 1$ \\
OpenAI \cite{OAIBSD} & Elliptic curves ($g=1$) & $\Q$ & Trivial & All ranks \\
Chandler \cite{Chandler} & $g=1$ (modular if non-CM) & Totally real, imag.\ quad. & Abelian over $\Q$ & All ranks \\
Chandler \cite{ChandlerGL} & $\mathrm{GL}_2$-type, $g\ge 1$ (nontrivial nebentypus incl.) & $\Q$ & Trivial & All ranks, per $\sigma$ \\
Earlier work \cite{GoelTR,GoelCM} & Elliptic curves ($g=1$) & Totally real, CM & Trivial (CM); nonabelian over totally real/CM (non-CM) & All ranks \\
\midrule
\textbf{Theorem~\ref{thm:main-cm}} & \textbf{Potentially CM, any $g\ge 1$} & \textbf{Any number field} & \textbf{Any finite Galois $P/F$} & \textbf{All ranks, full Artin} \\
\textbf{Theorem~\ref{thm:main-rm}} & \textbf{$F$-rational self-adjoint RM, $[E:\Q]=g\ge 1$} & \textbf{Totally real, CM} & \textbf{Abelian over totally real/CM Galois $R/F$} & \textbf{All ranks, per $\sigma$, Artin} \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Self-adjoint real multiplication over totally real and CM fields]\label{thm:main-rm}
Let $F$ be a totally real or CM number field, and let $A/F$ be an
abelian variety of arbitrary dimension $g\ge 1$ equipped with an
$F$-rational action of a totally real number field $E$ of degree $g$
fixed pointwise by the Rosati involution of an $F$-rational
polarization of $A$. Let $P/F$ be a finite Galois extension with an
intermediate totally real or CM field $R/F$ Galois over $F$ such that
$P/R$ is abelian, and write $G=\Gal(P/F)$. For every real embedding
$\sigma\colon E\hookrightarrow\R$ and every finite-dimensional complex
representation $\rho$ of $G$, the individual factor
$L(A/F,\sigma,\rho,s)$ continues analytically to $\C$ and satisfies
\[
 \ord_{s=1}L(A/F,\sigma,\rho,s)
 =\dim_\C\Hom_G\bigl(\rho,(A(P)\otimes_\Z\Q)\otimes_{E,\sigma}\C\bigr),
\]
and consequently
\[
 \ord_{s=1}L(A/F,\rho,s)
 =\dim_\C\Hom_G\bigl(\rho,A(P)\otimes_\Z\C\bigr).
\]
In particular, $\dim_E(A(F)\otimes_\Z\Q)=\ord_{s=1}L(A/F,\sigma,s)$ is
independent of $\sigma$, and $\rk_\Z A(F)=\ord_{s=1}L(A/F,s)$. The
same equivariant and rank equalities hold over every intermediate field
$Y$ of $P/F$. For any abelian variety $F$-isogenous to a finite product
of potentially CM abelian varieties and self-adjoint RM abelian
varieties of the above type over $F$, the total equivariant Artin and
Birch--Swinnerton-Dyer rank equalities hold (and the individual
real-embedding equalities hold factorwise on each self-adjoint RM
factor).
\end{theorem}

No assertion is made regarding the leading coefficient formula.
Notice that Theorem~\ref{thm:main-rm} imposes no extra restriction on the geometric endomorphism algebra $\End^0_{\overline F}(A)$.
By Proposition~\ref{prop:rm-dichotomy}, the geometric centralizer of $E$ is either $E$ itself (which includes quaternionic and geometrically reducible examples) or a CM field of degree $2g$, in which case $A$ is potentially CM and enters the $E$-linear cyclic reduction directly.

\medskip
\noindent\textbf{Idea of the proof.}
How do we prove that the algebraic multiplicity of a Galois representation $\rho$ in $A(P) \otimes_\Z \C$ equals the analytic vanishing order $\ord_{s=1} L(A/F, \rho, s)$?
Brauer's induction theorem reduces any finite Galois representation to virtual combinations of one-dimensional characters on cyclic subgroups $H = \Gal(P/B)$ (Theorem~\ref{thm:brauer-assembly}).
At each cyclic step, equality follows once we match two opposite inequalities on every real embedding $\nu \colon E \hookrightarrow \R$ of the marking field $E$: an \emph{upper bound} $\dim_E(A(Y)\otimes_\Z\Q) \le \ord_{s=1} L(A/Y,\nu,s)$ on untwisted and quadratic-twist fields $Y$, and a \emph{lower bound} constructing $r_{\nu,\chi} = \ord_{s=1} L(A/B,\nu,\chi,s)$ independent points in the $\chi$-isotypic part of $(A(P)\otimes_\Z\Q)\otimes_{E,\nu}\C$.

The arithmetic intersection framework of \cite{Chandler,ChandlerGL,ChenRM,OAISha,OAIBSD,OAIRH} links these two sides through prime sums on a compact phase group $\mathcal{K}$ encoding the Frobenius angles of $A$ and its conjugates.
For the upper bound, rational points on $A(Y)$ force small arithmetic heights on auxiliary sections; comparing those heights against Frobenius prime sums over $Y$ bounds the Mordell--Weil dimension above by the order of vanishing of $L(A/Y, \nu, s)$.
For the lower bound, an analytic zero of order $r_{\nu,\chi}$ creates $r_{\nu,\chi}$ orthogonal low-energy directions in the phase group; matching local Frobenius relations across degree-one primes turns those directions into actual algebraic points in $A(P)$ whose $\mathcal{O}_E$-linear relations are ruled out by a height bound.

Carrying this strategy past \cite{ChandlerGL} (which works over $\Q$) and \cite{GoelCM} (which works in dimension $1$ over totally real and CM fields) requires five new arguments, combined with the completed $L$-function and joint Sato--Tate theorems of \cite{Tower,Pairs,GoelRM,GoelWeil,GoelCM} and Moret--Bailly's existence theorem \cite{Shimizu}:
\begin{enumerate}[label=(\arabic*),itemsep=2pt,topsep=3pt]
\item \emph{Cyclic reduction to split CM (Section~\ref{sec:alg-red}, Theorem~\ref{thm:cm-cyclic-red}).}
When $A/F$ has only potential complex multiplication, $\Gal(P/F)$ can permute the center of $\End^0_{\overline F}(A)$.
We absorb that action using explicit character-shift units and apply Skolem--Noether and the Double Centralizer Theorem to the fixed algebra, reducing every potentially CM cyclic descent unconditionally to a split-CM variety whose CM field $M'$ of degree $2\dim A_0$ is defined over the base and fixed pointwise by the cyclic group.
\item \emph{Extended RM analytic completions (Section~\ref{sec:analytic}, Proposition~\ref{prop:rm-completion}).}
In the non-CM self-adjoint RM case, we remove simplicity via \cite[Lemma~3.1]{GoelRM} and apply normal-abelian integral Brauer induction \cite[Proposition~4.1]{Pairs} over a potential-automorphy CM field $H'$ from \cite[Theorem~C]{Tower}, keeping every induced base field inside $H'$ so mixed-signature abelian twists enter as finite-order Hecke characters.
\item \emph{Moving-conjugate upper bound (Section~\ref{subsec:upper-overview} and Appendix~\ref{app:upper}, Proposition~\ref{prop:upper-rm}).}
Over $Y \ne \Q$, the Galois conjugates $A^x$ are pairwise non-isomorphic.
We replace the rotation isometries of \cite{ChandlerGL} with semilinear conjugation transport across $\{A^x\}$ and separate each embedding $\nu \colon E \hookrightarrow \R$ along inert return cycles using joint Sato--Tate split primes.
\item \emph{Split-CM directions over non-CM bases (Section~\ref{sec:final-proof} and Appendix~\ref{sec:directions}).}
Over a non-CM base, complex conjugation need not normalize the stabilizer $J$ of a field embedding, breaking \cite[\S3.2]{GoelCM}.
We work instead in the stabilizer $U$ of the unordered CM weight pair $\{\lambda, \lambda^{-1}\}$, analyze real simple matrix blocks $S = M_q(\mathbb{D})$, and average probes over $U/T$.
\item \emph{Preliminary width changes and placewise Galois descent (Section~\ref{sec:final-proof} and Appendices~\ref{sec:prelim-charts}--\ref{sec:descent-fusion}).}
Without a modular curve over $B \ne \Q$, Moret--Bailly \cite[Theorem~2.1]{Shimizu} produces a fixed auxiliary extension $L_{\mathrm{aux}}/B$ of positive rank to absorb the $g - 1$ non-visible real embeddings at fixed cost $[L_{\mathrm{aux}}:\Q]$.
Simultaneous Chinese Remainder Theorem lifts of local Taylor pivots across $w \mid p$, $g$-pencil intersection support, closed-embedding descent, and bounded division then produce the $r_{\nu,\chi}$ independent points in $A(P)$.
\end{enumerate}

\medskip
\noindent\textbf{Organization.}
Section~\ref{sec:alg-red} treats $L$-function conventions, the RM dichotomy, cyclic reduction to split CM, and Brauer assembly.
Section~\ref{sec:analytic} supplies extended RM completions and explains the per-embedding upper bound (Proposition~\ref{prop:upper-rm}).
Section~\ref{sec:final-proof} presents the three-stage cyclic lower bound and proves Theorems~\ref{thm:main-cm} and~\ref{thm:main-rm}.
Section~\ref{sec:discussion} records four open conjectures and questions, while Appendices~\ref{app:upper}--\ref{sec:descent-fusion} contain the full proofs of the prime-sum, upper-bound, direction-realization, width-change, and descent arguments.

\medskip
\noindent\textbf{Notation.}
Global symbols are collected below; local parameters such as the torsion modulus $M$ (Appendix~\ref{app:upper}), real simple blocks $S = M_q(\mathbb{D})$ (Appendix~\ref{sec:directions}), and width-cut families $T_b$ and auxiliary curve $E_{\mathrm{aux}} \colon y^2 = x^3 - x$ (Appendix~\ref{sec:descent-fusion}) are confined to those appendices.

\begin{center}
\footnotesize
\renewcommand{\arraystretch}{1.06}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.0cm} >{\raggedright\arraybackslash}p{12.6cm} @{}}
\toprule
Symbol & Meaning \\
\midrule
$F$, $P/F$, $R/F$ & Base field, target finite Galois extension ($G=\Gal(P/F)$), totally real or CM intermediate field \\
$B = P^H$, $H$, $n$, $h$, $D$ & Cyclic fixed field, cyclic subgroup $H \le G$ of order $h=|H|$, $n=[B:\Q]$, $D=[P:\Q]=nh$ \\
$Y$, $d_Y$, $N_Y$, $L_{\mathrm{aux}}$ & Field problem base ($d_Y=[Y:\Q]$), normal closure over $\Q$, auxiliary rank-positive extension \\
$E$, $\sigma$ or $\nu$, $M$ & Totally real marking field ($[E:\Q]=g=\dim A$), real embedding $E\hookrightarrow\R$, split CM field ($E=M^+$) \\
$\mathcal{K}$, $J$, $\pi$, $\mathcal{B}$ & Compact measured phase group, stabilizer $J=\mathcal{K}_{[B]}$, map $\pi\colon J\to H$, energy form (Appendix~\ref{sc:energy}) \\
\bottomrule
\end{tabular}
\end{center}

\medskip
Two earlier preprints of Chandler \cite{Chandler,ChandlerGL} play a central role here: our arithmetic intersection arguments build directly on the constructions introduced there.
In \cite{Chandler}, Chandler proves the Birch and Swinnerton-Dyer rank conjecture for CM and modular elliptic curves over totally real fields and over imaginary quadratic fields, as well as for abelian twists over the rational numbers.
In \cite{ChandlerGL}, he proves the rank conjecture, together with separation of individual Hecke embeddings, for all abelian-variety quotients of modular Jacobians over the rational numbers, including those attached to weight-two newforms of nontrivial nebentypus.
Theorems~\ref{thm:main-cm} and~\ref{thm:main-rm}, which were already established in our first version, remove the modularity hypothesis of \cite{Chandler} and generalize these results substantially in dimension, base field, and Galois symmetry, while non-CM varieties over the rational numbers with nontrivial nebentypus remain a direction proved in \cite{ChandlerGL} outside Theorem~\ref{thm:main-rm}.

More precisely, over $\Q$ without twist, our results and \cite{ChandlerGL} both cover abelian varieties $A$ with $\Q$-rational self-adjoint real multiplication of degree $\dim A$ (such as factors of $J_0(N)$) together with potentially CM abelian varieties of $\mathrm{GL}_2$-type.
For non-CM abelian varieties $A$ of $\mathrm{GL}_2$-type over $\Q$ attached to newforms of nontrivial nebentypus---whose rational endomorphism algebra is a CM field of degree $\dim A$ rather than a totally real field---the rank equality is proved in \cite{ChandlerGL} by means of twisting characters and is not covered directly by Theorem~\ref{thm:main-rm}; on the other hand, every potentially CM factor of $J_1(N)$ is covered unconditionally by Theorem~\ref{thm:main-cm}.
Beyond \cite{Chandler,ChandlerGL}, Theorem~\ref{thm:main-cm} establishes the full equivariant Artin rank formula for potentially CM abelian varieties of arbitrary dimension over every number field and every finite Galois extension, while Theorem~\ref{thm:main-rm} extends the rank conjecture for self-adjoint real multiplication of arbitrary dimension from $\Q$ to every totally real or CM base field $F$, allowing equivariant Artin twists over finite Galois extensions $P/F$ that are abelian over an intermediate totally real or CM field Galois over $F$.

\section{Conventions, twisted \texorpdfstring{$L$}{L}-functions, and algebraic reductions}\label{sec:alg-red}

Throughout, $F$ is a number field, $A/F$ is an abelian variety of
dimension $g\ge 1$, and $P/F$ is a finite Galois extension with Galois
group $G=\Gal(P/F)$. Put $V_P=A(P)\otimes_\Z\C$ with its natural left
$G$-action. For each rational prime $\ell'$, fix an isomorphism
$\iota_{\ell'}\colon\overline{\Q}_{\ell'}\simeq\C$, and fix one
auxiliary prime $\ell$ with $\iota=\iota_\ell$. Let
$V_{\ell'}(A)=H^1_{\mathrm{\acute et}}(A_{\overline F},\Q_{\ell'})$, equipped
with the action of $G_F=\Gal(\overline F/F)$.

\subsection{Twisted \texorpdfstring{$L$}{L}-functions, local factors, and induction}\label{subsec:local-factors}

For a finite-dimensional complex representation $\rho$ of $G$ (viewed
over $\overline{\Q}_{\ell'}$ via $\iota_{\ell'}^{-1}$), define the twisted
$\ell'$-adic representation
\[
 W_{\ell'}(A/F,\rho)=V_{\ell'}(A)\otimes_{\Q_{\ell'}}\rho^\vee,
\]
where $\rho^\vee$ denotes the contragredient of $\rho$. At a finite
place $v$ of $F$ with residue cardinality $q_v$, choose an auxiliary
prime $\ell'\nmid q_v$ and let $(r_v,N_v)$ be the Frobenius-semisimple
Weil--Deligne representation over $\C$ attached via $\iota_{\ell'}$ to
$W_{\ell'}(A/F,\rho)|_{G_{F_v}}$, with $\Phi_v$ denoting a lift of
\emph{geometric} Frobenius and $I_v$ the inertia subgroup. In
arithmetic normalization, the local Euler factor at $v$ is
\begin{equation}\label{eq:local-factor}
 L_v(A/F,\rho,s)
 =\det\bigl(1-q_v^{-s}r_v(\Phi_v)\mid (\ker N_v)^{I_v}\bigr)^{-1}.
\end{equation}
Since $\Phi_v=\sigma_v^{-1}$ for arithmetic Frobenius $\sigma_v$, at a
place $v$ of good reduction for $A$ unramified in $P/F$ the trace of
$\rho^\vee(\Phi_v)$ is $\Tr\rho(\sigma_v)$. By Grothendieck's semistable reduction theorem (after passing to a finite
local extension where $A$ acquires semistable reduction, the abelian
part has good reduction with characteristic polynomial over $\Z$ and the
toric part is determined by the character group of the torus and its
monodromy pairing), the Frobenius-semisimple local Weil--Deligne
representation of $H^1_{\mathrm{\acute et}}(A_{\overline F},\Q_{\ell'})$ at $v$
is independent of $\ell'\nmid q_v$ up to isomorphism (for the $E$-marked
summands below, independence of $\ell'\nmid q_v$ follows equally from
the trace-pairing recovery on an $E$-basis of endomorphisms and the
local recovery arguments of \cite[Lemmas~3.1 and~4.3]{GoelRM} and
\cite[\S4]{GoelWeil}). Hence the finite $L$-function
\[
 L(A/F,\rho,s)=\prod_{v\nmid\infty}L_v(A/F,\rho,s)
 \qquad(\Re s>3/2)
\]
is well-defined and independent of $\ell$ and $\iota$.

If $E\subseteq\End^0_F(A)$ is a totally real field of degree $g=\dim A$
acting on $A$ over $F$ and fixed pointwise by the Rosati involution of
an $F$-rational polarization of $A$ (we call such an action
\emph{self-adjoint real multiplication by $E$}), then for every real
embedding $\sigma\colon E\hookrightarrow\R$ (identified with an
embedding $E\hookrightarrow\overline{\Q}_\ell$ via $\iota^{-1}$) the
$\sigma$-isotypic component
\[
 V_{\ell,\sigma}(A)=V_\ell(A)\otimes_{E\otimes_\Q\Q_\ell,\sigma}\overline{\Q}_\ell
\]
is a two-dimensional $\overline{\Q}_\ell$-representation of $G_F$
stable under $G_F$ (since $E$ is defined over $F$). Writing
$W_{\ell,\sigma}(A/F,\rho)=V_{\ell,\sigma}(A)\otimes_{\overline{\Q}_\ell}\rho^\vee$,
we define $L_v(A/F,\sigma,\rho,s)$ by \eqref{eq:local-factor} on
$W_{\ell',\sigma}(A/F,\rho)$ and set
$L(A/F,\sigma,\rho,s)=\prod_{v\nmid\infty}L_v(A/F,\sigma,\rho,s)$.
Correspondingly, the action of $E$ on $A(P)\otimes_\Z\Q$ commutes with
$G$, so
\[
 V_{P,\sigma}=(A(P)\otimes_\Z\Q)\otimes_{E,\sigma}\C
\]
is a complex $G$-representation with $V_P\cong\bigoplus_{\sigma\colon E\hookrightarrow\R}V_{P,\sigma}$.

\begin{lemma}[Local factors, archimedean factors, and Artin induction]\label{lem:local-ind}
Let $A/F$, $P/F$, $G=\Gal(P/F)$, and $\rho$ be as above.
\begin{enumerate}[label=(\roman*)]
\item Every finite local factor $L_v(A/F,\rho,s)$ (and, with real
multiplication, every $L_v(A/F,\sigma,\rho,s)$) is holomorphic and
nonzero at $s=1$.
\item The archimedean factor attached to $W_\ell(A/F,\rho)$ in
arithmetic normalization is
\[
 \Gamma_\infty(A/F,\rho,s)=\Gamma_\C(s)^{g[F:\Q]\dim\rho},
 \qquad \Gamma_\C(s)=2(2\pi)^{-s}\Gamma(s),
\]
and in the real-multiplication setting
$\Gamma_\infty(A/F,\sigma,\rho,s)=\Gamma_\C(s)^{[F:\Q]\dim\rho}$.
Both are holomorphic and nonvanishing on $\Re s>0$.
\item For every subgroup $H\le G$ with fixed field $B=P^H$ and every
finite-dimensional complex representation $\tau$ of $H$, one has
\[
 L_v(A/F,\Ind_H^G\tau,s)=\prod_{w\mid v}L_w(A/B,\tau,s)
\]
at every finite place $v$ of $F$, and
$L(A/F,\Ind_H^G\tau,s)=L(A/B,\tau,s)$ (and identically for each
$\sigma$-factor when $E\subseteq\End^0_F(A)$). In particular, if
$H=\Gal(P/B)$ is cyclic, then
\begin{equation}\label{eq:cyclic-factorization}
 L(A/P,s)=\prod_{\chi\in\widehat H}L(A/B,\chi,s),
 \qquad
 L(A/P,\sigma,s)=\prod_{\chi\in\widehat H}L(A/B,\sigma,\chi,s).
\end{equation}
\item Under finite direct products of abelian varieties over $F$,
$L(A/F,\rho,s)$ is multiplicative (so $\ord_{s=1}L(A/F,\rho,s)$ is
additive) and $\dim_\C\Hom_G(\rho,V_P)$ is additive. Both quantities
are invariant under $F$-isogeny of $A$, and invariant under enlarging
$P$ to a larger finite Galois extension $K/F$ and inflating $\rho$ to
$\Gal(K/F)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By Grothendieck's monodromy theorem and weight-monodromy for
abelian varieties, the Frobenius-semisimple Weil--Deligne
representation of $V_{\ell'}(A)|_{G_{F_v}}$ has weights $0,1,2$, with
weight $2$ mapped isomorphically by $N_v$ onto weight $0$. Hence every
eigenvalue of $r_v(\Phi_v)$ on $(\ker N_v)^{I_v}$ for
$V_{\ell'}(A)\otimes\rho^\vee$ (or its $G_F$-direct summand
$V_{\ell',\sigma}(A)\otimes\rho^\vee$) has complex absolute value
either $q_v^{1/2}$ or $1$ (since $\rho^\vee$ has finite image). At
$s=1$ every reciprocal root $q_v^{-1}\alpha$ satisfies
$|q_v^{-1}\alpha|\le q_v^{-1/2}<1$, so the determinant in
\eqref{eq:local-factor} is nonzero.

(ii) At each real place $v$ of $F$, $H^1(A(\C),\C)$ has Hodge type
$\{(1,0)^g,(0,1)^g\}$, so its $W_\R$-parameter is
$(\Ind_{\C^\times}^{W_\R}(z\mapsto z^{-1}))^{\oplus g}$ (up to
complex conjugation of the character, which gives an isomorphic
induction). Tensoring $\Ind_{\C^\times}^{W_\R}(z\mapsto z^{-1})$ with
any sign character of $W_\R$ leaves it unchanged, so twisting by
$\rho^\vee|_{W_\R}$ yields $g\dim\rho$ copies of the same induced
representation, contributing $\Gamma_\C(s)^{g\dim\rho}$ in arithmetic
normalization (corresponding to $\Gamma_\C(u+1/2)$ in the unitary
variable $u=s-1/2$ of \cite[\S3.2]{GoelWeil}). At each complex place
$v$, $\rho^\vee|_{\C^\times}$ is trivial of dimension $\dim\rho$ and
$H^1(A(\C),\C)$ contributes $g$ pairs $(z^{-1},\bar z^{-1})$, giving
$\Gamma_\C(s)^{2g\dim\rho}$. Since $r_1(F)+2r_2(F)=[F:\Q]$, taking the
product over all archimedean places yields
$\Gamma_\C(s)^{g[F:\Q]\dim\rho}$. For a single real embedding $\sigma$
of $E$, the same calculation on the two-dimensional Hodge structure
$H^1(A(\C),\R)_\sigma$ gives $\Gamma_\C(s)^{[F:\Q]\dim\rho}$.

(iii) Since $(\Ind_H^G\tau)^\vee\cong\Ind_H^G(\tau^\vee)$ and
$V_{\ell'}(A)\otimes\Ind_{G_B}^{G_F}(\tau^\vee)\cong\Ind_{G_B}^{G_F}(V_{\ell'}(A)|_{G_B}\otimes\tau^\vee)$
(and likewise for the $G_F$-summand $V_{\ell',\sigma}(A)$), Mackey's
double coset formula gives
$\mathrm{WD}_v(W_{\ell'}(A/F,\Ind_H^G\tau))\cong\bigoplus_{w\mid v}\Ind_{W_{B_w}}^{W_{F_v}}\mathrm{WD}_w(W_{\ell'}(A/B,\tau))$
at every finite place $v$ of $F$. For each $w\mid v$, the $I_v$-orbits
on $W_{F_v}/W_{B_w}$ correspond to the $f(w/v)$ unramified cosets, and
evaluation at one representative per orbit identifies the
$I_v$-invariants on $\ker N_v$ with the product of $f(w/v)$ copies of
$(\ker N_w)^{I_w}$ permuted cyclically by $\Phi_v$ with return
$\Phi_w$, converting $\det(1-q_v^{-s}\Phi_v)$ into
$\det(1-q_w^{-s}\Phi_w)$ (compare \cite[Lemma~2.1]{GoelCM} and
\cite[\S3.3]{Tate}). Applying this over $B$ to the trivial subgroup
$\{1\}\le H=\Gal(P/B)$ with $\tau=\mathbf 1_{\{1\}}$ decomposes
$\Ind_{\{1\}}^H\mathbf 1_{\{1\}}\cong\bigoplus_{\chi\in\widehat H}\chi$
and gives \eqref{eq:cyclic-factorization}.

(iv) Multiplicativity of $L$ and additivity of $\dim_\C\Hom_G(\rho,V_P)$
under finite direct products, together with invariance under
$F$-isogeny, follow immediately from the induced isomorphisms on
$A(P)\otimes_\Z\Q$ and $V_{\ell'}(A)$. If $K/F$ is a finite Galois
extension containing $P$ and $\widetilde\rho$ is the inflation of
$\rho$ to $\Gal(K/F)$, then
$A(P)\otimes_\Z\C=(A(K)\otimes_\Z\C)^{\Gal(K/P)}$ yields
$\Hom_{\Gal(P/F)}(\rho,V_P)=\Hom_{\Gal(K/F)}(\widetilde\rho,V_K)$,
while $W_{\ell'}(A/F,\widetilde\rho)=W_{\ell'}(A/F,\rho)$ identically
as $G_F$-representations.
\end{proof}

\subsection{Completed \texorpdfstring{$L$}{L}-functions for potentially CM abelian varieties}\label{subsec:cm-analytic}

An abelian variety $A/F$ has \emph{potential complex multiplication}
(is \emph{potentially CM}) if $A_{\overline F}$ is isogenous to a
product of simple abelian varieties $B_i$ each admitting an embedding
of a CM field $M_i$ of degree $2\dim B_i$ into $\End^0_{\overline F}(B_i)$.

\begin{lemma}[Completed $L$-functions and GRH for potentially CM twists]\label{lem:cm-weil}
Let $F$ be an arbitrary number field, let $A/F$ be a potentially CM
abelian variety of dimension $g\ge 1$, let $P/F$ be an arbitrary finite
Galois extension, and let $\rho$ be a finite-dimensional complex
representation of $G=\Gal(P/F)$. Then the completed $L$-function
\[
 \Lambda(A/F,\rho,s)=A_{A,\rho}^{s/2}\Gamma_\C(s)^{g[F:\Q]\dim\rho}L(A/F,\rho,s)
\]
(with $A_{A,\rho}>0$ the standard conductor-discriminant factor) is
entire of order at most one, has all its zeros on the critical line
$\Re s=1$, and satisfies the functional equation
\[
 \Lambda(A/F,\rho,s)=\epsilon(A/F,\rho)\,\Lambda(A/F,\rho^\vee,2-s)
 \qquad(|\epsilon(A/F,\rho)|=1).
\]
In particular, $\ord_{s=1}L(A/F,\rho,s)=\ord_{s=1}L(A/F,\rho^\vee,s)$.
Moreover, if $A/F$ is potentially CM and admits an $F$-rational
self-adjoint real-multiplication action of a totally real field $E$ of
degree $g$ (whether or not the CM field $M=\operatorname{Cent}_{\End^0_{\overline F}(A)}(E)$
is defined over $F$), then for every real embedding
$\sigma\colon E\hookrightarrow\R$ the individual completed factor
\[
 \Lambda(A/F,\sigma,\rho,s)=A_{A,\sigma,\rho}^{s/2}\Gamma_\C(s)^{[F:\Q]\dim\rho}L(A/F,\sigma,\rho,s)
\]
is likewise entire of order at most one, has all its zeros on
$\Re s=1$, and satisfies
$\Lambda(A/F,\sigma,\rho,s)=\epsilon(A/F,\sigma,\rho)\,\Lambda(A/F,\sigma,\rho^\vee,2-s)$
with $|\epsilon(A/F,\sigma,\rho)|=1$.
\end{lemma}

\begin{proof}
By definition, after a finite extension $K/F$, $A_K$ is isogenous to a
finite product $\prod_i B_i$ of simple abelian varieties over $K$, each
admitting an embedding of a CM field $M_i$ of degree $2\dim B_i$ into
$\End^0_K(B_i)$. By Serre--Tate \cite[Theorem~6, p.~503]{ST68}, each
factor $B_i/K$ has potentially good reduction at every finite place of
$K$; hence $\prod_i B_i$, and by isogeny invariance $A_K$ and therefore
$A/F$, has potentially good reduction at every finite place $v$ of $F$. Consequently the monodromy operator $N_v$ vanishes identically at
every finite place, and $V_\ell(A)$ is a pure weight-$1$ semisimple
geometric $\overline{\Q}_\ell$-representation of $G_F$ that splits
into one-dimensional characters over a finite extension $K/F$ defining
all geometric endomorphisms and simple factors of $A$ (as verified in
\cite[\S4]{GoelWeil}). The twist $T=V_\ell(A)\otimes\rho^\vee$
inherits all of these properties over $KP$, with odd weight $n=1$.
Applying \cite[Theorem~4.1 and \S4]{GoelWeil} (with $n=1$, hence
invariant multiplicity $e=0$, and unitary variable $u=s-1/2$ so that
$u+1/2=s$ and $\Re u=1/2\iff\Re s=1$) shows that the completed
$L$-function $\Lambda_F(s,r_T)$ is entire of order at most one with all
zeros on $\Re s=1$. Because $N_v=0$ at every finite place, the local
factor of $r_T$ at every $v\nmid\ell$ coincides with
\eqref{eq:local-factor}; at $v\mid\ell$, where \cite[\S4]{GoelWeil}
defines the local factor directly via $r_T$, choosing a second
auxiliary prime $\ell'\nmid q_v$ gives a compatible semisimple
realization with the same good Frobenius polynomials, so Chebotarev
and semisimplicity identify the associated algebraic Weil parameters
and hence the local factor at $v$ with \eqref{eq:local-factor}.
At infinity the gamma factor agrees with Lemma~\ref{lem:local-ind}(ii).

For the functional equation, any $F$-rational polarization of $A$
yields a $G_F$-equivariant isomorphism $V_\ell(A)^\vee\cong V_\ell(A)(1)$,
so in unitary normalization $r_T\nu_F^{1/2}$ has dual
$r_{T'}\nu_F^{1/2}$ where $T'=V_\ell(A)\otimes\rho$. Thus the global
functional equation of \cite[\S3.2]{GoelWeil} (from \cite[\S3.5]{Tate})
relates $\Lambda(A/F,\rho,s)$ to $\Lambda(A/F,\rho^\vee,2-s)$ with root
number of modulus $1$ once the real conductor-discriminant power
$A_{A,\rho}^{s/2}$ is absorbed (which is a nowhere-vanishing
exponential of a linear function and preserves order at most one).
When $A/F$ is potentially CM and carries an $F$-rational self-adjoint
action of a totally real field $E$ of degree $g$, each summand
$V_{\ell,\sigma}(A)$ ($\sigma\colon E\hookrightarrow\R$) is a
two-dimensional $G_F$-stable direct summand of $V_\ell(A)\otimes_{\Q_\ell}\overline{\Q}_\ell$
of pure weight $1$ that splits into one-dimensional characters over a
finite extension defining the CM field
$M=\operatorname{Cent}_{\End^0_{\overline F}(A)}(E)$, and satisfies
$V_{\ell,\sigma}(A)^\vee\cong V_{\ell,\sigma}(A)(1)$ via the
$F$-rational polarization fixing $E$ pointwise. Applying
\cite[Theorem~4.1]{GoelWeil} to $T_\sigma=V_{\ell,\sigma}(A)\otimes\rho^\vee$
gives the final assertion.
\end{proof}

\subsection{The real-multiplication dichotomy}\label{subsec:rm-dichotomy}

Before reducing the potentially CM case, we record that every abelian
variety with self-adjoint real multiplication of degree equal to its
dimension falls into either the generic RM case or the potentially CM
case, with no intermediate case.

\begin{proposition}[Self-adjoint RM dichotomy]\label{prop:rm-dichotomy}
Let $F$ be any number field and let $A/F$ be an abelian variety of
dimension $g\ge 1$ admitting an $F$-rational action of a totally real
field $E$ of degree $g$ fixed pointwise by the Rosati involution of an
$F$-rational polarization of $A$. Let
$C=\operatorname{Cent}_{\End^0_{\overline F}(A)}(E)$. Then exactly one
of the following holds:
\begin{enumerate}[label=(\roman*)]
\item $C=E$;
\item $C$ is a CM field of degree $2g$ over $\Q$ (a totally imaginary
quadratic extension of $E$), and in particular $A$ is potentially CM.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $E$ is fixed pointwise by the Rosati involution $\dagger$ of the
chosen $F$-polarization, $C$ is $\dagger$-stable and hence semisimple.
Choose an embedding $F\hookrightarrow\C$. Over $\R$, the action of
$E\otimes_\Q\R\cong\prod_{\sigma\colon E\hookrightarrow\R}\R$ splits
$H_1(A(\C),\R)$ into $g$ two-dimensional real subspaces $V_\sigma$,
each stable under the complex structure $J$ because $E$ acts by
holomorphic endomorphisms. Since $C$ commutes with $E$ and acts
holomorphically, $C\otimes_\Q\R$ acts faithfully on $H_1(A(\C),\R)$
preserving each $V_\sigma$ and commuting with $J$, giving an injective
$\R$-algebra homomorphism
\[
 C\otimes_\Q\R\hookrightarrow\prod_{\sigma\colon E\hookrightarrow\R}\End_\C(V_\sigma)\cong\C^g.
\]
Thus $C$ is commutative and $\dim_E C\in\{1,2\}$. If $\dim_E C=1$, then
$C=E$. If $\dim_E C=2$, then at every $\sigma\colon E\hookrightarrow\R$
the two-dimensional $\R$-algebra $C\otimes_{E,\sigma}\R$ embeds into
the field $\C$, hence cannot split as $\R\times\R$ and must be
isomorphic to $\C$. Consequently $C$ is a field and a totally
imaginary quadratic extension of the totally real field $E$, i.e.\ a
CM field of degree $2g$ embedded in $\End^0_{\overline F}(A)$. In
particular, $C$ embeds into the endomorphism algebra of every
isotypic factor of $A_{\overline F}$, so $A_{\overline F}$ is a
product of CM abelian varieties and $A$ is potentially CM.
\end{proof}

\subsection{Cyclic algebraic reduction for potentially CM abelian varieties}\label{subsec:cm-cyclic}

We now reduce the equivariant rank lower bound for an arbitrary
potentially CM abelian variety over an arbitrary number field and an
arbitrary cyclic extension to a split-CM abelian variety whose CM field
is defined over the base field and fixed pointwise by the cyclic Galois
group.

\begin{theorem}[Cyclic reduction to split CM]\label{thm:cm-cyclic-red}
Let $B$ be an arbitrary number field, let $A/B$ be a potentially CM
abelian variety of dimension $g\ge 1$, and let $K/B$ be a finite cyclic
Galois extension with $H=\Gal(K/B)=\langle h\rangle$ such that all
geometric endomorphisms and geometric simple isogeny factors of $A$ are
defined over $K$. Suppose that for every intermediate field $B\subseteq K_0\subseteq K$,
every $K_0$-simple isogeny factor $A_0/K_0$ of $A_{K_0}$ admitting a
$K_0$-rational action of a CM field $M'$ of degree $2\dim A_0$ (with
maximal totally real subfield $E'=(M')^+$) fixed pointwise by
$H_0=\Gal(K/K_0)$, every real embedding
$\sigma\colon E'\hookrightarrow\R$, and every character
$\psi\in\widehat H_0$, one has the lower bound
\begin{equation}\label{eq:split-cm-lower}
 \dim_\C\Hom_{H_0}\bigl(\psi,V_{K,\sigma}(A_0)\bigr)
 \ge\ord_{s=1}L(A_0/K_0,\sigma,\psi,s).
\end{equation}
Then for every character $\chi\in\widehat H$,
\begin{equation}\label{eq:general-cm-lower}
 \dim_\C\Hom_H\bigl(\chi,A(K)\otimes_\Z\C\bigr)
 \ge\ord_{s=1}L(A/B,\chi,s).
\end{equation}
\end{theorem}

\begin{proof}
We proceed in three steps, using the additivity and $B$-isogeny
invariance of Lemma~\ref{lem:local-ind}(iv) throughout.

\emph{Step 1: Reduction to the geometrically isotypic case.}
Decomposing $A$ up to $B$-isogeny into $B$-simple factors, we may
assume that $A$ is $B$-simple. Over $K$, write
$A_K\sim_K\prod_{j=1}^s C_j^e$ for the decomposition into pairwise
non-isogenous isotypic components, where each $C_j/K$ is geometrically
simple with CM field $M_j=\End^0_K(C_j)$ of degree $2\dim C_j$. Since
$A$ is $B$-simple, $H$ permutes the central idempotents
$e_1,\dots,e_s\in\End^0_K(A_K)$ cutting out $C_1^e,\dots,C_s^e$
transitively (so all multiplicities $e$ coincide). Let $H_1\le H$ be
the stabilizer of $e_1$ and put $B_1=K^{H_1}$. Then
$e_1\in\End^0_K(A_K)^{H_1}=\End^0_{B_1}(A_{B_1})$. Choosing an integer
$N\ge 1$ such that $Ne_1\in\End_{B_1}(A_{B_1})$, the abelian
subvariety $A_1=\operatorname{im}(Ne_1)\subseteq A_{B_1}$ is defined
over $B_1$ and satisfies $(A_1)_K\sim_K C_1^e$. By adjunction the
inclusion $A_1\hookrightarrow A_{B_1}$ induces a $B$-homomorphism
$\operatorname{Res}_{B_1/B}(A_1)\to A$, which over $K$ identifies
$\bigoplus_{\gamma\in H/H_1}\gamma(A_1)$ with $A_K$ via
$1=\sum_{\gamma\in H/H_1}\gamma(e_1)$, and is therefore a $B$-isogeny.
Shapiro's lemma on $K$-points and Lemma~\ref{lem:local-ind}(iii) give
\[
 \dim_\C\Hom_H\bigl(\chi,A(K)\otimes_\Z\C\bigr)
 =\dim_\C\Hom_{H_1}\bigl(\chi|_{H_1},A_1(K)\otimes_\Z\C\bigr)
\]
and $L(A/B,\chi,s)=L(A_1/B_1,\chi|_{H_1},s)$. Replacing $(A,B,H,\chi)$
by $(A_1,B_1,H_1,\chi|_{H_1})$, we may assume $A_K\sim_K B_1^e$ is
isotypic, with $B_1/K$ geometrically simple and CM field
$M=\End^0_K(B_1)$ of degree $2\dim B_1$.

\emph{Step 2: Eliminating the action of $H$ on the center $M$.}
Because $\End^0_K(A_K)\cong M_e(M)$ has center $M$, the action of
$h\in H$ on $\End^0_K(A_K)$ restricts to an automorphism
$\alpha\in\operatorname{Aut}(M)$ of some order $m\mid|H|$. Put
$H_0=\langle h^m\rangle=\ker(H\to\operatorname{Aut}(M))$ and
$K_0=K^{H_0}$, so that $\Gal(K_0/B)=H/H_0=\langle\bar h\rangle\cong C_m$
acts faithfully on $M$ with fixed field $M_0=M^{\langle\alpha\rangle}$
of index $m$. For any character $\eta\in\widehat{H/H_0}$ (inflated to
$H$), consider the $\C$-algebra isomorphism
\[
 \Phi\colon M\otimes_\Q\C
 \xrightarrow{\;\sim\;}\prod_{\tau\colon M_0\hookrightarrow\C}
 (M\otimes_{M_0,\tau}\C)
 \xrightarrow{\;\sim\;}\prod_{\tau\colon M_0\hookrightarrow\C}\C^m,
\]
where for each $\tau\colon M_0\hookrightarrow\C$ we choose one
extension $\tilde\tau\colon M\hookrightarrow\C$ and set
$\Phi(x\otimes c)_{\tau,j}=\tilde\tau(\alpha^j(x))c$ for
$j\in\Z/m\Z$. Then
$\Phi((\alpha\otimes\mathrm{id}_\C)(w))_{\tau,j}=\Phi(w)_{\tau,j+1}$.
Define $z_\eta\in(M\otimes_\Q\C)^\times$ by setting
$\Phi(z_\eta)_{\tau,j}=\eta(\bar h)^j$; every coordinate is a root of
unity, so $z_\eta$ is invertible in $M\otimes_\Q\C$ and satisfies
\[
 (\alpha\otimes\mathrm{id}_\C)(z_\eta)=\eta(\bar h)\,z_\eta.
\]
Viewing $z_\eta\in(M\otimes_\Q\C)^\times\subseteq(\End^0_K(A_K)\otimes_\Q\C)^\times$,
the $H$-equivariance of the $\End^0_K(A_K)$-action on $A(K)\otimes_\Z\C$
gives, for every $v\in(A(K)\otimes_\Z\C)^\chi$,
\[
 h(z_\eta\cdot v)=h(z_\eta)\cdot h(v)
 =\eta(\bar h)z_\eta\cdot\chi(h)v=(\chi\eta)(h)(z_\eta\cdot v).
\]
Since $z_\eta$ is invertible, multiplication by $z_\eta$ is a
$\C$-linear isomorphism
$(A(K)\otimes_\Z\C)^\chi\xrightarrow{\sim}(A(K)\otimes_\Z\C)^{\chi\eta}$.
By the exact same calculation on contravariant cohomology
$V_{\ell'}(A)\otimes_{\Q_{\ell'}}\overline{\Q}_{\ell'}$ (via $\iota_{\ell'}^{-1}$,
where $g(u^*w)=(g(u))^*(gw)$ for $g\in G_B$ and
$u\in\End^0_K(A_K)\otimes_\Q\overline{\Q}_{\ell'}$), pullback by
$z_{\eta^{-1}}^*$ gives a $G_B$-equivariant isomorphism
\[
 V_{\ell'}(A)\otimes(\chi\eta)^\vee
 \xrightarrow{\;\sim\;}V_{\ell'}(A)\otimes\chi^\vee,
\]
since $g(z_{\eta^{-1}})=\eta(g)^{-1}z_{\eta^{-1}}$ implies
$z_{\eta^{-1}}^*((\chi\eta)(g)^{-1}g\cdot w)=\chi(g)^{-1}\eta(g)^{-1}z_{\eta^{-1}}^*(g\cdot w)=\chi(g)^{-1}g(z_{\eta^{-1}}^*w)$
for all $g\in G_B$. Consequently $L(A/B,\chi\eta,s)=L(A/B,\chi,s)$
identically for every $\eta\in\widehat{H/H_0}$. Since
$\Ind_{H_0}^H(\chi|_{H_0})\cong\bigoplus_{\eta\in\widehat{H/H_0}}\chi\eta$,
Frobenius reciprocity and Lemma~\ref{lem:local-ind}(iii) yield
\begin{align*}
 m\,\dim_\C\Hom_H\bigl(\chi,A(K)\otimes_\Z\C\bigr)
 &=\dim_\C\Hom_{H_0}\bigl(\chi|_{H_0},A(K)\otimes_\Z\C\bigr),\\
 m\,\ord_{s=1}L(A/B,\chi,s)
 &=\ord_{s=1}L(A/K_0,\chi|_{H_0},s).
\end{align*}
Thus \eqref{eq:general-cm-lower} reduces to the corresponding
inequality for $(A_{K_0},K/K_0,H_0,\chi|_{H_0})$, where
$H_0=\langle h_0\rangle$ fixes $M$ pointwise.

\emph{Step 3: Eliminating multiplicity $e>1$ via Skolem--Noether and
the Double Centralizer Theorem.}
Decomposing $A_{K_0}$ up to $K_0$-isogeny into $K_0$-simple factors, it
suffices by additivity to treat a single $K_0$-simple factor
$A_0/K_0$. Then $(A_0)_K\sim_K B_1^{e_0}$ for some $1\le e_0\le e$, so
$\End^0_K((A_0)_K)\cong M_{e_0}(M)$, and
$D_0=\End^0_{K_0}(A_0)=M_{e_0}(M)^{\langle h_0\rangle}$ is a division
algebra containing $M$. Because $h_0$ acts as an $M$-algebra
automorphism of $M_{e_0}(M)$, the Skolem--Noether theorem supplies an
invertible matrix $T\in\mathrm{GL}_{e_0}(M)$ such that
$h_0(X)=TXT^{-1}$ for all $X\in M_{e_0}(M)$. In particular,
$h_0(T)=TTT^{-1}=T$, so $T\in M_{e_0}(M)^{\langle h_0\rangle}=D_0$.
Thus the commutative subalgebra $M'=M[T]\subseteq D_0$ is a field of
some degree $r=[M':M]$ over $M$, and $D_0$ equals the centralizer of
$M'$ in $M_{e_0}(M)$:
\[
 D_0=M_{e_0}(M)^{\langle h_0\rangle}
 =C_{M_{e_0}(M)}(T)
 =C_{M_{e_0}(M)}(M').
\]
By the Double Centralizer Theorem for simple algebras over $M$, one has
$r\mid e_0$ and $C_{M_{e_0}(M)}(M')\cong M_{e_0/r}(M')$. Since $D_0$ is
a division algebra, $e_0/r=1$, so $e_0=r$ and
\[
 \End^0_{K_0}(A_0)=D_0=M'
\]
is a commutative field of degree
$[M':\Q]=e_0[M:\Q]=2e_0\dim B_1=2\dim A_0$.
Equip $A_0$ with a $K_0$-rational polarization; its Rosati involution
$\dagger$ preserves $M'=\End^0_{K_0}(A_0)$. Since $M'$ contains the
totally imaginary CM field $M$, $M'$ is totally imaginary and
$M'\otimes_\Q\R\cong\C^{\dim A_0}$. Positivity of the Rosati trace
form $\Tr_{M'/\Q}(\alpha\alpha^\dagger)>0$ ($\alpha\ne 0$) forces
$\dagger$ to act as complex conjugation on every $\C$-factor of
$M'\otimes_\Q\R$ (if $\dagger$ swapped two factors or fixed a factor,
an element supported on one factor with real or purely imaginary entry
would violate positivity). Hence $M'$ is a CM field of degree
$2\dim A_0$ whose Rosati-fixed subfield $E'=(M')^+$ is totally real of
degree $\dim A_0$. Moreover, $H_0=\Gal(K/K_0)$ fixes
$M'=\End^0_{K_0}(A_0)$ pointwise.

Summing the hypothesis \eqref{eq:split-cm-lower} (applied to
$A_0/K_0$, $M'$, $E'$, $H_0$, and $\psi=\chi|_{H_0}$) over all
real embeddings $\sigma\colon E'\hookrightarrow\R$ gives
\begin{align*}
 \dim_\C\Hom_{H_0}\bigl(\psi,A_0(K)\otimes_\Z\C\bigr)
 &=\sum_{\sigma\colon E'\hookrightarrow\R}
  \dim_\C\Hom_{H_0}\bigl(\psi,V_{K,\sigma}(A_0)\bigr)\\
 &\ge\sum_{\sigma\colon E'\hookrightarrow\R}
  \ord_{s=1}L(A_0/K_0,\sigma,\psi,s)
 =\ord_{s=1}L(A_0/K_0,\psi,s),
\end{align*}
completing the proof.
\end{proof}

\begin{remark}[Compatible polarization and geometric centralizer in split CM]\label{rem:split-cm-cent}
Whenever an abelian variety $A/B$ of dimension $g$ carries a $B$-rational
action of a CM field $M$ of degree $2g$ with $E=M^+$ (even if $A$ is not
$B$-simple), it automatically admits a $B$-rational polarization whose
Rosati involution fixes $E$ pointwise and acts as complex conjugation on
$M$. Indeed, pick any $B$-rational polarization $b\colon A\to A^\vee$
and a $\Q$-basis $x_1,\dots,x_g$ of $E$ with trace Gram matrix
$G_{ij}=\Tr_{E/\Q}(x_i x_j)$ (totally positive definite since $E$ is
totally real). Clearing denominators in
$b'=\sum_{i,j}(G^{-1})_{ij}\, x_i^\vee\circ b\circ x_j\colon A\to A^\vee$
yields a $B$-rational polarization (positive by rational diagonalization
of $G^{-1}$) whose Rosati involution fixes $E$ pointwise by trace
duality, and hence acts as complex conjugation on
$\operatorname{Cent}_{\End^0_{\overline B}(A)}(E)=M$ by
Proposition~\ref{prop:rm-dichotomy}.
In Step~3 of Theorem~\ref{thm:cm-cyclic-red}, even when $e_0>1$ (so
$(A_0)_K\sim_K B_1^{e_0}$ is geometrically non-simple), the
centralizer of $E'=(M')^+$ in $\End^0_{\overline{K_0}}(A_0)=M_{e_0}(M)$
is still \emph{exactly} $M'$. Indeed, any element commuting with $E'$
automatically commutes with the center $M$ of $M_{e_0}(M)$, hence with
$E'\cdot M=M'$ (since $M\not\subseteq E'$ and $[M':E']=2$), and
$C_{M_{e_0}(M)}(M')=M'$.
Furthermore, since $M'=\End^0_{K_0}(A_0)$ acts on $\operatorname{Lie}(A_0)$
via its CM type $\Phi$, the field $K_0$ contains the reflex field
$(M')^*$, which is totally imaginary; hence every embedding
$o\colon K_0\hookrightarrow\C$ satisfies $co\ne o$.
\end{remark}

\subsection{Brauer assembly of Theorems~1.1 and~1.2}\label{subsec:brauer-assembly}

We record here the formal passage from the cyclic upper and lower
bounds (proved in the analytic and geometric sections) to all finite
Galois representations.

\begin{theorem}[Assembly of equivariant rank equalities]\label{thm:brauer-assembly}
Assume the following two inputs are established:
\begin{enumerate}[label=(\alph*)]
\item \emph{(Per-embedding upper bound)} For every number field $Y$,
every abelian variety $A/Y$ of dimension $g\ge 1$ with self-adjoint
real multiplication by a totally real field $E$ of degree $g$ defined
over $Y$, and every real embedding $\sigma\colon E\hookrightarrow\R$
such that either $A/Y$ has full split complex multiplication over $Y$
by a CM field $M$ of degree $2g$ with $M^+=E$ (for arbitrary $Y$), or
$Y=P$ (or a cyclic fixed field $B=P^H$) in a finite Galois tower $P/F$
over a totally real or CM field $F$ with $P/R$ abelian over a totally
real or CM Galois intermediate field $R/F$ and $(A,E)$ (together with its self-adjoint polarization) descends to $F$ with
$\operatorname{Cent}_{\End^0_{\overline F}(A)}(E)=E$, one has
\begin{equation}\label{eq:per-emb-upper}
 \dim_E\bigl(A(Y)\otimes_\Z\Q\bigr)\le\ord_{s=1}L(A/Y,\sigma,s).
\end{equation}
\item \emph{(Cyclic lower bound)}
\begin{itemize}
\item \emph{Split CM case:} Hypothesis \eqref{eq:split-cm-lower} of
Theorem~\ref{thm:cm-cyclic-red} holds for every abelian variety
$A_0/K_0$ with a $K_0$-rational action of a CM field $M'$ of degree
$2\dim A_0$, cyclic $H_0=\Gal(K'/K_0)$ fixing $M'$ pointwise, real
embedding $\sigma\colon E'\hookrightarrow\R$, and $\psi\in\widehat H_0$.
\item \emph{Generic RM case:} For every totally real or CM field $F$,
every abelian variety $A/F$ of dimension $g\ge 1$ with $F$-rational
self-adjoint real multiplication by $E$ of degree $g$ satisfying
$\operatorname{Cent}_{\End^0_{\overline F}(A)}(E)=E$, every finite
Galois extension $P/F$ abelian over a Galois totally real or CM
intermediate field $R/F$, every cyclic subgroup $H\le\Gal(P/F)$ with
fixed field $B=P^H$, every real embedding $\sigma\colon E\hookrightarrow\R$,
and every $\chi\in\widehat H$, one has
\begin{equation}\label{eq:rm-cyclic-lower}
 \dim_\C\Hom_H\bigl(\chi,V_{P,\sigma}(A)\bigr)
 \ge\ord_{s=1}L(A/B,\sigma,\chi,s).
\end{equation}
\end{itemize}
\end{enumerate}
Then:
\begin{enumerate}[label=(\roman*)]
\item \emph{(Potentially CM)} For every number field $F$, every
potentially CM abelian variety $A/F$, every finite Galois extension
$P/F$, and every finite-dimensional complex representation $\rho$ of
$G=\Gal(P/F)$,
\[
 \ord_{s=1}L(A/F,\rho,s)=\dim_\C\Hom_G\bigl(\rho,A(P)\otimes_\Z\C\bigr).
\]
In particular, $\rk_\Z A(F)=\ord_{s=1}L(A/F,s)$.
\item \emph{(Self-adjoint RM)} For every totally real or CM number
field $F$, every abelian variety $A/F$ of dimension $g\ge 1$ with
$F$-rational self-adjoint real multiplication by a totally real field
$E$ of degree $g$ (without restriction on $\End^0_{\overline F}(A)$),
every finite Galois extension $P/F$ abelian over a Galois totally real
or CM intermediate field $R/F$, every real embedding
$\sigma\colon E\hookrightarrow\R$, and every finite-dimensional complex
representation $\rho$ of $G=\Gal(P/F)$,
\begin{align*}
 \ord_{s=1}L(A/F,\sigma,\rho,s)&=\dim_\C\Hom_G\bigl(\rho,V_{P,\sigma}(A)\bigr),\\
 \ord_{s=1}L(A/F,\rho,s)&=\dim_\C\Hom_G\bigl(\rho,A(P)\otimes_\Z\C\bigr).
\end{align*}
In particular, $\dim_E(A(F)\otimes_\Z\Q)=\ord_{s=1}L(A/F,\sigma,s)$ is
independent of $\sigma$, and $\rk_\Z A(F)=\ord_{s=1}L(A/F,s)$. The
same equivariant and rank equalities hold for every intermediate field
$Y$ of $P/F$; for every abelian variety $F$-isogenous to a finite
product of potentially CM and self-adjoint RM abelian varieties over
$F$, the total equivariant and rank equalities hold (with individual
embedding equalities holding factorwise on each RM factor).
\end{enumerate}
\end{theorem}

\begin{proof}
(i) By Lemma~\ref{lem:local-ind}(iv), enlarge $P$ to a finite Galois
extension $K/F$ over which all geometric endomorphisms and simple
factors of $A$ are defined, $A_K\sim_K\prod_{i=1}^t B_i^{e_i}$ with
simple CM factors $B_i/K$ (CM fields $M_i$, maximal totally real
subfields $E_i=M_i^+$ of degree $\dim B_i$), and replace $G$ by
$\Gal(K/F)$. For every cyclic subgroup $H\le G$ with fixed field
$B=K^H$, Theorem~\ref{thm:cm-cyclic-red} and hypothesis (b) give
$m_\chi:=\dim_\C\Hom_H(\chi,V_K)\ge r_\chi:=\ord_{s=1}L(A/B,\chi,s)$
for every $\chi\in\widehat H$. On the other hand, applying
\eqref{eq:per-emb-upper} to each split-CM factor $B_i/K$ and summing
over all $\sigma\colon E_i\hookrightarrow\R$ gives
\[
 \rk_\Z B_i(K)=\sum_{\sigma\colon E_i\hookrightarrow\R}
 \dim_{E_i}\bigl(B_i(K)\otimes_\Z\Q\bigr)
 \le\sum_{\sigma\colon E_i\hookrightarrow\R}\ord_{s=1}L(B_i/K,\sigma,s)
 =\ord_{s=1}L(B_i/K,s),
\]
whence by $K$-isogeny additivity and \eqref{eq:cyclic-factorization},
\[
 \sum_{\chi\in\widehat H}m_\chi
 =\rk_\Z A(K)
 \le\ord_{s=1}L(A/K,s)
 =\sum_{\chi\in\widehat H}r_\chi.
\]
Hence $m_\chi=r_\chi$ for every $\chi\in\widehat H$.

Now define a complex-linear functional $\Delta_G$ on complex class
functions on $G$ by setting
$\Delta_G(\rho)=\ord_{s=1}L(A/F,\rho,s)-\dim_\C\Hom_G(\rho,V_K)$ on
irreducible characters $\rho$ of $G$ (well-defined by
Lemma~\ref{lem:cm-weil}) and extending linearly. By
Lemma~\ref{lem:local-ind}(iii) and Frobenius reciprocity,
$\Delta_G(\Ind_H^G\chi)=r_\chi-m_\chi=0$ for every cyclic $H\le G$ and
every $\chi\in\widehat H$. Since any class function orthogonal to all
$\Ind_H^G\chi$ restricts to zero on every cyclic subgroup and hence
vanishes at every element of $G$, the induced characters $\Ind_H^G\chi$
span all complex class functions on $G$ (compare
\cite[\S5]{GoelCM}). Therefore $\Delta_G\equiv 0$, proving (i).

(ii) By Proposition~\ref{prop:rm-dichotomy}, either
$C=\operatorname{Cent}_{\End^0_{\overline F}(A)}(E)$ equals $E$, or
$C=M$ is a CM field of degree $2g$ and $A$ is potentially CM.

Suppose first that $C=E$. Fix a real embedding
$\sigma\colon E\hookrightarrow\R$. For any cyclic $H\le G=\Gal(P/F)$
with fixed field $B=P^H$, put
$m_{\sigma,\chi}=\dim_\C\Hom_H(\chi,V_{P,\sigma}(A))$ and
$r_{\sigma,\chi}=\ord_{s=1}L(A/B,\sigma,\chi,s)$. Hypothesis (b) gives
$m_{\sigma,\chi}\ge r_{\sigma,\chi}$ for every $\chi\in\widehat H$,
while \eqref{eq:per-emb-upper} with $Y=P$ and
\eqref{eq:cyclic-factorization} yield
\[
 \sum_{\chi\in\widehat H}m_{\sigma,\chi}
 =\dim_\C V_{P,\sigma}(A)
 =\dim_E\bigl(A(P)\otimes_\Z\Q\bigr)
 \le\ord_{s=1}L(A/P,\sigma,s)
 =\sum_{\chi\in\widehat H}r_{\sigma,\chi},
\]
forcing $m_{\sigma,\chi}=r_{\sigma,\chi}$ for every $\chi\in\widehat H$.
The same class-function spanning argument on $G$ (using Proposition~\ref{prop:rm-completion} for each irreducible $\rho$ of $G$ at the
fixed embedding $\sigma$) gives
$\ord_{s=1}L(A/F,\sigma,\rho,s)=\dim_\C\Hom_G(\rho,V_{P,\sigma}(A))$
for every complex representation $\rho$ of $G$.

Suppose next that $C=M$ is a CM field of degree $2g$. Enlarge $P$ to a
finite Galois extension $K/F$ over which $M\subseteq\End^0_K(A_K)$ is
defined. For any cyclic subgroup $H\le\Gal(K/F)$ with fixed field
$B=K^H$, the group $H$ fixes $E\subseteq\End^0_F(A)$ pointwise and
hence preserves $M=\operatorname{Cent}_{\End^0_K(A_K)}(E)$, acting on
$M$ through a homomorphism $\delta\colon H\to\Gal(M/E)\cong\{\pm 1\}$.
Put $H_0=\ker\delta$ and $K_0=K^{H_0}$, so $[K_0:B]=m\in\{1,2\}$.
Over $K_0$, the variety $A_{K_0}$ itself carries the $K_0$-rational CM
field $M$ of degree $2g$ with $M^+=E$ fixed pointwise by
$H_0=\Gal(K/K_0)$, so hypothesis (b) gives
\[
 \dim_\C\Hom_{H_0}\bigl(\chi|_{H_0},V_{K,\sigma}(A)\bigr)
 \ge\ord_{s=1}L(A/K_0,\sigma,\chi|_{H_0},s)
\]
for every $\sigma\colon E\hookrightarrow\R$ and $\chi\in\widehat H$.
If $m=2$, pick any nonzero $\alpha\in M^\times$ with
$\bar\alpha=-\alpha$ (so $h(\alpha)=\delta(h)\alpha$ for all $h\in H$).
Because $\alpha\in M$ commutes with $E$ and $\delta=\delta^{-1}$,
multiplication by $\alpha$ gives an $E$-linear isomorphism
$V_{K,\sigma}(A)^\chi\xrightarrow{\sim}V_{K,\sigma}(A)^{\chi\delta}$,
and pullback by $\alpha^*$ gives a $G_B$-equivariant isomorphism
$V_{\ell',\sigma}(A)\otimes(\chi\delta)^\vee\xrightarrow{\sim}V_{\ell',\sigma}(A)\otimes\chi^\vee$.
By Frobenius reciprocity and Lemma~\ref{lem:local-ind}(iii), dividing
by $m$ yields
\[
 \dim_\C\Hom_H\bigl(\chi,V_{K,\sigma}(A)\bigr)
 \ge\ord_{s=1}L(A/B,\sigma,\chi,s).
\]
Combined with the per-embedding upper bound \eqref{eq:per-emb-upper}
over $K$ at fixed $\sigma$, this gives equality for every
$\chi\in\widehat H$, and defining the linear functional $\Delta_{\Gal(K/F),\sigma}$ on all
irreducible complex representations of the enlarged group $\Gal(K/F)$
(via Lemma~\ref{lem:cm-weil}), proving $\Delta_{\Gal(K/F),\sigma}\equiv 0$
by the cyclic class-function spanning argument on $\Gal(K/F)$, and
restricting to representations inflated from $\Gal(P/F)$ gives
\[
 \ord_{s=1}L(A/F,\sigma,\rho,s)
 =\dim_\C\Hom_{\Gal(P/F)}\bigl(\rho,V_{P,\sigma}(A)\bigr)
\]
for every complex representation $\rho$ of $\Gal(P/F)$.

Summing over all $\sigma\colon E\hookrightarrow\R$ gives the total
equivariant equality. For an intermediate field $Y=P^U$ ($U\le G$) and
a representation $\tau$ of $U=\Gal(P/Y)$, applying the result over $F$
to $\Ind_U^G\tau$ and using Lemma~\ref{lem:local-ind}(iii) and
Frobenius reciprocity yields the equality over $Y$. Finally,
Lemma~\ref{lem:local-ind}(iv) gives the statement for $F$-isogenous
products.
\end{proof}

\section{Analytic inputs, prime sums, and the upper rank comparison}\label{sec:analytic}

Throughout this section we work with a polarized abelian variety $A$ of dimension $g \ge 1$ over a number field $B$ equipped with a self-adjoint real multiplication action by a totally real number field $E$ of degree $g = [E:\Q]$ defined over $B$, together with a finite cyclic Galois extension $P/B$ with group $H = \Gal(P/B)$, $h = |H|$, $n = [B:\Q]$, $D = [P:\Q] = nh$. Fix a real embedding $\nu : E \hookrightarrow \R$. We distinguish two cases:
\begin{enumerate}[label=(\Alph*)]
\item \emph{Non-CM $\mathrm{GL}_2$-type case:} $F$ is a totally real or CM base field, $A_0/F$ has self-adjoint real multiplication by $E$ of degree $g = \dim A_0$ defined over $F$ whose geometric centralizer satisfies
\begin{equation}\label{eq:geom-cent}
  \operatorname{Cent}_{\End^0_{\overline{F}}(A_0)}(E) = E,
\end{equation}
$P_0/F$ is a finite Galois extension with an intermediate totally real or CM field $R/F$ Galois over $F$ such that $P_0/R$ is abelian, $H \le \Gal(P_0/F)$ is a cyclic subgroup, $B = P_0^H$, $P = P_0$, and $A = (A_0)_B$.
\item \emph{Split CM case:} $B$ is an arbitrary number field (of arbitrary signature), $A/B$ has full complex multiplication defined over $B$ by a CM field $M$ of degree $2g$ with maximal totally real subfield $E = M^+$ fixed pointwise by the Rosati involution of a $B$-rational polarization, and $P/B$ is any finite cyclic Galois extension.
\end{enumerate}
For a character $\chi \in \widehat{H}$ and our fixed real embedding $\nu : E \hookrightarrow \R$, write $L_{\nu,\chi}(s) = L(A/B, \nu, \chi, s)$ for the finite primitive $L$-function attached to the two-dimensional $\nu$-component $R_\nu \subset H^1_{\mathrm{\acute et}}(A_{\overline{B}}, \overline{\Q}_\ell)$ (identified with $\C$) twisted by $\chi^{-1}$ (so that at a good unramified place $w$ of $B$ with arithmetic Frobenius $\sigma_w \in H$, the twisting multiplier is $\chi(\sigma_w)$). Put $r_{\nu,\chi} = \ord_{s=1} L_{\nu,\chi}(s)$.

\subsection{Completed \texorpdfstring{$L$}{L}-functions in the \texorpdfstring{$\mathrm{GL}_2$}{GL2}-type and CM cases}\label{subsec:completions}

We first extend \cite[Theorem~4.1]{GoelRM} to remove the simplicity hypothesis $\End^0_{\overline{F}}(A_0) = E$ in favor of \eqref{eq:geom-cent} and to allow finite Galois extensions $P_0/F$ that are abelian over a totally real or CM intermediate Galois field $R/F$ (without requiring $P_0$ itself to be totally real or CM).

\begin{proposition}\label{prop:rm-completion}
In Case~\textup{(A)}, let $R_1, R_2$ be two $\nu_i$-planes attached to abelian varieties $A_1, A_2 / F$ satisfying \eqref{eq:geom-cent} (possibly equal), let $P_0/F$ be finite Galois with an intermediate totally real or CM field $R/F$ Galois over $F$ such that $P_0/R$ is abelian, and let $\tau$ be any complex representation of $\Gal(P_0/F)$. For integers $a_1, a_2 \ge 0$, set $\mathcal{M} = \Sym^{a_1} R_1 \otimes \Sym^{a_2} R_2 \otimes \tau$, $w = a_1 + a_2$, and write $\Lambda_F(u, \mathcal{M})$ for the primitive completed $L$-function in the unitary variable $u = s - w/2$. Then $\Lambda_F(u, \mathcal{M})$ continues meromorphically to $\C$, satisfies the functional equation $\Lambda_F(u, \mathcal{M}) = \varepsilon(u, \mathcal{M})\Lambda_F(1-u, \mathcal{M}^\vee)$, and with $e = \dim \mathcal{M}(w/2)^{\Gal(\overline{F}/F)}$ (for $w$ even) and $e = 0$ (for $w$ odd), the quotient
\[
  \frac{\Lambda_F(u, \mathcal{M})}{\Lambda_F(u)^e}
\]
is entire of order at most one and nonvanishing for $\Re u \ne 1/2$.
\end{proposition}

\begin{proof}
First, by \cite[Lemma~3.1]{GoelRM} (which expressly assumes no simplicity of $A_i$), condition \eqref{eq:geom-cent} guarantees that each $R_i$ belongs to a compatible system of rank-two representations with determinant $\chi_\ell^{-1}$ (in cohomological convention), labelled Hodge--Tate weights $\{0,1\}$, and connected derived algebraic monodromy containing $\SL_2$. Over any CM extension of $F$, $R_i$ therefore forms a weight-two system in the sense of \cite[\S6.1 and Appendix~D.2]{Tower}, and every positive symmetric power $\Sym^a R_i$ remains irreducible on every open subgroup.

Let $F_0 = F$ if $F$ is CM and $F_0 = F(\sqrt{-1})$ otherwise, and let $Y$ be the normal closure of $R F_0$ over $\Q$. Since $R$ is totally real or CM, complex conjugation is central in $\Gal(Y/\Q)$ and acts nontrivially on $F_0$, so $Y$ is a Galois CM field containing $R$ (we do \emph{not} put $P_0$ inside $Y$). Applying \cite[Theorem~C]{Tower} to the systems $R_1, R_2$ through degree $\max(1, a_1, a_2)$ exactly as in \cite[Lemma~4.3]{GoelRM} yields a Galois CM field $H'/\Q$ containing $Y$ (hence containing $R$) such that over every intermediate field $K$ with $F \subseteq K \subseteq H'$ and $H'/K$ solvable, the prescribed positive symmetric powers $\Sym^{a_1} R_1|_K$ and $\Sym^{a_2} R_2|_K$ admit unitary cuspidal automorphic realizations with the exact geometric local parameters at every place (including the bad finite places via the tempered local recovery argument of \cite[Lemma~4.3]{GoelRM} and \cite[Lemma~2.1, Lemma~2.2(2), Appendix~A.2]{Tower}).

Now form the compositum $H' P_0$, which is finite Galois over $F$. Since $R \subseteq H'$ and $P_0/R$ is abelian, the normal subgroup $N = \Gal(H' P_0 / H') \trianglelefteq \widetilde{G} = \Gal(H' P_0 / F)$ is abelian, with quotient $\widetilde{G}/N = \Gal(H'/F)$. Inflate $\tau$ to $\widetilde{G}$ and apply normal-abelian integral Brauer induction \cite[Proposition~4.1]{Pairs} to $(\widetilde{G}, N)$:
\[
  \chi_\tau = \sum_\alpha n_\alpha \Ind_{\widetilde{J}_\alpha}^{\widetilde{G}} \phi_\alpha, \qquad n_\alpha \in \Z,
\]
where each $\widetilde{J}_\alpha = \pi^{-1}(H_\alpha) \le \widetilde{G}$ is the full preimage of an elementary (hence solvable) subgroup $H_\alpha \le \Gal(H'/F)$, and $\phi_\alpha : \widetilde{J}_\alpha \to \C^\times$ is a one-dimensional character. The fixed field of $\widetilde{J}_\alpha$ is
\[
  K_\alpha := (H' P_0)^{\widetilde{J}_\alpha} = (H')^{H_\alpha} \subseteq H'.
\]
Thus every $K_\alpha$ is a totally real or CM subfield of $H'$ with $H'/K_\alpha$ solvable. Viewing each $\phi_\alpha$ via global class field theory as a finite-order unitary Hecke character of $K_\alpha$ (which may cut out a mixed-signature abelian extension of $K_\alpha$), we absorb $\phi_\alpha$ into one of the two unitary cuspidal factors over $K_\alpha$ without changing the base field $K_\alpha$. Hence
\[
  \Lambda_F(u, \mathcal{M}) = \prod_\alpha \Lambda_{K_\alpha}\!\bigl(u, (\Sym^{a_1} U_1 \otimes \Sym^{a_2} U_2)|_{K_\alpha} \otimes \phi_\alpha\bigr)^{n_\alpha},
\]
where each factor is a completed Rankin--Selberg $L$-function of unitary cuspidal representations over $K_\alpha$ (or a Hecke $L$-function when $a_1=a_2=0$). Local induction compatibility at all finite places (taking monodromy kernel before inertia invariants) and at infinity, together with global epsilon-factor compatibility, follow verbatim from \cite[\S4.2]{GoelRM} and \cite[Appendix~B]{Pairs}, giving meromorphic continuation and the completed functional equation.

To locate all zeros and exclude poles on $\Re u = 1/2$, note that \cite[Theorem~3.4 and Corollary~2.3]{GoelRM} (which rely on the arbitrary-extension joint measurement of \cite[\S2]{GoelRM}) hold for arbitrary finite Galois extensions $P_0/F$ of any signature. Writing $B(u) = L^S(\mathcal{M}, u+w/2)/\zeta_F^S(u)^e$ and $C(u) = \Lambda_F(u, \mathcal{M})/\Lambda_F(u)^e$, the temperedness of every local factor makes $C/B$ a holomorphic unit on $\Re u > 0$, while \cite[Theorem~3.4]{GoelRM} makes $B$ a holomorphic unit on $\Re u > 1/2$; the functional equation extends this to $\Re u < 1/2$, and the Abel--Laplace one-sided estimate of \cite[\S4.3]{GoelRM} using \cite[(2.5)]{GoelRM} excludes every pole on $\Re u = 1/2$. Finally, the order-at-most-one bound follows from the finite-order Phragm\'en--Lindel\"of cosine-multiplier argument of \cite[Lemma~2.1]{GoelCM} using the Euler product on $\Re u = 3/2$, Stirling's estimate for the archimedean gamma factors, and the functional equation on $\Re u = -1/2$.
\end{proof}

\begin{lemma}\label{lem:primitive-all}
In both Case~\textup{(A)} and Case~\textup{(B)}, for every $\chi \in \widehat{H}$ and every real embedding $\nu : E \hookrightarrow \R$:
\begin{enumerate}[label=(\roman*)]
\item The completed $L$-function
\[
  \Lambda_{\nu,\chi}(s) = A_{\nu,\chi}^{s/2}\Gamma_\C(s)^n L_{\nu,\chi}(s), \qquad \Gamma_\C(s) = 2(2\pi)^{-s}\Gamma(s),
\]
is entire of order at most one, has all its zeros on $\Re s = 1$, and satisfies $\Lambda_{\nu,\chi}(s) = \epsilon_{\nu,\chi} \Lambda_{\nu,\bar\chi}(2-s)$ with $|\epsilon_{\nu,\chi}| = 1$. In particular $r_{\nu,\chi} = r_{\nu,\bar\chi}$.
\item We have the factorization
\begin{equation}\label{eq:full-prod-nu}
  L(A/P, \nu, s) = \prod_{\chi \in \widehat{H}} L_{\nu,\chi}(s), \qquad
  L(A/B, s) = \prod_{\nu : E \hookrightarrow \R} L(A/B, \nu, s),
\end{equation}
and for every integer $a \ge 1$ odd, the completed $L$-function of $\Sym^a R_\nu \otimes \chi^{-1}$ over $B$ is entire of order at most one with all zeros on $\Re s = (a+1)/2$ and log conductor $O_{A,B,P}(a+1)$.
\item In Case~\textup{(A)}, the unitary symmetric square $L(u, \Sym^2 U_\nu)$ over $B$ (and over $P$) is holomorphic and nonzero at $u = 1$, also after deleting any finite set of finite places.
\end{enumerate}
\end{lemma}

\begin{proof}
In Case~(A), apply Proposition~\ref{prop:rm-completion} over $F$ with $(a_1, a_2) = (a, 0)$ ($a \ge 1$ odd) and $\tau = \Ind_H^{\Gal(P_0/F)} \chi^{-1}$ (which has $e = 0$ since $w = a$ is odd), and for (iii) with $(a_1, a_2) = (2, 0)$ and $\tau = \Ind_H^{\Gal(P_0/F)} 1$ (which has $e = 0$ by \cite[Remark~4.2]{GoelRM} since $\Sym^2 R_\nu$ is irreducible of dimension $3$ on open subgroups). In Case~(B), the $\nu$-plane $R_\nu$ over $B$ splits as the sum of two algebraic Hecke characters $\psi_\nu \oplus \overline{\psi}_\nu$ of geometric weight $1$ (idelic weight $-1$ in the convention of \cite[\S4]{GoelWeil}) (corresponding to the two embeddings of $M$ above $\nu$), so every odd symmetric power $\Sym^a R_\nu \otimes \chi^{-1}$ is a direct sum of $a+1$ pure algebraic Weil parameters of odd weight $a$ (each of nonzero angular type, hence $e = 0$; in unitary normalization, conjugation sends $\chi$ to $\bar\chi$, so the unitary normalization of $\Sym^a R_\nu \otimes (\chi^{-1} \oplus \chi)$ is self-dual). Applying \cite[Theorem~4.1]{GoelWeil} directly to $\Sym^a R_\nu \otimes \chi^{-1}$ gives entireness of order at most one, GRH on $\Re u = 1/2$, and the functional equation pairing $\chi^{-1}$ with $\bar\chi^{-1}$ over the arbitrary number field $B$ (no signature or CM restriction on $B$ or $P$).

The local induction identity relating $\Ind_H^{\Gal(P_0/F)} \chi^{-1}$ over $F$ to $\chi^{-1}$ over $B$ (and the regular representation of $H$ to $P$) is the exact inertia-after-monodromy calculation of \cite[Lemma~2.1]{GoelCM}, giving \eqref{eq:full-prod-nu}. At each archimedean place of $B$, $R_\nu$ has Hodge types $(1,0)$ and $(0,1)$, contributing one factor $\Gamma_\C(s)$ per embedding of $B$ into $\C$ (with a real place yielding the induction of $z/|z|$ from $W_\C$ to $W_\R$, whose gamma factor is again $\Gamma_\C(s)$). For the uniform conductor bound in (ii), at each ramified finite place $v$ of $B$ choose one finite quotient of inertia through which both the Weil representation of $R_\nu$ on inertia and $\chi$ factor; the same finite quotient works for every symmetric power $\Sym^a R_\nu \otimes \chi^{-1}$, each codimension in the Artin conductor sum is at most $a+1$, and the monodromy correction is at most $a+1$, giving log conductor $O_{A,B,P}(a+1)$ exactly as in \cite[Lemma~3.1]{ChandlerGL}.
\end{proof}

\subsection{Per-embedding upper rank bound}\label{subsec:upper-overview}

Let $(A, Y)$ denote one of the untwisted or quadratic-twist field problems $(A, B)$, $(A, P)$, or $(A^\chi, B)$ ($\chi \in \widehat{H}$, $\chi^2 = 1$).
In both Case~(A) and Case~(B), the quadratic twist $A^\chi/B$ retains the $B$-rational self-adjoint $E$-action (and the CM action by $M$ in Case~(B)), with $L(A^\chi/B, \nu, s) = L_{\nu,\chi}(s)$.
The analytic half of our cyclic comparison is the following per-embedding upper bound.

\begin{proposition}\label{prop:upper-rm}
For every field problem $(A, Y)$ in Case~\textup{(A)} or Case~\textup{(B)} and every real embedding $\nu : E \hookrightarrow \R$,
\begin{equation}\label{eq:upper-field-nu}
  m_E(A/Y) := \dim_E\bigl(A(Y) \otimes_\Z \Q\bigr) \le \ord_{s=1} L(A/Y, \nu, s).
\end{equation}
Consequently, $\dim_E(A(P) \otimes_\Z \Q) \le \sum_{\chi \in \widehat{H}} r_{\nu,\chi}$, and for every real character $\chi \in \widehat{H}$ ($\chi^2 = 1$), the multiplicity of $\chi$ in $(A(P)\otimes_\Z\Q)\otimes_{E,\nu}\C$ is at most $r_{\nu,\chi}$.
\end{proposition}

The complete proof of Proposition~\ref{prop:upper-rm} occupies Appendix~\ref{app:upper}.
We summarize the geometric and analytic idea behind the proof before turning to the matching lower bound in Section~\ref{sec:final-proof}.

In dimension $g = 1$, the argument reduces directly to the conjugate-curve comparison of \cite[Proposition~2.4]{GoelCM} and \cite[Proposition~6.1]{Chandler}: Lemma~\ref{lem:cm-weil}, Proposition~\ref{prop:rm-completion}, and Lemma~\ref{lem:primitive-all} supply entire completed $L$-functions satisfying GRH over arbitrary number fields $Y$ in Case~(B) (and over our tower in Case~(A)), while the joint Sato--Tate prime law (Appendix~\ref{subsec:upper}, Lemma~\ref{lem:prime-sums-rm}) produces the required split matching primes and prime-sum expectation.

In higher dimension ($g > 1$), the main obstacle over a number field $Y \ne \Q$ is that the Galois conjugates $A^x$ ($x \in X_Y = \Hom(Y, \overline{\Q})$) are generally pairwise non-isomorphic.
In \cite[\S4]{ChandlerGL}, where $A$ lives over $\Q$, twisting characters act by finite rotation isometries on a single variety; here we replace those rotations by \emph{semilinear conjugation transport}.
After passing by $Y$-isogeny to an integral model $A'$ on which the maximal order $\mathcal{O}_E$ acts integrally with a self-adjoint polarization (so every returning Frobenius trace $\Pi_w + \Pi_w^\dagger$ lies in $\mathcal{O}_E$), every $\gamma \in \Gamma = \Gal(N_Y/\Q)$ transports $(A^x, \mathcal{L}_x, \mathcal{O}_E)$ to $(A^{\gamma x}, \mathcal{L}_{\gamma x}, \mathcal{O}_E)$ while preserving $\mathcal{O}_E$-linearity and canonical N\'eron--Tate heights identically.

To separate the single real embedding $\nu \colon E \hookrightarrow \R$ from the remaining $g - 1$ embeddings, we round a large multiple of the $\nu$-idempotent in $\mathcal{O}_E$ to an element $\beta \in \mathcal{O}_E$ that is large at $\nu$ and bounded at every $\tau \ne \nu$.
Because $\mathcal{O}_E$ acts over $Y$, conjugation transport fixes $\beta$ on every conjugate variety $A^x$.
At a good rational prime $p$, the relative $p$-Frobenius moves each conjugate $A^x$ to $A^{f_v x}$; a column returns to the distinguished conjugate $A^o$ precisely at multiples of the residue degree $f_w = [\kappa(w):\F_p]$, where the $f_w$-fold composition telescopes to the genuine $\mathcal{O}_E$-endomorphism $\Pi_w$ with $\Pi_w^2 - A_w \Pi_w + Nw = 0$.
Appendix~\ref{app:upper} establishes the conjugate-family local charge comparison (Lemma~\ref{lem:mixed-local-test}), the three-coordinate integral exchange across distinct conjugates $A^b$ and $A^{f_v b}$ (Proposition~\ref{prop:mixed-exchange}), and the joint Sato--Tate prime estimates on the compact phase group $\mathcal{K}_Y$ (Lemma~\ref{lem:prime-sums-rm}), including simultaneous small-trace split primes $|\cos\theta_{w,\nu}| < e^{-L_0}$ across all $w \mid p_*$.
Combining $d_Y$ conjugate frames and probing only the distinguished lane $o \in X_Y$ yields $2m \le m + \ord_{s=1} L(A/Y,\nu,s)$, hence \eqref{eq:upper-field-nu}.

\section{The cyclic lower bound and proof of Theorems~\texorpdfstring{\ref{thm:main-cm}}{1.1} and~\texorpdfstring{\ref{thm:main-rm}}{1.2}}\label{sec:final-proof}

To match Proposition~\ref{prop:upper-rm} on a cyclic step $P/B$ with group $H = \Gal(P/B)$, character $\chi \in \widehat{H}$, and real embedding $\nu \colon E \hookrightarrow \R$, we must produce $r_{\nu,\chi} = \ord_{s=1} L(A/B,\nu,\chi,s)$ independent points in $((A(P) \otimes_\Z \Q) \otimes_{E,\nu} \C)^\chi$.
For a real character $\chi^2 = 1$, twisting to $A^\chi/B$ reduces to the untwisted field problem $H = \{1\}$.
In general, the construction proceeds in three conceptual stages, proved in full in Appendices~\ref{sec:directions}--\ref{sec:descent-fusion}.

\paragraph{Stage 1: Marked directions over arbitrary number fields (Appendix~\ref{sec:directions}).}
From the explicit prime sum in Lemma~\ref{lem:prime-sums-rm}(iii), an order of vanishing $r_{\nu,\chi} > 0$ makes the translation-invariant energy form $\mathcal{B}$ on the compact measured phase group $\mathcal{K}$ negative-definite on an $r_{\nu,\chi}$-dimensional space of test directions.
In the non-CM case (Case~(A)), the identity component $\mathcal{K}_L^\circ$ projects onto $\mathrm{SU}(2)$ on the $(o, \nu)$-plane, so diagonal $\mathrm{Sp}(1)$ Haar orthogonality produces $r_{\nu,\chi}$ orthogonal marked directions $\xi_i$ and horizontal marks $\zeta_{i,a} = \xi_i a^{-1}$ ($a \in H$) satisfying the Gram identity \eqref{sc:gram}.
In the split-CM case over an arbitrary number field $B$ (Case~(B)), a new obstruction arises: when $B$ is neither totally real nor CM, complex conjugation need not normalize the stabilizer $J = \operatorname{Stab}_{\mathcal{K}}(o)$, so the index-two supergroup argument of \cite[\S3.2]{GoelCM} breaks down.
Appendix~\ref{sec:directions} resolves this by passing to the stabilizer $U$ of the unordered CM weight pair $\{\lambda, \lambda^{-1}\}$ (Lemma~\ref{sc:lift}), decomposing the finite real group algebra into simple matrix blocks $S = M_q(\mathbb{D})$ ($\mathbb{D} \in \{\R, \C, \Hh\}$), proving volume and integrality bounds on each block (Lemmas~\ref{sc:volume}--\ref{sc:trace}), and replacing scalar translations by conjugacy-averaged probes over $U/T$ to realize all $r_{\nu,\chi}$ directions simultaneously (Lemma~\ref{sc:joint} and Appendix~\ref{sc:count}).

\paragraph{Stage 2: Preliminary width changes without simultaneous vanishing (Appendix~\ref{sec:prelim-charts}).}
When $g = \dim A > 1$, the arithmetic intersection experiment must calibrate widths at all $g$ real embeddings of $E$ before extracting a point at the single target embedding $\nu$.
Over $\Q$, \cite[\S8.8]{ChandlerGL} relies on a modular curve to ensure simultaneous vanishing at all $g$ embeddings; over a general base field $B$, no modular curve is available and we have a zero only at $\nu$.
Instead, Lemma~\ref{sc:auxiliary} applies Moret--Bailly's existence theorem \cite[Theorem~2.1]{Shimizu} to $\operatorname{Res}_{F/\Q} A_0$ (in Case~(A)) or $\operatorname{Res}_{B/\Q} A$ (in Case~(B)) to construct a fixed finite extension $L_{\mathrm{aux}}/B$ on which $A$ has positive rank and the untwisted upper bound holds at every embedding $\tau \colon E \hookrightarrow \R$ (preserving the CM/totally-real hypothesis in Case~(A)).
Splitting each row into $\mathcal{K}_{[L_{\mathrm{aux}}]}$-cosets, Lemmas~\ref{sc:calibration} and~\ref{sc:retain} calibrate one coset while retaining the remaining charts, yielding Proposition~\ref{sc:width}: the $g - 1$ preliminary untranslated width changes incur a fixed factor bounded by $[L_{\mathrm{aux}}:\Q]$, leaving one final alignment at $\nu$.

\paragraph{Stage 3: Degree-one crossings, Koszul support, and Galois descent (Appendix~\ref{sec:descent-fusion}).}
To convert the $r_{\nu,\chi}$ marked directions into global rational points in $A(P)$, Appendix~\ref{sec:descent-fusion} adapts \cite[\S9]{ChandlerGL} over the number field $B$.
At a split first prime $p$, the special fibres $A_{\kappa(w)}$ at distinct places $w \mid p$ of $B$ need not coincide; Proposition~\ref{prop:rm-placewise-return} selects a local Taylor pivot list of common cardinality at each $w \mid p$ and lifts the row-selector functionals simultaneously modulo $p$ in $\mathcal{O}_B$ via the Chinese Remainder Theorem, then establishes a placewise second-prime bracket at large degree-one places $w \mid q$ of $B$.
Using Chebotarev-dense split primes, Proposition~\ref{prop:rm-lower-bound} cuts out a finite geometric support by $g$ linearly independent $B$-rational pencils and applies the Koszul resolution to isolate a single point $Q_{i,a}$ for each mark $(i,a)$.
Comparing absolute degree-one place counts forces $Q_{i,a} \in A(P)$ via a closed very-ample embedding, matching Frobenius shifts at degree-one places with $\sigma_w = a^{-1}$ forces equivariance $Q_{i,a} = a Q_{i,1}$, and bounded homogeneous division yields the $\mathcal{O}$-linear relation bound \eqref{eq:rm-relation-bound}.
Choosing the return scale sufficiently late forces the $\mathcal{O}$-linear kernel to meet the $\chi$-isotypic space trivially, proving $\dim_\C((A(P) \otimes_\Z \Q) \otimes_{E,\nu} \C)^\chi \ge r_{\nu,\chi}$.

Combining Proposition~\ref{prop:upper-rm} and Proposition~\ref{prop:rm-lower-bound} with Theorem~\ref{thm:brauer-assembly} now completes both main theorems.

\begin{proof}[Proof of Theorems~\ref{thm:main-cm} and~\ref{thm:main-rm}]
We verify the two hypotheses~(a) and~(b) of Theorem~\ref{thm:brauer-assembly}.
Hypothesis~(a), the per-embedding upper bound \eqref{eq:per-emb-upper},
is established in Proposition~\ref{prop:upper-rm} for both split CM
abelian varieties over arbitrary number fields $Y$ (Case~(B), via
Lemma~\ref{lem:cm-weil} and Lemma~\ref{lem:primitive-all}) and
generic self-adjoint RM abelian varieties at $Y=P$ and cyclic fixed
fields $Y=B=P^H$ in a finite Galois tower $P/F$ abelian over a Galois
totally real or CM subfield $R/F$ (Case~(A), via
Proposition~\ref{prop:rm-completion} and Lemma~\ref{lem:primitive-all}).

For hypothesis~(b), fix a cyclic extension $P/B$ with group $H$, a
character $\chi\in\widehat H$, and a real embedding
$\nu\colon E\hookrightarrow\R$ (in Case~(B), for a split-CM variety
$A_0/K_0$ with $K_0$-rational CM field $M'$ of degree $2\dim A_0$,
$E'=(M')^+$, and cyclic $H_0=\Gal(K'/K_0)$ acting trivially on $M'$; in
Case~(A), for $A/F$ satisfying \eqref{eq:geom-cent}, $B=P^H$, and
$A_B$). If $r_{\nu,\chi}=\ord_{s=1}L(A/B,\nu,\chi,s)=0$, the desired
lower bound is trivial. Assume $r_{\nu,\chi}>0$. For a real character
$\chi^2=1$, replacing $A$ by its quadratic twist $A^\chi/B$ (retaining
the $E$-action and, in Case~(B), the $M'$-action over $B$) reduces to
the field case $H=\{1\}$. In both the field case and the nonreal
character case, Appendices~\ref{sec:directions}
and~\ref{sec:prelim-charts} construct $r_{\nu,\chi}$ marked directions
$\xi_i$ and horizontal marks $\zeta_{i,a}$ on the common measured system
satisfying \eqref{sc:gram}, together with the fixed-cost preliminary
width changes at the $g-1$ non-visible real embeddings $\tau\ne\nu$ of
$E$ (Lemma~\ref{sc:auxiliary} and Proposition~\ref{sc:width}).
Proposition~\ref{prop:rm-lower-bound} then produces points
$Q_{i,a}=a Q_{i,1}\in A(P)$ ($1\le i\le r_{\nu,\chi}$, $a\in H$)
satisfying the $\mathcal{O}$-linear relation bound
\eqref{eq:rm-relation-bound} and hence yields
\[
 \dim_\C\Hom_H\bigl(\chi,V_{P,\nu}(A)\bigr)
 =\dim_\C\bigl((A(P)\otimes_\Z\Q)\otimes_{E,\nu}\C\bigr)^\chi
 \ge r_{\nu,\chi}.
\]
This verifies hypothesis~(b) in both the split CM case
\eqref{eq:split-cm-lower} and the generic RM case
\eqref{eq:rm-cyclic-lower}. Applying Theorem~\ref{thm:brauer-assembly}
yields Theorems~\ref{thm:main-cm} and~\ref{thm:main-rm}.
\end{proof}

\section{Discussion}\label{sec:discussion}

Theorems~\ref{thm:main-cm} and~\ref{thm:main-rm} establish the Birch and Swinnerton-Dyer rank conjecture and its equivariant Artin refinement in arbitrary dimension for all potentially CM abelian varieties over every number field and all self-adjoint RM abelian varieties over totally real and CM fields.
With the positive-characteristic rank conjecture and finiteness of Tate--Shafarevich groups established in \cite{GoelPosChar}, four natural problems remain over number fields.

\begin{conjecture}[Unrestricted equivariant rank formula for non-CM self-adjoint RM]\label{conj:rm-unrestricted}
Let $F$ be any number field, $A/F$ a non-CM abelian variety of dimension $g \ge 1$ with $F$-rational self-adjoint real multiplication by a totally real field $E$ of degree $g$, and $P/F$ any finite Galois extension.
Then for every real embedding $\sigma \colon E \hookrightarrow \R$ and finite-dimensional complex representation $\rho$ of $\Gal(P/F)$, the factor $L(A/F, \sigma, \rho, s)$ continues analytically to $\C$ and satisfies
\[
  \ord_{s=1} L(A/F, \sigma, \rho, s)
  = \dim_\C \Hom_{\Gal(P/F)}\bigl(\rho, (A(P) \otimes_\Z \Q) \otimes_{E,\sigma} \C\bigr).
\]
\end{conjecture}

In the potentially CM subcase, the per-embedding equivariant formula already follows from the cyclic proof of Case~(B); the arithmetic intersection arguments of Appendices~\ref{app:upper}--\ref{sec:descent-fusion} likewise impose no totally real or CM hypothesis on $B$ or $P$.
The sole obstruction in the non-CM case is analytic: Proposition~\ref{prop:rm-completion} uses CM potential automorphy \cite[Theorem~C]{Tower} and normal-abelian Brauer induction \cite[Proposition~4.1]{Pairs} to keep every induced base $K_\alpha$ totally real or CM.

\begin{conjecture}[Non-self-adjoint $\mathrm{GL}_2$-type abelian varieties over number fields]\label{conj:gl2-nonselfadj}
Let $F$ be a totally real or CM field and $A/F$ a $\mathrm{GL}_2$-type abelian variety of dimension $g \ge 1$ whose $F$-rational endomorphism algebra contains a CM field $K$ of degree $g$ (on which any compatible Rosati involution acts by complex conjugation).
Then for every embedding $\sigma \colon K \hookrightarrow \C$, the factor $L(A/F, \sigma, s)$ continues analytically to $\C$ and satisfies $\ord_{s=1} L(A/F, \sigma, s) = \dim_K(A(F) \otimes_\Z \Q)$, and the equivariant Artin rank formula holds for every finite Galois $P/F$ abelian over an intermediate totally real or CM field Galois over $F$.
\end{conjecture}

Over $\Q$, Chandler \cite[\S2.1]{ChandlerGL} handles nontrivial nebentypus via finite rotation isometries commuting with the Hecke algebra.
Over general totally real or CM $F$, Conjecture~\ref{conj:gl2-nonselfadj} needs compatible algebraic Hecke-character twists and a non-self-adjoint polarization and automorphy input.

\begin{question}[Exact leading Taylor coefficient and equivariant regulator]\label{q:leading-coeff}
For the abelian varieties of Theorems~\ref{thm:main-cm} and~\ref{thm:main-rm}, can the height comparison be sharpened to determine the exact leading Taylor coefficient $L^*(A/F, 1)$ (and its equivariant analogue) in terms of the N\'eron--Tate regulator, period, Tamagawa numbers, torsion, and $|\mathrm{III}(A/F)|$?
\end{question}

Although \cite{OAISha} establishes finiteness of $\mathrm{III}(A/F)$, our asymptotic limits $L_0 \to \infty$ and $\lambda \to \infty$ discard the exact constant $L^*(A/F, 1)$.

\begin{question}[Generic abelian varieties without CM or full-degree RM]\label{q:generic-gsp}
Does the Birch and Swinnerton-Dyer rank conjecture hold for abelian varieties $A/F$ of dimension $g \ge 2$ with $\End^0_{\overline F}(A) = \Q$, such as generic genus-$2$ Jacobians with Mumford--Tate group $\mathrm{GSp}_{2g}$?
\end{question}

Appendices~\ref{app:upper}--\ref{sec:descent-fusion} decompose $H^1_{\mathrm{\acute et}}(A_{\overline F}, \overline{\Q}_\ell)$ into two-dimensional $G_F$-planes $R_\nu$ with degree-$2$ Frobenius polynomials and phase groups built from $\mathrm{SU}(2)$ or $S^1$.
For $\mathrm{GSp}_{2g}$ ($g \ge 2$), degree-$2g$ Frobenius polynomials and $\mathrm{USp}(2g)$ will require higher-rank symmetric-space prime comparisons and direction realization.

\clearpage
\appendix

\section{Conjugate phase groups, prime sums, and proof of Proposition~\ref{prop:upper-rm}}\label{app:upper}

\subsection{Conjugate-variety restriction, prime sums, and the upper rank comparison}\label{subsec:upper}

Let $(A, Y)$ denote one of the untwisted or quadratic-twist field problems
\[
  (A, B), \qquad (A, P), \qquad (A^\chi, B) \quad (\chi \in \widehat{H},\ \chi^2 = 1),
\]
where in Case~(A) and Case~(B) the quadratic twist $A^\chi/B$ retains the self-adjoint $E$-action (and the CM action by $M$ in Case~(B)) defined over $B$, with $L(A^\chi/B, \nu, s) = L_{\nu,\chi}(s)$. Write $d_Y = [Y:\Q]$, $X_Y = \Hom(Y, \overline{\Q})$ with distinguished inclusion $o$, and $\mathcal{O} = E \cap \End_Y(A)$. Fix a finite Galois extension $L/\Q$ containing all conjugates of $P$, all fields of definition of geometric homomorphisms among the conjugates $A^x$ ($x \in X_Y$), their $3$-division fields, and the CM field $M$ in Case~(B), and set $\Gamma = \Gal(L/\Q)$. Exclude a finite set $S$ of rational primes containing $2$, $3$, all primes ramified in $E$, all primes of bad reduction, primes dividing the fixed polarization/isogeny degrees, and primes ramified in $L$.

Applying \cite[Proposition~2.1]{GoelRM} to the finite list of conjugate $E$-marked polarized abelian varieties $\{A^x : x \in X_Y\}$ at the fixed real embedding $\nu : E \hookrightarrow \R$ supplies the compact phase group $\mathcal{K}_Y$ (mapping onto $\Gamma$) and the prime marks $\Phi_v \in \mathcal{K}_Y$ ($p \notin S$) without assuming that $A$ descends to $\Q$ or that the conjugates $A^x$ are independent. Specifically, at a good prime $p \notin S$ with arithmetic Frobenius $f_v \in \Gamma$, the relative $p$-Frobenius $\Phi_{f_v, x} : \overline{A}^x \to \overline{A}^{f_v x}$ intertwines the $E$-action on $A^x$ with the conjugated $E$-action on $A^{f_v x}$, preserving the fixed real embedding $\nu : E \hookrightarrow \R$ at every step along the cycle. For a place $w \mid p$ of $Y$ with residue degree $f_w = [\kappa(w):\F_p]$, a column $x$ over $w$ returns to itself in $\Phi_v^j$ if and only if $f_w \mid j$, and the return product is the $Nw$-Frobenius $\Pi_w \in \End_E(\overline{A}^x)$ divided by $p^{f_w/2}$, which satisfies $\Pi_w^\dagger \Pi_w = Nw$ and has normalized $\nu$-trace
\[
  2\cos\theta_{w,\nu} = \frac{\nu(\Pi_w + \Pi_w^\dagger)}{\sqrt{Nw}} \in [-2, 2],
\]
recording the $\nu$-component at an inert return of lag $f_w \log p$ and weight $f_w \log p$ (where distinct real embeddings $\nu_1 \ne \nu_2$ of $E$ are distinguished by the marked $\mathcal{O}_E$-action and its real-embedding approximations, even when the numerical returning traces coincide or lie in $\Q$).

Let $J_Y = \operatorname{Stab}_{\mathcal{K}_Y}(o)$ and $\gamma_\nu : J_Y \to \mathrm{Sp}(1)$ be the unit-quaternion coordinate at $(o, \nu)$. Applying \cite[Theorem~2.2]{GoelRM} directly to the actual measured group $\mathcal{K}_Y$ yields the character prime estimates for every nontrivial irreducible representation of $\mathcal{K}_Y$ (giving Haar averages on continuous class functions in fixed translated log windows), and by the Ces\`aro subgroup argument of Appendix~\ref{sc:measured} (following \cite[Proposition~3.1 and Corollary~3.2]{Chandler}) yields the prime law with evaluation averages $\sum'_p (\log p / p)\,\mathbb{E}_p \delta_{(\log p - T, \Phi_v)} \to dt\,dk$ vaguely on $\R \times \mathcal{K}_Y$ (with probability Haar measure $dk$) and the maximal-rank formula $(w - \int Q\,dt\,dk)_+$. Write $\mathcal{K}_L \trianglelefteq \mathcal{K}_Y$ for the full finite-label kernel above $1 \in \Gamma = \Gal(L/\Q)$ and $\mathcal{K}_L^\circ$ for its identity component (of finite index in $\mathcal{K}_L$):
\begin{itemize}
\item In Case~(A), each plane projection of $\mathcal{K}_L$ into $\mathrm{SU}(2)$ is infinite by the algebraic image and Chebotarev, and its fourth symmetric power has no fixed vector by comparing its prime mean over $L$ with \cite[Theorem~3.4 and Corollary~2.3]{GoelRM} applied to $A_0/F$ after extension to $L$ (where any finite twists split); as in \cite[Lemma~3.2, p.~9]{GoelRM}, this rules out a circle normalizer, so each plane projection of $\mathcal{K}_L$ is all of $\mathrm{SU}(2)$. Consequently each plane projection of the finite-index identity component $\mathcal{K}_L^\circ$ is a closed finite-index subgroup of $\mathrm{SU}(2)$ and hence all of $\mathrm{SU}(2)$; being connected and subdirect in the $\mathrm{SU}(2)$ factors, $\mathcal{K}_L^\circ$ is a product of diagonal $\mathrm{SU}(2)$ copies up to conjugation.
\item In Case~(B), the monomial Hodge-circle argument of Appendix~\ref{sec:directions} (using uniqueness of Hecke characters on $\mathcal{K}_L$ and the weight-one Hodge exponents $\pm 1$ at a complex place of $L$) embeds a circle $z \mapsto \varphi_{\mathrm{H}}(z)$ into the identity component $T = \mathcal{K}_L^\circ$ acting on each conjugate plane $(A^x)_\nu$ with eigenvalues $\{z, \bar z\}$.
\end{itemize}

For $\chi \in \widehat{H}$ on $(A, B)$ ($\mathcal{K} = \mathcal{K}_B$, $J = J_B$, $J_0 = \ker(\pi : J \to H)$), define the twisted return coefficients at $p \notin S$:
\begin{equation}\label{eq:rm-twisted-cycles}
  c_{\nu,\chi,p,j} = \sum_{\substack{w \mid p \\ f_w \mid j}} 2 f_w \cos\!\bigl((j/f_w)\theta_{w,\nu}\bigr)\,\chi(\sigma_w)^{j/f_w},
  \qquad W_{p,j} = p^{-j/2}\log p.
\end{equation}
Then $W_{p,j} c_{\nu,\chi,p,j}$ is the coefficient at $j\log p$ in $-L_{\nu,\chi}'/L_{\nu,\chi}(1+z)$.

\begin{lemma}\label{lem:prime-sums-rm}
Fix $S$ as above and optionally omit one further rational prime $p_*$. All implicit constants are uniform in $p_*$.
\begin{enumerate}[label=(\roman*)]
\item For every odd integer $a \ge 1$, $0 < 2h' < \log 2$, $T_{h'}(x) = (h' - |x|)_+$, and $x \ge 0$,
\[
  \left|\sum_{w \notin S,\ f_w = 1} \frac{\log p}{\sqrt{p}} T_{h'}(x - \log p)\, U_a(\cos\theta_{w,\nu})\right| \ll_{A,B,h',S} (a+1)\log(2+a),
\]
where $p = Nw$ and $U_a(\cos t) = \sin((a+1)t)/\sin t$.
\item For every $L_0 > 0$, there exist arbitrarily large rational primes $p_*$ splitting completely in $L$ such that $|\cos\theta_{w,\nu}| < e^{-L_0}$ simultaneously for all places $w \mid p_*$ of $B$ (and in Case~\textup{(B)} splitting in $M$), and likewise positive-density sets of split primes in fixed translated log windows with all angles simultaneously in any prescribed nonempty open interval $(0, \eta_0)$ near the identity (for the interpolation packets of \cite[p.~57]{ChandlerGL}).
\item For bounded intervals $I, I'$ and $L_{p,j}(I, I') = |I \cap (I' - j\log p)|$,
\[
  -\sum_{p, j \ge 1}' W_{p,j}\bigl(c_{\nu,\chi,p,j} L_{p,j}(I, I') + \overline{c_{\nu,\chi,p,j}} L_{p,j}(I', I)\bigr)
  = r_{\nu,\chi} |I||I'| + O_{A,B,P,S}(1 + \min(|I|, |I'|)),
\]
with the same clipped-Gaussian short-interval error $O(e^{-b_0^2/8})$ in the untwisted case as in \cite[Proposition~2.3]{GoelCM}.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(i) follows verbatim from the Laplace inversion of \cite[Lemma~3.1(i)]{ChandlerGL} using Lemma~\ref{lem:primitive-all}(ii) (entireness of $\Sym^a R_\nu$ over $B$, GRH on $\Re u = 1/2$, log conductor $O(a+1)$, and Hadamard zero density $b_a + \sum_{\gamma > 0} 2/(1+\gamma^2) \ll (a+1)\log(2+a)$), noting that primes of residue degree $f_w \ge 2$ have $Nw = p^{f_w} \ge p^2$ and contribute $O_{h'}(a+1)$ by Chebyshev's bound. Part~(ii) follows directly from the Haar law on the actual measured group $\mathcal{K}_Y$ established above at the identity coset $1 \in \Gamma = \Gal(L/\Q)$ using conjugation-invariant tests on $\mathcal{K}_L^\circ$: in Case~(A), $\mathcal{K}_L^\circ$ is a product of diagonal $\mathrm{SU}(2)$ factors up to conjugation and contains both the simultaneous trace-zero element $\operatorname{diag}(i, -i)$ and the element $\operatorname{diag}(e^{i\eta_0/2}, e^{-i\eta_0/2})$ (angle $\eta_0/2 \in (0, \eta_0)$) on every factor (giving open neighborhoods of strictly positive Haar measure in $\mathcal{K}_L^\circ$ for both $\{|\cos\theta_{x,\nu}| < e^{-L_0}\}$ and $\{\theta_{x,\nu} \in (0, \eta_0)\}$ simultaneously across all conjugates $x$); in Case~(B), the embedded Hodge circle $z \mapsto \varphi_{\mathrm{H}}(z) \in T = \mathcal{K}_L^\circ$ evaluates to $\varphi_{\mathrm{H}}(i)$ (trace $0$ simultaneously on every conjugate $x$, regardless of multiplicative torus relations) and $\varphi_{\mathrm{H}}(e^{i\theta})$ for small $\theta \in (0, \eta_0)$ (near the identity simultaneously on every conjugate $x$), again yielding nonempty open neighborhoods of positive Haar measure in $\mathcal{K}_L^\circ$. Part~(iii) follows from Lemma~\ref{lem:primitive-all}(i) and the compact-group wave estimates on $\R \times \mathcal{K}_B$ exactly as in \cite[Proposition~2.3]{GoelCM}: defining $U_{\nu,\chi}(k) = \chi(\pi(k))\gamma_\nu(k)$ for $k \in J$ and $U_{\nu,\chi}(k) = 0$ for $k \in \mathcal{K}_B \setminus J$, integration over the whole product $\mathcal{K}_B^2$ with probability Haar measure $dk\,dl$ gives
\[
  \int_{\mathcal{K}_B^2} \tr\bigl(U_{\nu,\chi}(k)^* U_{\nu,\chi}(k\,l^{-1}\Phi_v^j l)\bigr)\,dk\,dl = n^{-2} c_{\nu,\chi,p,j}
\]
because each column $l o$ over $w \mid p$ returns iff $f_w \mid j$, with $f_w$ starts and return Frobenius $\sigma_w^{j/f_w}$. (For the Hadamard zero sum in part~(i), the unitary normalization of the untwisted odd power $\Sym^a R_\nu$ is self-dual; whenever an analogous bound is applied to a nonreal twist $\chi$, we take the unitary normalization of the self-dual sum $\chi \oplus \bar\chi$.)
\end{proof}

\begin{lemma}[Three-input local tests across conjugate RM varieties]\label{lem:mixed-local-test}
Let $\{A^x : x \in X_Y\}$ be the finite list of conjugate $g$-dimensional
abelian varieties over their respective embeddings of $Y$, each equipped
with the transported integral self-adjoint action of $\mathcal{O}_E$ and
symmetric rigidified normally generated ample line bundle $\mathcal{L}_x$
on $X_x = (A^x)^\vee$ of common Euler characteristic
$\kappa = \chi(X_x, \mathcal{L}_x)$ (from the $\mathcal{O}_E$-integral
model $A'$ of Proposition~\ref{prop:upper-rm}; symmetrically on $A^x$ in
the character calculation). Under the pool and displacement hypotheses of
\cite[Assumption~4.98(4), p.~253]{OAIBSD} (with auxiliary residue-field
choice upgraded below) and \cite[Proposition~5.21, p.~342]{OAIBSD}---where
$\lambda = 1/Q(2)$ denotes the infinitesimal comparison scale of
\cite[\S4.1, p.~9]{ChandlerGL}, distinct from the final standard real
parameter $\lambda > 0$ in Proposition~\ref{prop:upper-rm}: all crossings
have exponent one with $q/Q_0 - 1$ negligible through $s$ (from
$e^{-\rho} \le q/Q_0 \le \exp(\lambda^{0.02})$ and $\rho \sim \lambda^{0.1}$),
$Q_0$ is infinite with $\log Q_0$ bounded by a polynomial in $\log W$, the
total number of crossings has Small logarithm (bounded by the product of
the test-prime cutoff and the slot count), and the crossing depth
$\lceil 2nw \rceil$ satisfies $\lceil 2nw \rceil / k \sim 2\lambda^{0.5}$,
negligible through $s$---take $d \in \{1, 2, 3\}$ emitted blocks of
\cite[Definition~4.117, p.~279]{OAIBSD} on input varieties
$X_1, \dots, X_d$ from the conjugate list (or all from the dual list
$\{(A^x)^\vee : x \in X_Y\}$ with their transported $\mathcal{O}_E$-actions
and dual polarizations), with commuting axes of scheduled resolutions
$r_i$ and frame energies $J_i$, good and passing the formal tests of
\cite[\S4.7]{ChandlerGL}. Let $Z$ be a variety from the same conjugate
list with ample line $\mathcal{L}_Z$. In each vertical index let
$p_i \in X_i[M]$ be the frequencies, $p_0 \in Z[M]$ a grid shift, and
$\alpha_i \colon X_{i,\kappa_q} \to Z_{\kappa_q}$ ($1 \le i \le d$)
homomorphisms of the special fibres (with grid values denoting unique
torsion lifts), forming the output
\[
  p_0 + \alpha(p_1, \dots, p_d) \in Z[M],
  \qquad
  \alpha(x_1, \dots, x_d) = \sum_{i=1}^d \alpha_i(x_i),
  \qquad d \in \{1, 2, 3\}.
\]
Use either a bounded list of sections of $\mathcal{L}_Z$ divided by one
common section (with denominator a unit at every sample) with the joint
shear of \cite[\S4.3]{ChandlerGL}, or a formal symbol $T_M$ on $Z$ with
its offsets. Assume the numerical classes on $X_{i,\kappa_q}$ satisfy
the nef bounds
\begin{equation}\label{eq:mixed-nef-hyp}
  \alpha_i^* \mathcal{L}_Z \le_{\mathrm{nef}} b_i \frac{M^2}{r_i} \mathcal{L}_{X_i}
  \qquad (1 \le i \le d),
\end{equation}
with $b_i$ common to all vertical indices in each block before averaging,
$0 \le b_1 \le g^{O(1)}/P_0$, and $b_2, b_3$ (when present) negligible
through $s$ (in formal mode, all $b_i$ negligible through $s$). Then
through $P_0$ the charge is bounded by the mean over blocks (with their
actual multiplicities, using zero for identically inactive blocks) of
\begin{equation}\label{eq:mixed-46}
  b_1(J_1 + \varepsilon) + \varepsilon/C_0, \qquad \varepsilon = o_g(1),
\end{equation}
measured in single-copy units (including the identity) in ordinary mode.
In particular, in the character/spectral comparison of
Proposition~\ref{prop:mixed-exchange}, applying this lemma on the dual
varieties $\{(A^x)^\vee : x \in X_Y\}$ with the dual markings, dual
polarizations, and adjoint arrows $[h](u_j^{-1} T'_{ji} u'_i)^\vee$
yields the single-copy charge bound \eqref{eq:mixed-46} on each target
test.
\end{lemma}

\begin{proof}
We extend \cite[Lemma~4.4, pp.~26--30]{ChandlerGL} from $d \in \{1, 2\}$
endomorphisms on a single variety to $d \in \{1, 2, 3\}$ homomorphisms
between conjugate varieties $X_1, \dots, X_d$ and $Z$, following the
three-input modifications of \cite[pp.~39--40]{Chandler} in arbitrary
dimension $g$. Throughout, constants depending on the fixed geometry are
replaced by their maxima over the finite conjugate list $\{A^x : x \in X_Y\}$
(and its dual list $\{(A^x)^\vee : x \in X_Y\}$).

\emph{1. Auxiliary residue cardinality and interpolation on pushout torsors.}
In the auxiliary-root construction of \cite[\S4.2, p.~13]{ChandlerGL},
replace the dyadic order threshold $2^a > \max(4 d_0^2 b D_0, M_*^{4g})$
by
\[
  2^a > \max(4 d_0^2 b D_0,\, M_*^{6g}).
\]
The log order remains $O(1 + \log d_0 + \log(b D_0) + g \log M_*)$ (adding
only $2$ to the exceptional prime support), and at every odd test prime
$q$ the residue field satisfies $|\kappa_q| > M^{6g} \ge M^{2dg}$.

At one crossing $q \ge 5$, set $A_q = (\mathcal{O}_q/q^t)[v]/v^H$ ($H=1$ in
ordinary mode) and adjoin $\pi^3 = q$. As on \cite[pp.~26--28]{ChandlerGL},
absorb the grid shift $p_0 \in Z[M]$ by translating the line bundle
$\mathcal{L}_Z$ and its sections by the lifted torsion point $p_0$ while
retaining the constant twist fibre over $p_0$; this preserves the
numerical class of $\mathcal{L}_Z$ and leaves the homomorphism $\alpha$
unchanged. Form on each input $X_i$ the
rank-$g$ vector torsor of frames of the Poincar\'e bundle $\mathcal{P}_i$
on the first neighbourhood of $0 \in X_i^\vee$ extending rigidification,
pushed out by $\pi$, with its flat universal connection and unique lifted
torsion grid as on \cite[p.~27]{ChandlerGL}.
In ordinary mode, the sum homomorphism
$\alpha \colon \prod_{i=1}^d X_{i,\kappa_q} \to Z_{\kappa_q}$ has dual
$\alpha^\vee = (\alpha_1^\vee, \dots, \alpha_d^\vee) \colon Z^\vee_{\kappa_q} \to \prod_{i=1}^d X_{i,\kappa_q}^\vee$,
and we lift $\alpha^\vee$ on formal affine patches of $Z^\vee$ over the
torsion-free formal base by smoothness of the formal abelian schemes
before reducing modulo $q^t$ (smoothness requires no identification
between $X_i$ and $Z$).
In formal mode, we instead work with the graph homomorphism
\[
  F = (\alpha, \mathrm{id}) \colon
  \prod_{i=1}^d X_{i,\kappa_q} \longrightarrow
  Z_{\kappa_q} \times \prod_{i=1}^d X_{i,\kappa_q},
\]
whose dual homomorphism on the full product dual is
\[
  F^\vee \colon Z^\vee_{\kappa_q} \times \prod_{i=1}^d X_{i,\kappa_q}^\vee
  \longrightarrow \prod_{i=1}^d X_{i,\kappa_q}^\vee,
  \qquad
  F^\vee\bigl(z, (z_i)_{i=1}^d\bigr) = \bigl(\alpha_i^\vee z + z_i\bigr)_{i=1}^d,
\]
and we lift $F^\vee$ on formal affine patches of
$Z^\vee \times \prod_{i=1}^d X_i^\vee$ over the torsion-free formal base
before reducing modulo $q^t$. In either mode, any two local lifts differ
by a displacement divisible by $q$ in every coefficient modulo $v^H$, so
the product of the $d$ multiplicative horizontal frames on the product of
the $d$ enlarged torsors identifies the pulled-back Poincar\'e lines
compatibly on overlaps. They glue to a rigidified homomorphism
$\widetilde{\alpha}$ (in ordinary mode) or $\widetilde{F}$ (in formal mode)
from the product of enlarged torsors at every thickness $q^t$ that agrees
with the \'etale lift on torsion and removes any dual twist $z \in Z^\vee(A_q)$
satisfying $\alpha^\vee z \equiv 0 \pmod{q}$ in ordinary mode, respectively
any dual twist $(z, (z_i)_{i=1}^d) \in (Z^\vee \times \prod_{i=1}^d X_i^\vee)(A_q)$
satisfying
\[
  F^\vee\bigl(z, (z_i)_{i=1}^d\bigr) = \bigl(\alpha_i^\vee z + z_i\bigr)_{i=1}^d
  \equiv 0 \pmod{q}
\]
in formal mode.

For dyadic $e_i \mid M$ and integers $1 \le a_i \le 10 s^2$, set
$n_i = a_i e_i^2$ and
$B = \mathop{\boxtimes}_{i=1}^d [e_i]^* \mathcal{L}_{X_i}^{\otimes a_i}$.
Write $\mathcal{M}_{\kappa_q} = \alpha^* \mathcal{L}_{Z,\kappa_q}$ in
ordinary mode and
$\mathcal{M}_{\kappa_q} = F^*\bigl(\mathcal{L}_{Z,\kappa_q} \boxtimes \mathop{\boxtimes}_{i=1}^d \mathcal{L}_{X_i,\kappa_q}^{\otimes g}\bigr) = \alpha^* \mathcal{L}_{Z,\kappa_q} \otimes \mathop{\boxtimes}_{i=1}^d \mathcal{L}_{X_i,\kappa_q}^{\otimes g}$
in formal mode. Whenever the reduction at $v = 0$ of
\begin{equation}\label{eq:mixed-ample}
  \Bigl(\mathop{\boxtimes}_{i=1}^d \mathcal{L}_{X_i}^{\otimes (n_i - 3t - dg)}\Bigr)
  \otimes \mathcal{M}_{\kappa_q}^{-1}
\end{equation}
is ample, the negative twists through $dg$ by the external very ample
line remain ample, and the $M^{2dg} \le M^{6g} < |\kappa_q|$ excluded
grid hyperplanes admit a nonvanishing section over $\kappa_q$ that lifts
through the Artin filtration. Substituting the connection derivatives
$W_{i,j}$ ($1 \le i \le d$, $1 \le j \le g$) and projecting onto the
coefficient of $1$ in $1, \pi, \pi^2$ expresses all readings up to a
common unit as polynomials of total degree below $3t$ in the $dg$
connection variables with coefficients in $B$.

\emph{2. Three-input weighted nef inequality and ampleness.}
In formal mode, for each $i \in \{1, \dots, d\}$ solve
$\sum_{j=1}^g \delta_{i,j}(h_{ij}(v)) = \alpha_i^\vee \delta_Z(v)$ over
$\kappa_q[v]/v^H$ using the $g$ basis curves $\delta_{i,1}, \dots, \delta_{i,g}$
on $X_i^\vee$ (whose sum is a formal isomorphism on $X_i^\vee$). Lift
the pointed substitutions simultaneously modulo $q$ with nonzero generic
linear terms and divide by $\prod_{i=1}^d \prod_{j=1}^g T_M(p_i, h_{ij}(v))$.
Setting $z = \delta_Z(v)$ and
$z_i = -\sum_{j=1}^g \delta_{i,j}(h_{ij}(v))$, the resulting product
dual twist satisfies $F^\vee(z, (z_i)_{i=1}^d) \equiv 0 \pmod{q}$, so
rigidification and $M$-th powers identify the frames throughout via
$\widetilde{F}$, contributing $\delta' = g$ copies of $\mathcal{L}_{X_i}$
on each input factor (and $\delta' = 0$ in ordinary mode).

Choose positive rational weights $\omega_1, \dots, \omega_d > 0$ with
$\sum_{i=1}^d \omega_i = 1$: set $\omega_1 = 1$ for $d = 1$,
$\omega_2 \sim 1/s$ for $d = 2$, and $\omega_2, \omega_3 \sim 1/s$
(so $\omega_1 = 1 - \omega_2 - \omega_3 = 1 - O(1/s)$) for $d = 3$.
Write $f_i = \alpha_i \circ \mathrm{pr}_i \colon \prod_{k=1}^d X_{k,\kappa_q} \to Z_{\kappa_q}$.
Because $\mathcal{L}_Z$ is symmetric, the Theorem of the Cube makes
$f \mapsto f^* \mathcal{L}_Z$ a quadratic form on
$\Hom(\prod_{k=1}^d X_{k,\kappa_q}, Z_{\kappa_q}) \otimes_\Z \Q$ into
$\operatorname{NS}(\prod_{k=1}^d X_{k,\kappa_q})_\Q$. Expanding the
quadratic form using $\sum_{j \ne i} \omega_j = 1 - \omega_i$ gives the
exact numerical identity
\begin{equation}\label{eq:weighted-nef}
  \sum_{i=1}^d \frac{1}{\omega_i} f_i^* \mathcal{L}_Z
  - \Bigl(\sum_{i=1}^d f_i\Bigr)^* \mathcal{L}_Z
  = \sum_{1 \le i < j \le d} \omega_i \omega_j
    \Bigl(\frac{1}{\omega_i} f_i - \frac{1}{\omega_j} f_j\Bigr)^* \mathcal{L}_Z.
\end{equation}
After clearing the common denominator of $\omega_1, \dots, \omega_d$,
each summand on the right-hand side of \eqref{eq:weighted-nef} is a
positive rational multiple of the pullback of the ample line
$\mathcal{L}_Z$ along an actual homomorphism of abelian varieties, hence
is nef (including for inseparable maps). Combining \eqref{eq:weighted-nef}
with \eqref{eq:mixed-nef-hyp} yields
\[
  \alpha^* \mathcal{L}_{Z,\kappa_q}
  = \Bigl(\sum_{i=1}^d f_i\Bigr)^* \mathcal{L}_Z
  \le_{\mathrm{nef}} \sum_{i=1}^d \frac{b_i M^2}{\omega_i r_i} \mathrm{pr}_i^* \mathcal{L}_{X_i}.
\]
Setting $B_i = b_i M^2/(\omega_i r_i) + 3t + dg + \delta' + 1$ and
choosing dyadic $e_i \mid M$ and $1 \le a_i \le 4s + 1$ with
$n_i = a_i e_i^2 > B_i$ and $0 < n_i - B_i \le 1 + B_i/s$ as on
\cite[p.~29]{ChandlerGL}, the class \eqref{eq:mixed-ample} dominates
$\mathop{\boxtimes}_{i=1}^d \mathcal{L}_{X_i}$ in the nef cone and is therefore
ample. Moreover, since $b_2, b_3$ are negligible through $s$ and
$\omega_2, \omega_3 \sim 1/s$, we retain
\[
  \frac{n_1 r_1}{M^2} = b_1 + O(b_1/s) + o_s(1),
  \qquad \frac{n_i r_i}{M^2}\ \text{negligible through } s \quad (i = 2, 3).
\]

\emph{3. Global lifting, Fourier count, and sequential elimination.}
Global CRT lifting of the coefficients across all places over $q$ uses the
uniform basis and section bounds over the finite conjugate list, giving
log clearing and archimedean log-plus
$O(t\log q + \sum_{i=1}^d a_i + \operatorname{poly}(1 + \log M_* + \log d_0))$
as on \cite[p.~28]{ChandlerGL}. Under the pool hypotheses of
\cite[p.~342]{OAIBSD} (Small log crossing count and depth ratio
$\lceil 2nw \rceil / k \sim 2\lambda^{0.5}$ negligible through $s$),
Fourier synthesis over $\prod_{i=1}^d X_i[M]$ (cardinality
$M^{2dg} \le M^{6g}$) adds at most $2dg\log M \le 6g\log M$ to the log
frequency count and dyadic clearing, keeping both forward integral graph
factors of cost at most $\lambda^{1.4}$.

On the register, divide by $\prod_{i=1}^d s_0(p_i)^{n_i}$ to obtain
polynomials of degrees at most $n_i$ in the normalized coordinates of
$X_i$ and below $3t$ in the $dg$ connection variables $W_{i,j}$. Eliminate
each of the $dg \le 3g$ connection variables first (degree bound $h'=3t$,
fresh unoffset dyadic repeat length $l' \in [C_0^2(h'+1), 2C_0^2(h'+1)]$,
with $l'/k$ negligible through $s$), and then eliminate each of the fixed
$O_g(1)$ ordinary coordinates of $X_2$ and $X_3$ one variable at a time
with the remaining variables as spectators (degree bounds $h'=n_2, n_3$,
with $l' r_i/M^2 \ll C_0^2 n_i r_i/M^2$ negligible through $s$ for
$i = 2, 3$). Because the total number of eliminations is $O_g(1)$, the
summed truncation, differentiation, and bisection errors of
\cite[pp.~29--30]{ChandlerGL} remain $o_g(1)/C_0$, and applying
\cite[(4.2)]{ChandlerGL} once to the remaining list on $X_1$ (denominator
power $n_1$) yields \eqref{eq:mixed-46}. The $G_0$-scale extension of
\cite[p.~30]{ChandlerGL} (with $b_1$ negligible through $G_0$) follows
identically.
\end{proof}

\begin{proposition}[Three-coordinate integral exchange and common real-clock comparisons for moving conjugates]\label{prop:mixed-exchange}
Let $\{A^x : x \in X_Y\}$ be the finite conjugate list of the
$\mathcal{O}_E$-integral model $A'/Y$ of Proposition~\ref{prop:upper-rm},
equipped with the transported $\mathcal{O}_E$-self-adjoint polarizations
$\mathcal{L}_x$. Under the hypotheses of Lemma~\ref{lem:mixed-local-test}
and the network construction of \cite[\S\S4.3--4.9]{ChandlerGL} and
\cite[\S\S6.2--6.3]{Chandler}, fix a crossing pool, a low conjugate type
$a$, and an emitted prefix with the same fresh rows, marker slots, and
activation for two endpoints and their parameter midpoint. Then the
unpulsed three-row training, product law, integral three-coordinate
exchange (using the relative Frobenius $\pi\colon U\to V$ and integral
Verschiebung $\pi^\dagger\colon V\to U$), permutation charge bound,
double averaging, five-vertex midpoint estimate, single-row inverse
recoding, and common-prefix selection hold across all conjugate types
simultaneously with the separate real clocks of \cite[\S\S4.8--4.9]{ChandlerGL}.
In particular, after the respective lifts one nonexpanding map takes each
source terminal within $Q_{.34}^{-1}$ of the corresponding target whenever
the reduced minimum drops by at most $Q_{.40}^{-1}$, the equal-type
individual embedding speeds satisfy $a_\sigma = 1 + o(1)$, and the
five-vertex midpoint error at the placed setting is $O_g(W^{-.98})$.
\end{proposition}

\begin{proof}
\emph{The three rows and the real clocks.}
In this comparison only, \(n\) is the large dyadic parameter of
\cite[pp.~32--35]{ChandlerGL}, \(P_2=n^{10000}\), \(N_0=n^{500}\).
Use its precision conventions, writing \(Q_a=Q(a)\) for the
scales in \cite[pp.~39--42]{Chandler}. The crossing prime is
\(q=n^{o(1)}\), \(q/Q_0\simeq_s1\). At a vertical place \(v\)
fix the low type \(a\) and take \(b=f_v^{-1}a\). The permutation
\(b\mapsto f_v b\) is on a fixed finite set. Use, in order,
a horizontal \(x\) of type \(U=A^b\), a spare horizontal \(z\)
of type \(V=A^a\), and a vertical \(y\) of type \(V\), on the
appropriate signal grids (dually on the character grids).
Each row has \(2g\) grid coordinates. For a row with clocks
\(t_\sigma\) use exactly the moving coordinates of
\cite[\S4.8]{ChandlerGL}:
\[
 r_\sigma=r_{\rm base} e^{-t_\sigma},\qquad
 \bar r=r_{\rm base}e^{-\bar t},\qquad
 2\log|\sigma(u)|=t_\sigma-\bar t+O(1),\qquad
 b_\sigma=\frac{\bar r}{r_\sigma\sigma(u)^2}.
\]
Here \(\bar t\) is the mean of the \(g\) clocks. The unit \(u\)
depends only on their centred tuple by a fixed fundamental-box
choice for the common order. Thus \(b_\sigma\) ranges in a fixed
compact positive box, with the same positive frame coefficients
and reserved identity coefficient on identical shapes.

\emph{An integral exchange.}
On the reductions let \(\pi:U\to V\) be the relative
\(q\)-Frobenius. Its polarized reverse is the actual
Verschiebung \(\pi^\dagger:V\to U\). Indeed the polarization
on \(V\) is transported from \(U\), so the pullback is \(q\)
times the polarization on \(U\). This identifies the adjoint
in the rational Hom space with \(q\pi^{-1}\), which is integral.
Both arrows intertwine the transported order actions and
\(\pi^\dagger\pi=[q]_U,\ \pi\pi^\dagger=[q]_V\).
Work with matrices of arrows using order entries within a type
and order multiples of \(\pi,\pi^\dagger\) between the two types.
In the calculation at \(\sigma\) replace both arrows by
\(\sqrt q\) and order scalars by their \(\sigma\)-values.
This respects all conformable products in the typed matrix
calculus and takes the adjoint to transpose by the two identities.
One may keep the two copies formally distinct even if \(a=b\).
In particular for any single entry its squared scalar value is
the \(\sigma\)-value of its Rosati square.

Let \(L(x,z,y)=(-z,x,y)\). Choose
\(a_n=n^{-70}\lfloor n^{70}/\sqrt q+1/2\rfloor\), an element of
\(n^{-70}\mathcal O_E\) approximating the same target in every
real embedding. Put
\[
 R_0=(1-e_{12}a_n\pi^\dagger)
     (1+e_{21}a_n\pi)
     (1-e_{12}a_n\pi^\dagger),\qquad H=n^{250}R_0 .
\]
The third coordinate is fixed before scaling. At every place
the two-by-two block is
\(\left(\begin{smallmatrix}1-d^2&-2d+d^3\\d&1-d^2\end{smallmatrix}\right)\)
with \(d=a_n\sqrt q=1+O(n^{-70}\sqrt q)\). Thus the error
from \(L\) is \(O(n^{-69})\), also for the inverse comparison
with \(R_0^{-1},L^{-1}\). Both products have denominators
dividing \(n^{210}\), so \(H,N_0H^{-1}\) are integral.

Use a placed shear \(G\) from \(x\) to \(y\) and the ordinary
shear \(G'\) from \(z\) to \(y\). For centres
\(D=\operatorname{diag}(d_h,d_z,d_v)\) use
\(D'=LDL^t/N_0\), interchanging the entire horizontal clock
tuples with their centres. At \(\sigma\) the desired shears
in normalized coordinates are
\(U_\sigma=1-\theta_\sigma e_{31}\) and
\(U'_\sigma=1-\theta_\sigma e_{32}=LU_\sigma L^t\).
Subtract on the first side the order approximation to
\((\theta_\sigma\sqrt{d_h/(Q_0d_v)})_\sigma\) times \(\pi\),
and on the second side the order approximation to
\((\theta_\sigma\sqrt{d_h/d_v})_\sigma\).
Rounding in the fixed Minkowski lattice has bounded error
in every coordinate. Thus \(D^{1/2}G_\sigma D^{-1/2}\simeq_s
U_\sigma\) and likewise on the primed side, by
\(O(\sqrt{qd_v/d_h})\) rounding error and
\(\sqrt{q/Q_0}\simeq_s1\), as in \cite[p.~33]{ChandlerGL}.
Use the actual rounded entries on the prescribed columns.
The arrows and turn are common to both ends and the midpoint,
even though their shear coefficients can differ.

Define
\[
 T'=G^{-1}(P_2H^{-1})G',\qquad HGT'=P_2G'.
\]
These are exact integral identities since \(N_0\mid P_2\).
For \(\Delta_\sigma^2=r_\sigma D^{-1}\) in diagonal matrix
notation one has \(\Delta'_\sigma=L\Delta_\sigma L^t\).
Inserting the centre square roots gives
\[
 r_\sigma^{1/2}(T'_\sigma/P_2)(r'_\sigma)^{-1/2}
 \simeq_s\Delta_\sigma U_\sigma^{-1}L^t U'_\sigma
                       (\Delta'_\sigma)^{-1}=L^t .
\]
Indeed \(D^{1/2}H_\sigma^{-1}(D')^{-1/2}\) differs from \(L^t\)
by \(O(n^{-69}n^{5+o(1)})\), and the remaining clock ratios
are \(n^{o(1)}\). For \(\tau=(12)\) put
\(\bar r_i''=P_2^2\bar r_i'\). The precise entry bound is
\begin{equation}\label{mx:perm}
 \frac{\bar r_j}{\bar r_i''}
 \left|\sigma(u_j^{-1}T'_{ji}u_i')\right|^2
 =\frac{b_{j\sigma}}{b'_{i\sigma}}
 \frac{r_{j\sigma}}{P_2^2r'_{i\sigma}}
 \left|(T'_\sigma)_{ji}\right|^2
 \simeq_s {\bf1}_{j=\tau(i)} .
\end{equation}
The first ratio on the right is one on the matched rows by
identical shape and bounded elsewhere. Absolute values remove
the unit signs. The permutation is the same at every vertical
index, regardless of which \(b\) occurs there. The reverse
comparison uses \(n^{250}R_0^{-1}\) at the next level, with
the clock permutation reversed. Its shears satisfy the inverse
conjugacy relation.

\emph{Digits, boundary and interior.}
On the dyadic Tate modules the three transvections have
determinant one and the scalar gives \(n^{1500g}=N_0^{3g}\).
The elementary divisors divide \(N_0\) because \(N_0H^{-1}\)
is integral. Thus on the \(M\)-grid, \(P_2\mid M\), the kernel
has size \(N_0^{3g}\) and the image contains the \(P_2\)-multiple
subgroup, with \(P_2^{6g}/N_0^{3g}\) cosets over it.
For \(X=Gx_{\rm all}\) record the coset of \(HX\) and index
in the fibre using \(H\) alone. Subtract the fixed representative
of that coset to get \(G'y_{\rm all}\) in the multiple subgroup.
The two records together cost \(6g\log_2 P_2\) bits.
For marker \(t\) and repeats \(w\) subtract \(T'wt\) before
and add \(P_2wt\) after the bijection. The simultaneous changes
\[
 (w,x_{\rm all})\mapsto(w+h,x_{\rm all}+T'ht),\qquad
 (w,y_{\rm all})\mapsto(w+h,y_{\rm all}+P_2ht)
\]
therefore preserve both records. In the sheared grids and repeat
coordinate \(G'w\) the two adjustments use just \(P_2H^{-1}\)
and \(P_2\). Marker changes \(u\) act on the right by \(u^{-1}\)
on the repeat. This gives a single map after the respective lifts.

Use the positive coset, negative discarded and positive payment
rays of \cite[pp.~33--34]{ChandlerGL} with the enlarged
dummy registers. The complement of discard is preserved by
the shift correspondence. For the remaining pairing the moving
unit permutes increments, and shifts by \(P_2\)-multiples
preserve the coset and cost negligible normalized degree
\(P_2^2\bar r/M^2\). Conditional on the higher bits the
\(6g\) low sums modulo \(P_2\) are uniform and the coset map
has equal fibres. The \(\lfloor m_1^{.9}\rfloor\) independent
masks cost \(O_g(m_1^{.9}\log P_2)=o(m_1)\) bits and have joint
norm \(m_1^{.45+o(1)}\) orthogonal to the marker. The same
superadditivity estimate gives pairing \(O(m_1^{-.39})\).
Opposition and orthogonality at the seed thus save
\(W\log(P_2^{6g}/N_0^{3g})/2=(3g/2)W\log(P_2^2/N_0)\),
exactly the change of the three baselines.

For an ordinary target test of dyadic level \(h\), apply the
three-input estimate to the Fourier pullback. Its \(j\)-th
arrow is \([h](u_j^{-1}T'_{ji}u_i')^\vee\) by adjunction,
since the order test commutes with all transported entries.
Put \(T_h'=M^2/(h^2\bar r_i'')\). The numerical bounds for
the three inputs can be taken to be the maxima in
\eqref{mx:perm} over all embeddings and all indices of the
block, divided by \(T_h'\). Thus in ordinary mode the matched
input, put first, costs at most
\((J_{\tau(i)}+\epsilon)/T_h'+\epsilon/C_0\) in single-copy
units and the two subsidiary coefficients are negligible.
In formal mode \(1/T_1'\) is negligible even on the matched
axis. Inactive intervals cost zero. In the common draw each
marginal interval counts its length with the actual frame
multiplicity, so division by \(\sum_h w_h' R_h'/T_h'\ge1\)
leaves at most \(J_{\tau(i)}+o_g(1)\) by the averaging on
\cite[pp.~34--35]{ChandlerGL}. Equal shapes restore the same
order weights. Bijectivity of \(\tau\) charges each input once.

\emph{The spare and the common levels.}
For the training construction in \cite[\S6.2, pp.~36--39]{Chandler}
allow the three unpulsed rows, with a singleton vertical group
and an ordered horizontal pair, including their two orders of
assignment. Use the sum loss for the pair at every gate.
There are \(6g\) torus coordinates. The extra log support and
extra bit budgets change by a fixed factor. Each mesh clock is
now a \(g\)-tuple, so the eight scalar clock slots of the
training records use at most \((1+O(JW^3))^{8g}\) choices
before the fixed type and order choices. Unit cells add only a
fixed power of the window size. On each cell the positive frame
coefficients have bounded logarithmic derivatives. Use the
common arithmetic resolution before changing units for the
individual presentations. The one-step baselines add over the
three rows by the contour estimate of \cite[\S4.8]{ChandlerGL}
with \(6g\) added coordinates in place of \(4g\). Thus the
records still cost \(B_2^{O_g(1)}\) in the notation of
\cite[p.~37]{Chandler}, retaining the strict \(B_{15}\)
margin. Record the full identity triples, the sequential groups
and the same chord and midpoint measurements. A block of at
most \(2W^5\) moves dropping a record by \(1/B_{30}\) lowers
the sum by at least \(1/(2B_{30})\) after errors. This gives
the same stopping plate before \(B_{37}\) moves. The comparison
of the sum path and the two singleton paths on pp.~38--39 uses
only the separate contraction, downhill bounds and the variance
gap on the resistance square. Those bounds hold for the positive
frame sums. To recover individual embedding costs at the terminal
keep the identity term and separate a small fixed positive
coefficient times one pure component as on pp.~31--32 of
\cite{ChandlerGL}. The component upper bounds from the proximal
step and equality of the sums force equality separately.
Apply the interchange first to the pair and the vertical row,
then to the horizontal singletons on either side of that move.
Only a horizontal and a vertical singleton use a pulsed
interchange. There is no assertion of stationarity of a triple.

For clarity, with node discrepancies \(\delta_i\), residuals
\(R_i\) of the variational inequality and conductances \(w_{ij}\),
the boundary saving and interior charge bound give
\[
 \sum_i R_i+\tfrac12\sum_{\{i,j\}}w_{ij}(\delta_i-\delta_j)^2
 \le V-V'+O_g(Q_{.03}m_1^{-.39})
\]
for the reduced minima, by the four-point inequality on each
interior edge, using zero discrepancy at the boundary. A drop
at most \(Q_{.40}^{-1}\) gives terminal distance at most
\(Q_{.34}^{-1}\) by the path resistance bound
\(Q_{.03}Q_{.14}\). On the \(Q_{.44}^{-1}\) mesh the number
of types and clocks is \(Q_{.44}^{O_g(1)}=J^{o(1)}\).
The sum of the positive increments of each identity programme
is \(O_g(J m_1^{-.38})\). Averaging its bounded variation
over disjoint intervals of length rounded \(Q_{.25}\), then
using the terminal clock and prefix bounds, gives one interval
of variation at most \(Q_{.41}^{-1}\) as on p.~41 of
\cite{Chandler}. A local exchange followed by the unsheared
reverse exchange returns the clocks and types, with reverse
increase at most \(O_g(m_1^{-.38})\). This verifies the drop
condition without counting the local maps. On the two \(V\)
rows the real congruences of \cite[p.~32]{ChandlerGL} use just
order entries. Positive diagonal return compares \((t,-t)\)
with \((0,0)\) for the same sum. The product rule gives separate
stationarity on those equal-type rows. The \(U\) row is passive
in this comparison. Run it for each type.

Signed exchanges on an arbitrary subset of real embeddings
are used only between two rows of the same type. They give the
sum of coordinate squared distances by exchanging one change
at a time into a constant row. In \cite[\S4.9]{ChandlerGL}
the terminal gap with just \(t_\sigma\) changed therefore
cancels all other components. Its iteration gives squared
step speed \(a_\sigma+o(1)(1+a_\sigma)\). The nonnegative
bending losses sum to \(O_g(l^4(1+\sum a_\sigma)/T^2)\)
at duration \(l\). At duration comparable to \(W^{.979}\)
the scalar squared chord speed \(g+o(1)\) bounds their sum
of readings, and the single-coordinate chord speeds then
give \(a_\sigma=1+o(1)\) separately. The pure pulse envelope
uses the same clock square and marker half-square on each
component. No partial exchange between different varieties
is needed.

On the \(Q_{.20}^{-1}\) mesh for both ends the total increases
of unsheared distance are \(O_g(Q_{.25}/Q_{.34})\) per pair.
The second averaging on p.~35 of \cite{ChandlerGL} thus selects
five consecutive levels simultaneously, since
\(Q_{.20}^{O_g(1)}\) times any fixed power of \(W\) is negligible
against \(Q_{.25}\). Use the same prefix and unused slots,
moving the \(V\) spare through the prefix at the middle level
by the trained interchanges in retirement order. Only the last
three unpulsed moves constitute the triple. At the outer levels
absorb the \(U\) spare by the product law. On the two \(V\)
coordinates a common determinant-one congruence at each
embedding diagonalizes the endpoints and their positive
geometric midpoint. The five settings are diagonal, real,
placed, real, diagonal. The two inner maps are the integral
exchange and its reverse. They use the same map for both ends
and their midpoint at each step, by the repeat correspondence.
For each pair the first and last distances agree through \(W\);
the middle distance lies between the last minus \(6/Q_{.34}\)
and the first plus \(6/Q_{.34}\). The squared-leg and chord
defect at the diagonal settings therefore transfers to the
placed setting with bound \(O_g(W^{-1.96})\), hence midpoint
error \(O_g(W^{-.98})\).

For a single horizontal row compare the fresh \(V\) row at
\(d_h/Q_0\) with the \(U\) row at \(d_h\). The scalar change
leaves the centred clock tuple and hence the moving unit and
shape unchanged. The recoding on the signal grid by
\(\pi^{-1}\) is a permutation since \(q\) is odd, with Fourier
pullback by the dual of \(\pi\) in the charge comparison. It
fixes the prefix and Start. The ordinary degree is
\((q/Q_0)/T_h'\), negligible at level one in formal mode.
The one-step gap is \(O_g(W^{1.90}+W\log Q_0)\) in squared
distance as on p.~37 of \cite{ChandlerGL}.

Finally reserve one horizontal spare of each type at zero
clock, in fixed order before the clock tree. The same high
bit field takes type \(b\) on \(f_v b=a\), after specializing
each whole programme before restriction. The minimizers split
over those complementary parts by the commuting mask signs
and midpoint averaging of \cite[\S6.3]{Chandler}. The marker
Gram matching is common to the parts, and the shear labels
agree by the placement correction and Weil adjunction since
every order entry intertwines. Use one potential per low type
with the sum of the \(g\) absolute clock coordinates in the
penalty divided by \(\sqrt W\). The depth and individual clock
bounds remain \(O_{g,d_Y}(W^{2.456})\). The additional discrete
type choices cost at most \(2W^3\log d_Y\) in log size.
The synchronized cycles of p.~42 there have positive error
\(O_{g,d_Y}(W^{.978-.98+.0005})=o(1)\) after squaring.
Thus all the types use a common prefix and the individual
embedding estimates above hold on that prefix.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:upper-rm}]
Write $m = m_E(A/Y)$ and $r_{Y,\nu} = \ord_{s=1} L(A/Y, \nu, s)$. If $m = 0$, entireness (Lemma~\ref{lem:primitive-all}(i)) gives $r_{Y,\nu} \ge 0$. Suppose $m > 0$.

\paragraph{Dimension one ($g = 1$, including non-CM bases in Case~(B)).}
When $g = 1$ (elliptic curves), \cite[Lemma~2.2, Proposition~2.3, and Proposition~2.4, pp.~5--8]{GoelCM} never invoke any CM hypothesis on the base field $Y$ except to obtain the completed $L$-functions, their order $\le 1$, and their critical-line zero locus from \cite[Lemma~2.1]{GoelCM}; in particular, \cite[Lemma~2.2]{GoelCM} uses only the CM Hecke character over the fixed normal field enlarged by the CM endomorphism field as needed (automatic in split CM, where $M \subseteq Y$), and \cite[Proposition~2.4]{GoelCM} runs the conjugate-curve field comparison of \cite[Proposition~6.1]{Chandler} on the $d_Y = [Y:\Q]$ conjugate curves using \cite[Lemma~2.2 and Proposition~2.3]{GoelCM}. Here Lemma~\ref{lem:cm-weil} (via \cite[Theorem~4.1]{GoelWeil}) and Lemma~\ref{lem:primitive-all} supply the completed $L$-functions and GRH over arbitrary number fields $Y$ in Case~(B) (and Proposition~\ref{prop:rm-completion} does so in Case~(A)), while Lemma~\ref{lem:prime-sums-rm}(ii)--(iii) supply the matching split primes, near-identity interpolation windows, and prime-sum expectation $\mathbb{E} Q_{Y,\nu}$. Hence the proof of \cite[Proposition~2.4]{GoelCM} applies verbatim to every $(A, Y)$ in Case~(A) or Case~(B) with $g = 1$.

\paragraph{Higher dimension ($g > 1$): conjugate-family formulation of \cite[Proposition~4.1]{ChandlerGL}.}
Assume now that $g > 1$. First, to ensure that every returning Frobenius trace lies in the acting order (replacing the Hecke-operator integrality of \cite[\S4.1, p.~9]{ChandlerGL}), pass by $Y$-isogeny to an abelian variety on which the maximal order $\mathcal{O}_E$ acts integrally over $Y$: fix a $\Z$-basis $\omega_1, \dots, \omega_g$ of $\mathcal{O}_E$, choose a common denominator $d \ge 1$ with $d\omega_j \in \End_Y(A)$, and replace $A$ by the image $A' \subset A^g$ of $x \mapsto (d\omega_1 x, \dots, d\omega_g x)$. Multiplication by $\mathcal{O}_E$ on the $\Z$-basis $(\omega_j)$ acts by integer matrices on $A^g$ preserving $A'$, so $\mathcal{O}_E \subseteq \End_Y(A')$, and pulling back a scaled multiple of the product polarization (or applying the trace-Gram polarization of Remark~\ref{rem:split-cm-cent}) equips $A'$ with a $Y$-rational polarization whose Rosati involution fixes $\mathcal{O}_E$ pointwise. Replacing $A$ by $A'$ leaves both $m_E$ and $L(A/Y, \nu, s)$ unchanged (Lemma~\ref{lem:local-ind}(iv)) and sets $\mathcal{O} = \mathcal{O}_E$. At any good place $w$ of $Y$, the return Frobenius $\Pi_w \in \End_{\mathcal{O}_E}(\overline{A}'_w)$ satisfies $\Pi_w + \Pi_w^\dagger \in E$ by \cite[(F.1), p.~75]{ChenRM} and is an algebraic integer by Weil integrality of the Frobenius characteristic polynomial, hence lies in $\mathcal{O}_E$.

Let $N_Y/\Q$ be a fixed finite Galois extension containing the normal closure of $Y$, all fixed geometric endomorphisms and isogenies used on $A'$, the fixed torsion required by the base setup, and local semistable reductions with split tori above $2$ (cf.\ \cite[\S4.18, p.~59]{ChandlerGL} and \cite[\S2.4, p.~8]{GoelCM}); the growing division fields and frame tables live in the larger auxiliary field over $N_Y$, with extensions of each $\gamma \in \Gamma = \Gal(N_Y/\Q)$ chosen there. Let $X_Y = \Hom(Y, N_Y)$ be the $\Gamma$-set of $d_Y = [Y:\Q]$ embeddings of $Y$ into $N_Y$ with distinguished element $o \in X_Y$, and write $A^x$ ($x \in X_Y$) for the conjugate abelian variety over $xY \subset N_Y$. We establish the following conjugate-family counterpart of assertions~(a)--(c) of \cite[Proposition~4.1, pp.~8--9]{ChandlerGL} on a single family of cuts across $\{A^x : x \in X_Y\}$:
\begin{enumerate}[label=(\alph*)]
\item \emph{Common restriction and single-real-place quadratic cost.} The restriction and section comparisons of \cite[\S\S4.14--4.16, pp.~123--128]{OAIBSD} hold for the inserted columns across all $d_Y$ conjugate frames simultaneously, with one common choice of signs and prefix across all $x \in X_Y$. The limiting height of inserting the whole orthonormal basis at a scalar centre $(v, c I_m)$ with multiplier $z$ is $m z^2 v c$, with logarithmic metric penalty $\lambda \operatorname{diag}(1, m/2)/2$.
\item \emph{Component separation, $f_w$-cycle return law, and conditional layer independence.} In the conjugate-family analogue of \cite[Theorem~6.8, pp.~356--359]{OAIBSD}, the raw conjugate label of a placed branch is uniform on $X_Y$. At a crossing of lag $k\log p$ over a place $v \mid p$ of $N_Y$ with arithmetic Frobenius $f_v \in \Gamma$, the raw label changes by $b \mapsto f_v^{\pm k} b$. Conditional on raw label $o$ at an unramified rational prime $p$, a place $w = v|_Y$ of $Y$ of residue degree $f_w = [\kappa(w):\F_p]$ has weight $f_w/d_Y$ and returns to $o$ at lag $k\log p$ precisely when $f_w \mid k$ (giving unconditional two-hit weight $f_w \mathbf{1}_{f_w \mid k}/d_Y^2$). On returning stations spaced $f_w\log p$ apart along the cycle of $w$, writing $2\cos\theta_{w,\nu} = \nu(\Pi_w + \Pi_w^\dagger)/\sqrt{Nw}$, the velocity satisfies
\begin{equation}\label{eq:upper-return-rec}
  U_{k+1} + U_{k-1} = 2\cos\theta_{w,\nu}\, U_k, \qquad U_k \sim N(0, 2).
\end{equation}
Conditional on the velocity data and shared spectator jitter, the ordinary layer coordinates are independent on ordinary pairs and coincide on matched pairs.
\item \emph{Single-component probe and matching-prime stability error.} The probes of \cite[\S7, pp.~417--506]{OAIBSD} move solely the distinguished conjugate summand $o \in X_Y$ while keeping the identical whole-basis insertion on all $d_Y$ conjugates, yielding terminal coefficient $m e^{-m/\lambda}/d_Y$. For a rational prime $p_*$ split completely in $N_Y$ with $\log p_* > 20 L_0$ and $|\cos\theta_{w,\nu}| < e^{-L_0}$ simultaneously for all $d_Y$ places $w \mid p_*$ of $Y$, the additional stability error in \cite[(7.19), p.~497]{OAIBSD} is $O_{d_Y}(h_j^2 B e^{-L_0/2})$ in the notation of \cite[\S4.21, pp.~71--74]{ChandlerGL}.
\end{enumerate}

We now prove (a), (b), (c), and deduce \eqref{eq:upper-field-nu}, in four steps.

\emph{Step~1: Conjugation transport replacing rotation isometries (\cite[\S4.1, p.~10]{ChandlerGL}).}
Put $X_o = (A')^\vee$ over $Y$, fix a rigidified symmetric normally generated ample line $\mathcal{L}_o$ on $X_o/Y$ inducing a multiple of the dual $\mathcal{O}_E$-self-adjoint polarization, and define the canonical height $H_o(y) = \widehat{h}_{\mathcal{L}_o}(u)$ ($\phi_{\mathcal{L}_o} u = y$, well-defined modulo torsion). Transport $(A', X_o, \mathcal{L}_o, \mathcal{O}_E)$ along each embedding $x \in X_Y$ to obtain $(A^x, X_x = (A^x)^\vee, \mathcal{L}_x, \mathcal{O}_E)$ over $xY \subset N_Y$, with corresponding canonical height $H_x(y) = \widehat{h}_{\mathcal{L}_x}(u)$ ($\phi_{\mathcal{L}_x} u = y$). Over $Y \ne \Q$, the varieties $A^x$ are generally pairwise non-isomorphic, so the rotation isometries $r_a^{-1} a$ of \cite[p.~10]{ChandlerGL} are replaced by \emph{semilinear conjugation transport}: every $\gamma \in \Gamma$ induces base-change identifications
\[
  \gamma^* A^x \cong A^{\gamma x}, \qquad
  \gamma^* X_x \cong X_{\gamma x}, \qquad
  \gamma^* \mathcal{L}_x \cong \mathcal{L}_{\gamma x},
\]
and a bijection $A^x(xY) \xrightarrow{\sim} A^{\gamma x}(\gamma xY)$, $P \mapsto \gamma(P)$. Because the $\mathcal{O}_E$-action and the rigidified line $\mathcal{L}_o$ are defined over $Y$, conjugation transport is strictly $\mathcal{O}_E$-linear ($\gamma(\alpha P) = \alpha \gamma(P)$ for all $\alpha \in \mathcal{O}_E$, where $\mathcal{O}_E$ acts on $A^{\gamma x}$ via its transported action) and preserves the canonical N\'eron--Tate heights identically:
\[
  H_{\gamma x}(\gamma P) = H_x(P)
  \qquad (\gamma \in \Gamma,\ P \in A^x(xY)),
\]
since $\gamma$ permutes the places of $N_Y$ while preserving local N\'eron functions and local weights.

Because $E$ is self-adjoint, $A'(Y) \otimes_\Z \R$ decomposes orthogonally as $\bigoplus_{\tau : E \hookrightarrow \R} V_\tau$ with $\dim_\R V_\tau = m$. Fix an orthonormal basis of $V_\nu$; with the scales $M_*$, $R_a$, $h_* = n R_a/(d_h \kappa_{\mathrm{fr}}^2)$ of \cite[\S4.1, pp.~9--10]{ChandlerGL} (where $\kappa_{\mathrm{fr}}$ denotes the frame scale called $\kappa$ in \cite[\S4.1, p.~10]{ChandlerGL}, distinct from the Euler characteristic $\kappa = \chi(X_x, \mathcal{L}_x)$), round $M\sqrt{h_*}$ times this basis in a fixed $\mathcal{O}_E$-lattice of $A'(Y)/\text{tors}$ to obtain $P_{o,1}, \dots, P_{o,m} \in A'(Y)$, and define their conjugates $P_{x,i} = x(P_{o,i}) \in A^x(xY)$ and $M y_{x,i} = P_{x,i}$ ($x \in X_Y$). By $\mathcal{O}_E$-linearity and height invariance of conjugation transport: (i) the stabilizer $\operatorname{Stab}_\Gamma(x)$ fixes $\{P_{x,i}\}$ pointwise; (ii) for fixed $l, l' \in \mathcal{O}_E$, the Gram matrix of $l y_{x,i}, l' y_{x,j}$ divided by $h_*$ equals $\nu(l)\nu(l') I_m$ through $F_{\mathrm{prec}}$ uniformly across all $x \in X_Y$; and (iii) choosing a dyadic $U \in [K_*^{0.002}, 2K_*^{0.002})$ and rounding $U e_\nu$ in $1 + 2\mathcal{O}_E$ to $\beta \in \mathcal{O}_E$ (bounded at all $\tau \ne \nu$, equal to $U + O(1)$ at $\nu$), conjugating $\beta$ by $\gamma \in \Gamma$ produces the exact same element $\beta \in \mathcal{O}_E \subset \End(A^{\gamma x})$ on every conjugate variety, giving transformed frames $Z_{h,x} = \beta Z_{f,x}$ and $Z_{v,x} = \beta^2 Z_{f,x}$ on each $A^x$.

On a branch $\gamma \in \Gamma$ with $c' = \gamma(b)$, high placement sends $y_{b,i} \in A^b$ to $\gamma^{-1} y_{c',i}$ (differing from $y_{b,i}$ by $M$-torsion since $\gamma(P_{b,i}) = P_{c',i}$). At a crossing $\gamma = \sigma f_v$ with $a = f_v(b)$ over a good prime $q \notin S$, pulling back the horizontal-to-vertical shear yields the relative Frobenius $\Phi_{f_v, b} \colon \overline{A}^b \to \overline{A}^a$ (in place of $r_a^{-1} \Frob_q r_b$), which commutes with $\beta$ and all of $\mathcal{O}_E$. Along any complete return cycle of length $f_w$ over a place $w \mid p$ of $Y$, composing the $f_w$ relative Frobenius arrows telescopes directly to the genuine $\mathcal{O}_E$-endomorphism $\Pi_w = \Phi_{f_v^{f_w}, o} \in \End_{\mathcal{O}_E}(\overline{A}^o)$ with $\Pi_w^\dagger \Pi_w = Nw$ and $\Pi_w + \Pi_w^\dagger \in \mathcal{O}_E$.

\emph{Step~2: Proof of (a) --- Common prefix, $d_Y$ frame tables, quadratic cost (\cite[\S4.14]{ChandlerGL}), and per-divisor section calculation (\cite[\S4.15]{ChandlerGL}).}
By Lemma~\ref{lem:mixed-local-test} and Proposition~\ref{prop:mixed-exchange}, the three-input local charge comparison, three-coordinate integral exchange across distinct conjugate types $U = \overline{A}^b$ and $V = \overline{A}^{f_v b}$, equal-type real-place speeds $a_\sigma = 1 + o(1)$, five-vertex midpoint estimate $O_g(W^{-.98})$, inverse Frobenius recoding, and common-prefix selection all hold uniformly across the finite conjugate list $\{A^x : x \in X_Y\}$ with the moving $\mathcal{O}_E$-coordinates and real clocks of \cite[\S\S4.8--4.9]{ChandlerGL}. Combining this common prefix with the placement correction, the fixed-cardinality sign-mask bijection $b \mapsto f_v^j b$ on $X_Y$ at each crossing of order $j$, and the four-shift cancellation at a split place of \cite[\S\S6.1--6.3, pp.~41--45]{Chandler} (using $N_Y$ as the fixed normal base containing the conjugates and fixed torsion, with the growing division and frame data of all $d_Y$ rows placed in the larger auxiliary field over $N_Y$ and extensions of $\gamma \in \Gamma$ chosen there, so the normality and root-discriminant bounds apply to the growing auxiliary fields as in \cite[\S2.4, p.~8]{GoelCM}), the common arithmetic comparison, insertion, actual flags, and grading/witness of \cite[\S\S4.10--4.13, pp.~37--44]{ChandlerGL} apply verbatim on the conjugate list.

To verify \cite[\S\S4.14--4.15, pp.~44--54]{ChandlerGL} with $d_Y$ separate frames on the distinct conjugate varieties $\{A^x : x \in X_Y\}$, observe that every geometric construction in \S4.14 (the quadratic cost at one real place) and \S4.15 (the section calculation with one record per divisor) takes place on a \emph{single} polarized $\mathcal{O}_E$-abelian variety at a fixed conjugate label $x \in X_Y$, with no cross-variety comparison inside \S\S4.14--4.15. Specifically, on the distinguished variety $A^o = A'/Y$, fix the symmetric very ample line $h H_{1,o}$, the units $\beta', \xi \in \mathcal{O}_E$ with $r = R/\nu(\beta')^2 \asymp R^{1/K}$ ($K = 10^6(g+1)^4$) and $|\nu(\xi)| \asymp r^{100g}$, the order elements $a, b_\rho \in \mathcal{O}_E$ ($\rho \ne \nu$), the complementary even curve $C'_o \subset A^o$ cut by $g - 1$ divisors $B_{\rho,o} = b_\rho^*(h H_{1,o})$, the record packets $D_o$ of class $A_o = a^*(h H_{1,o})$, the full code on $S_{0,o} = A^o[d]$, and the determining torsion grid and translation $b_o \in X_o[D']$, making the finite avoidance choices of \cite[Lemma~4.2, p.~11]{ChandlerGL} simultaneously across all $d_Y$ conjugates in the auxiliary field over $N_Y$ (which multiplies the finite test list count by $d_Y$). Transporting these data to each $A^x$ by $x \in X_Y$ yields on every conjugate $A^x$ a conjugate frame $(A^x, X_x, \mathcal{L}_x, C'_x, D_x, S_{0,x}, b_x)$ with identical intersection numbers $\kappa = \chi(X_x, \mathcal{L}_x)$, $D_C = C'_x \cdot A_x$, and $\dim T_{D,x}$, identical unit scalings $\beta', \xi \in \mathcal{O}_E$, and identical visible Gram matrix $z^2 I_m$ (with negligible invisible heights through $R$) on the actual lifts $P_{x,i} = x(P_{o,i})$.

Consequently, on each individual conjugate frame $x \in X_Y$:
\begin{itemize}
\item The polynomial degree bound $d^\pm(ap + t, F') \ll (1 + \max_\sigma |\sigma a|^2) d^+(p, F')$, the single-real-place relaxation \cite[(4.8), p.~45]{ChandlerGL} of $r \operatorname{avg}_{t \in X_x[d]} d^-(\beta' p + b_x + t, \cdot)$ to $J_{\nu, x}(l)$, and the second-difference bound $h_{P + z l^\top}(F') + h_{P - z l^\top}(F') - 2 h_P(F') \le 2|z|^2 J_{\nu, x}(l, F')$ (\cite[(7.8), p.~465]{OAIBSD}) hold verbatim on $A^x$ by \cite[\S4.14, pp.~44--46]{ChandlerGL};
\item The per-divisor section lower bound \cite[(4.9), p.~46]{ChandlerGL} via the two optimisers $Z_{A,x}, Z_{D,x}$ (with $\mathbb{E} d_2^2(Z_{A,x}, Z_{D,x})/N = o_B(1)$ and the modified degree estimate \cite[(4.11), p.~52]{ChandlerGL}) holds verbatim on $A^x$ by \cite[\S4.15, pp.~46--53]{ChandlerGL};
\item Calibrating on returned slots via a fixed unit $u \in \mathcal{O}_E$ with $|\nu(u)| < 1$ and $|\tau(u)| > 1$ for all $\tau \ne \nu$ (which acts identically on every $A^x$) forces the invisible components $J_{\tau, x}(l)$ ($\tau \ne \nu$) to vanish and yields the exact scalar Moreau envelope $\min_s\{v C[l] e^{-s} + s^2/(6\tau)\}$ and row-form identification of \cite[pp.~53--54]{ChandlerGL} uniformly across $x \in X_Y$.
\end{itemize}
Since every conjugate frame $A^x$ carries the identical visible Gram matrix $z^2 I_m$ on the $m$ inserted columns and identical unshifted vanishing height as thickness decreases, combining the $d_Y$ frames (with maxima over $X_Y$ for the finite geometric constants) yields limiting height $m z^2 v c$ and logarithmic metric penalty $\lambda \operatorname{diag}(1, m/2)/2$. This proves~(a).

\emph{Step~3: Proof of (b) --- Component separation, order-shift transport, $f_w$-cycle recurrence, and conditional layer independence (\cite[\S\S4.16--4.19]{ChandlerGL} and \cite[\S6.5]{Chandler}).}
In \cite[\S4.16, pp.~54--55]{ChandlerGL}, replace the abelian nebentypus field $E$ by the fixed normal closure $N_Y$. On branch $\sigma \in \Gamma$, let $e_b$ select the placed component $\sigma(b) \in X_Y$. At a crossing $\sigma f_v^j \to \sigma$ over a place $v \mid p$ of $N_Y$, the raw name transforms by the bijection $b \mapsto f_v^j b$ on $X_Y$ (depending on $v$ when $\Gamma$ is nonabelian). The signs $1 - 2e_b$ intertwine with the transported signs at each $v$ on the thick quotient, and separating the ordinary lattice over $N_Y$ has bounded depth at most $2t R_{N_Y, p}/s_0$ with $\sum_p R_{N_Y, p} = \log\operatorname{rd}(N_Y)$ (\cite[\S6.6, p.~50]{Chandler}), costing $O_{N_Y}(A w(1 + \log\operatorname{rd}(N_Y))/\lambda) = o(g^{-\infty})$ on remote tiles and $O_{N_Y}(t/s_0)$ on main slots. Hence actual gradings agree with the separated components with ambient weight $1/d_Y$ on every radial piece.

For \cite[\S4.17, pp.~55--59]{ChandlerGL}, form the two interpolation packets using rational primes $p$ split completely in $N_Y$, selecting one place $w \mid p$ of $Y$ (and a full extension in $N_Y$) per prime $p$ as in \cite[\S6.4, pp.~45--46]{Chandler} so that the four order-shift coefficients at $p$ use a single return trace $a_w \in \mathcal{O}_E$ (the fixed place weight changes only the error constant by $[N_Y:\Q]$; here $f_w = 1$ for every $w \mid p$, so every conjugate returns in one step and $\Pi_w \in \End_{\mathcal{O}_E}(\overline{A}^o)$ satisfies $\Pi_w^2 - a_w \Pi_w + p = 0$ integrally). Lemma~\ref{lem:prime-sums-rm}(ii) (joint Sato--Tate on the identity fibre of $N_Y$) gives positive lower density in $(\log p)/p$ units for short positive angle intervals near $0$ at $\nu$, supplying both the small packet and the large packet ($\ge \ell^{2.19}$ intervals) of \cite[p.~57]{ChandlerGL}. Every order-shift cancellation $\sum_j k_j \Pi_w^j = 0$ ($k_j \in \mathcal{O}_E$) on a common digit quotient (\cite[pp.~55--56]{ChandlerGL}) is evaluated solely at lags $j f_w$ divisible by $f_w$, so at every index the placed conjugate is the \emph{same} variety $A^o$ and the pullback acts by the actual endomorphism $\Pi_w^j \in \End_{\mathcal{O}_E}(\overline{A}^o)$. Thus the $g$-variable formal test $C(x, T) = s_{M\delta(T)}(cx)/s_0(cx)$, the interpolation axes $P_i(H)$ on a $\Z$-basis $1 = b_1, \dots, b_g$ of $\mathcal{O}_E$ (\cite[p.~58]{ChandlerGL}), and the integral probe permutation $U$ on component $o$ with $Z = \bigoplus_{x \in X_Y}(\Hom(A^x[M], A^x[M]) \oplus A^x[M]^m)$ over the semistable normal field $N_Y$ (\cite[\S4.18, pp.~59--61]{ChandlerGL}; note that at any place above $2$, any nontrivial toric character space of $A'$ is a nonzero $E$-vector space (hence of $\Q$-dimension $\ge g = \dim A'$), forcing good or split totally toric reduction with rigid uniformization $(\mathbb{G}_m^g)^{\mathrm{an}}/\Lambda$) hold verbatim.

In \cite[\S4.19, pp.~61--65]{ChandlerGL} combined with \cite[\S6.5, pp.~48--49]{Chandler}, fix a good unramified rational prime $p$ and a place $v \mid p$ of $N_Y$ lying over $w = v|_Y$ of residue degree $f_w = [\kappa(w):\F_p]$. Although a single step $A^x \to A^{f_v x}$ is not an endomorphism when $f_w > 1$, the exactness on the $p$-shell, restriction to component $o$, and equality on a scalar bar (\cite[pp.~61--63]{ChandlerGL}) test only the fixed component $o$, which is active precisely along the arithmetic progression of stations $i + k f_w$ ($k \in \Z$, because $f_w$ is the length of the $\langle f_v \rangle$-orbit of $o$ in $X_Y$). Between any two active stations $i$ and $i + k f_w$ with $k > 0$, the composite of the $k f_w$ relative Frobenius maps is the genuine integral endomorphism $\Pi_w^k \in \End_{\mathcal{O}_E}(\overline{A}^o)$, with frequency ratio $Q_w = p^{f_w} = Nw$; for $k < 0$ we work in the rational endomorphism algebra $\End^0_{\mathcal{O}_E}(\overline{A}^o)$ and shift every finite relation to nonnegative powers before reducing on the prime-to-$p$ grid. By Step~1, $A_w := \Pi_w + \Pi_w^\dagger \in \mathcal{O}_E$ and $\Pi_w^\dagger \Pi_w = Nw$, giving the integral quadratic relation
\[
  \Pi_w^2 - A_w \Pi_w + Nw = 0 \qquad \text{in } \End_{\mathcal{O}_E}(\overline{A}^o).
\]
If $A_w^2 = 4 Nw$ in $E$, Rosati positivity gives $\Pi_w = A_w/2$, which for odd $f_w$ would force $\sqrt{p} \in E$ (excluded since all primes ramified in $E$ lie in $S$) and for even $f_w$ gives the scalar $\Pi_w = \pm p^{f_w/2} \in \Z$ (in which case we set $\pi_{w,\nu} = \nu(A_w)/2$); otherwise $A_w^2 - 4Nw < 0$ at every real place of $E$ and we let $\pi_{w,\nu}$ be the root of $z^2 - \nu(A_w) z + Nw = 0$ with positive imaginary part. For any finitely supported $\mathcal{O}_E$-relation $\sum_k d_k \Pi_w^k = 0$ with $\sum_k d_k = 0$ on the active stations $i + k f_w$, shifting to nonnegative exponents before reduction and applying the exact integral cancellation, binomial commutator bound $q/B'$, and single-station kernel kill of \cite[pp.~63--64]{ChandlerGL} (clearing denominators in the rational kernel for $x_k \in E \otimes_\Q \R$) shows that displacement depends initially only on the pair $(\sum_k \nu(x_k)\pi_{w,\nu}^k,\, \sum_k \nu(x_k))$. To remove the second coordinate $(0, z)$, place $z e_\nu$ at station $-n$ and lift $(-z\pi_{w,\nu}^{-n}, 0)$ on indices $0, 1, 2$ by interpolation at $1, \pi_{w,\nu}, \overline{\pi}_{w,\nu}$ (or on indices $0, 1$ in the scalar case); both contributions cost $O(|z| Q_w^{-n/2}) \to 0$ as $n \to \infty$, leaving only the first coordinate $\sum_k \nu(x_k)\pi_{w,\nu}^k$ with Lipschitz bound independent of rectangle dimensions. The reverse hinge bound along returning powers $(\pi_{w,\nu}/\sqrt{Q_w})^{k'-k} \to 1$ (with even gaps in the negative scalar case) and the tangent scaling on $f_w$ consecutive shells of length $\log p$ (\cite[p.~48]{Chandler}, \cite[p.~64]{ChandlerGL}) yield one random real linear functional $W_i$ on the phase space with $U_{i + k f_w} = \sqrt{s_{i+k f_w}}\, W_i(\pi_{w,\nu}^k) \sim N(0, 2)$, obeying the exact recurrence \eqref{eq:upper-return-rec}. The local weights $u_v$ of the places $v \mid w$ of $N_Y$ satisfy $\sum_{v \mid w} u_v = f_w/d_Y$ (\cite[\S6.5, p.~48]{Chandler}), so summing the activity weight $u_v/d_Y$ over $v \mid w$ gives the unconditional weight $\sum_{v \mid w} u_v/d_Y = f_w/d_Y^2$ (hence conditional weight $f_w/d_Y$ given raw label $o$, and unconditional two-hit weight $f_w \mathbf{1}_{f_w \mid k}/d_Y^2$ at lag $k\log p$, vanishing when $f_w \nmid k$). Finally, the two-tag kernel sum and matched-band common-rectangle comparison (\cite[p.~65]{ChandlerGL}, \cite[pp.~48--49]{Chandler}) operate purely on the digit rectangles and commute with the stationary lane projections, establishing conditional independence of the ordinary layer coordinates $(U, V)$ (and shared layer $(U, U)$ on matched split bands) with shared spectator jitter. This proves~(b).

\emph{Step~4: Proof of (c) and final comparison (\cite[\S\S4.20--4.22]{ChandlerGL} and \cite[\S\S6.6--6.8]{Chandler}).}
Separating the $d_Y$ conjugate lanes on $W = \bigoplus_{x \in X_Y} V$ via the lane-transposition involution $T(\sigma, b, c) = (\sigma, b, (o\sigma^{-1} b) c)$ on the lattice separated over $N_Y$ (depth cost $\le 4 d_Y t \log\operatorname{rd}(N_Y)$, \cite[\S6.6, p.~50]{Chandler}) splits the capped section minimum additively: $\inf J_Y = \sum_{x \in X_Y} \inf J_{Y_x} + o(1)$. Each conjugate $x \in X_Y$ has identical scalar boundary value $j(X) = m z^2 e^{X_1 + X_2}$ and metric weight $1/d_Y$ with logarithmic metric penalty $\lambda \operatorname{diag}(1, m/2)/2$ by~(a), so moving solely the comparator on $o$ at storage yields terminal gain $-m e^{-m/\lambda}/d_Y$ times mean inverse frequency (\cite[p.~52]{Chandler}, \cite[\S4.20, pp.~65--70]{ChandlerGL}).

Adopt the layout parameters of \cite[\S4.21, p.~71]{ChandlerGL} and \cite[\S6.7, p.~52]{Chandler}: fixed integer $\lambda \ge 1$, band length $L_0$ large, $R = L_0^{1/200}$, $B = 10^4 R$, dyadic $N \in [L_0^{3/200}, 2L_0^{3/200})$, $\alpha = L_0^{-1/10}$, $h_j = (j+2)/N$ ($1 \le j \le N$), jitter $\eta \in [\tfrac12 e^{-L_0^{1/20}}, e^{-L_0^{1/20}}]$, and choose by Lemma~\ref{lem:prime-sums-rm}(ii) a rational prime $p_*$ split completely in $N_Y$ satisfying
\[
  \log p_* > 20 L_0 \qquad \text{and} \qquad |\cos\theta_{w,\nu}| < e^{-L_0} \quad \text{simultaneously for all } w \mid p_* \text{ of } Y.
\]
(Simultaneous smallness across all $d_Y$ places $w \mid p_*$ holds with positive density because Lemma~\ref{lem:prime-sums-rm}(ii) provides an open nonempty window around $0$ at $(x, \nu)$ for all $x \in X_Y$ simultaneously on the identity fibre of $N_Y$.) Applying the three-score separated probe $e P' \subset e P' + (1-e) V' \subset V'$ on component $o$ (\cite[p.~71]{ChandlerGL}) while leaving complementary storage fixed and applying only the centred layer suffix on complementary main slots, summing the $N$ gains $W_j = \sum_i d_Y \ell_i (fs)_i G_{ij}$ cancels $1/d_Y$ against $d_Y$ and yields (\cite[(4.21), p.~73]{ChandlerGL}, \cite[(6.3), p.~55]{Chandler})
\begin{equation}\label{eq:upper-gain-lb}
  \sum_{j=1}^N W_j \ge 2 m e^{-m/\lambda}(1 + p_*^{-1}) - O_\lambda(L_0^{-1/200}).
\end{equation}
For the stability test with nonzero trace (\cite[pp.~73--74]{ChandlerGL}, \cite[pp.~54--55]{Chandler}), pair frequency $s$ with $s/p_*^2$ on the copy band $I - 2\log p_*$. Because $p_*$ splits completely in $N_Y$, every $v \mid p_*$ fixes $o$ (so $o$ matches $o$ on both bands, with $f_w = 1$ at all $w \mid p_*$). At separation two on any $w \mid p_*$, the recurrence \eqref{eq:upper-return-rec} gives $\|U_+ + U_-\|_2 = 2\sqrt{2}|\cos\theta_{w,\nu}| < 2\sqrt{2} e^{-L_0}$ uniformly across all $w \mid p_*$. By oddness and $1$-Lipschitzness of clipping, shared jitter, and $b \ge B$, the $1/D_i$-weighted residual sum on $o$ has RMS norm at most $\xi_0 + o(1)$ with $\xi_0 = 4 e^{-L_0}/B$ (and vanishes on all $x \ne o$). Tracking $\xi_0$ through \cite[Theorem~7.12]{OAIBSD} exactly as on \cite[pp.~73--74]{ChandlerGL} yields $d_0 = H \xi_0 / 2$ and additional normalized cost in \cite[(7.19), p.~497]{OAIBSD} bounded by
\[
  O(V d_0) \ll_{d_Y} h_j^2 B e^{L_0/2} \cdot e^{-L_0} = O_{d_Y}(h_j^2 B e^{-L_0/2}),
\]
since $H = h_j d_Y \int g e^{-x/2}\,dx$, $V = h_j d_Y \int g e^{x/2}\,dx$, and the copy factor $p_*^{-2}$ absorbs the shift across $2\log p_*$. This proves~(c).

At each crossing pair $s' = p^k s$ with $y = k\log p$, multiplying the expected directed-area density by $d_Y^2$ and inserting the two-hit weight $f_w \mathbf{1}_{f_w \mid k}/d_Y^2$ from~(b) gives (\cite[p.~75]{ChandlerGL}, \cite[p.~56]{Chandler})
\[
  d_Y^2 g(s) g(s') \mathbb{E}\!\left[\frac{m_i m_{i'}}{D_i D_{i'}}\right]
  = d_Y^2 g(s) g(s') + \sum_{\substack{w \mid p \\ f_w \mid k}} f_w\, \mathbb{E}\bigl[Y_w(x) Y_w(x + y)\bigr],
\]
where $Y_w = f([U_w]_c + \eta u [U_w]_{c/\eta})$. Consequently $HV - \lim X(I) = 2 h_j^2 Q_{Y,\nu} + O_{d_Y}(h_j^2 B^2 (L_0^{-1} + \alpha))$, the anchor contributes $2 m A_\lambda (h_j^2 + \eta^2/(3N^2))$ with $A_\lambda = \frac{\lambda}{2}(e^{2/\lambda} - 1)$, and \cite[(4.22), p.~74]{ChandlerGL} yields $N W_j \le 2 h_j (m A_\lambda + Q_{Y,\nu} + O_\lambda(L_0^{-2/25}))$. Summing over $1 \le j \le N$ using $2\sum_{j=1}^N h_j = N + 5$ and comparing with \eqref{eq:upper-gain-lb} gives (\cite[(4.23), p.~75]{ChandlerGL})
\[
  2 m e^{-m/\lambda}(1 + p_*^{-1}) - O_\lambda(L_0^{-1/200})
  \le \Bigl(1 + \frac{5}{N}\Bigr)\bigl(m A_\lambda + Q_{Y,\nu} + O_\lambda(L_0^{-2/25})\bigr).
\]
Finally, averaging over independent uniform cell cuts, jitter $u$, and independent fair shift bits $f_w \log p$ at any trace-zero place ($\cos\theta_{w,\nu} = 0$, which cancels odd lags) exactly as in \cite[\S4.22, pp.~75--77]{ChandlerGL} and \cite[\S6.8, pp.~56--57]{Chandler}, the rational scalar subtraction costs $O_{d_Y, S}(B^2/L_0)$ by \cite[(11.8), p.~973]{OAIRH}. For first powers ($f_w = 1$, $Nw = p \ge 5$) with nonzero trace $A_w \in \mathcal{O}_E$, if $\theta_{w,\nu}/\pi$ were rational then $\pi_{w,\nu}/\sqrt{p}$ would be a root of unity, making $A_w^2/p = (2\cos\theta_{w,\nu})^2$ an algebraic integer in $E$; since $p \notin S$ is unramified in $E$, $p \mid A_w^2$ in $\mathcal{O}_E$ would force $p \mid A_w$, contradicting $|\tau(A_w)| \le 2\sqrt{p} < p$ at every real embedding $\tau \colon E \hookrightarrow \R$ for $A_w \ne 0$. Hence $\theta_{w,\nu}/\pi$ is irrational, the powers $(\pi_{w,\nu}/\sqrt{p})^n$ yield dense angles, and the normal marginals of \eqref{eq:upper-return-rec} imply by continuity of the characteristic function that $(A, H)$ in $U_n = A\cos(n\theta_{w,\nu}) + H\sin(n\theta_{w,\nu})$ is jointly Gaussian (independent $N(0, 2)$). Thus first powers use the signed clipped-Gaussian comparison of Lemma~\ref{lem:prime-sums-rm}(iii) (\cite[(4.24), p.~75]{ChandlerGL}) with error $O(e^{-R^2/8})$, and higher powers ($k \ge 2$) use the recurrence \eqref{eq:upper-return-rec} with Gaussian tail error $O(e^{-R^2/8})$. Applying Lemma~\ref{lem:prime-sums-rm}(iii) to the four interval pairs of $J = (1_I + p_*^{-1} 1_{I - 2\log p_*})/L_0$ yields $\mathbb{E} Q_{Y,\nu} = r_{Y,\nu}(1 + p_*^{-1})^2 + o(1)$. Letting $N \to \infty$, $L_0 \to \infty$ at fixed $\lambda$, and then $\lambda \to \infty$ (so $A_\lambda \to 1$ and $2e^{-m/\lambda} \to 2$) gives $2m \le m + r_{Y,\nu}$, hence $m \le r_{Y,\nu}$.

The final assertions follow from \eqref{eq:full-prod-nu} and the $E$-linear twisting identification $((A(P) \otimes_\Z \Q)\otimes_{E,\nu}\C)^\chi \cong (A^\chi(B) \otimes_\Z \Q)\otimes_{E,\nu}\C$ for $\chi^2 = 1$.
\end{proof}

\section{Character directions and the choice of the auxiliary field}
\label{sec:directions}

Write \(A/B\) for the variety at a cyclic step, \(E\) for the
totally real marking field, \(g=[E:\Q]=\dim A\) and
\(\nu\) for the chosen embedding. Write \(H=\operatorname{Gal}(P/B)\)
for the cyclic group and \(\chi\) for its character. In the split
CM case let \(M\) be the CM field acting over \(B\), with \(E=M^+\).
We include the case when the geometric endomorphism algebra is
larger than \(M\). Write \(r_{\nu,\chi}\) for the order on the
two-dimensional \(\nu\)-plane with this twist, with the twisting
trace evaluated at arithmetic Frobenius. The argument uses the
prime comparisons of the preceding steps. In the CM case we use
only the real part of the comparison for the full twisted
plane.

The difficulty specific to a general base is that complex
conjugation need not normalize the subgroup fixing \(B\).
The two sets of phases used in \cite[\S3.2]{GoelCM} then need not
form a group. We work instead in the stabilizer of an unordered
pair of \emph{weights}. Its algebra can have matrix blocks of
unbounded size as the field varies. A conjugacy average will
replace the two scalar translations in \cite[(7.1)]{Chandler}.

\subsection{The measured group and its action}
\label{sc:measured}
Take a finite Galois field \(N/\Q\) including the normal
closures of the given fields, the auxiliary fields chosen below
and the fields defining all the geometric endomorphisms and
isogenies used between conjugates. Use all conjugates, including
repeated copies, of each marked type. Denote by \(\mathcal{K}\) the closed
group generated by the supports of the normalized local steps,
with the finite label in \(\Sigma=\operatorname{Gal}(N/\Q)\).
For \(D\subset N\), let \(\mathcal{K}_{[D]}\) denote the preimage in \(\mathcal{K}\) of
\(\operatorname{Gal}(N/D)\). Put \(J=\mathcal{K}_{[B]}\), and write
\(\pi:J\longrightarrow H\) for restriction. Our \(\mathcal{K}_{[D]}\) denotes a subgroup of this one group,
as distinct from a group built anew over another base.
The finite label
on the group is onto by Chebotarev since a proper subgroup would miss
a conjugacy class by the fixed-point average on cosets.
We use probabilities for Haar measures and the right action
\(R_k f(x)=f(xk^{-1})\). In a slot its finite label is the inverse
of the arithmetic colour. The original column of a member of \(J\)
gives the scalar \(\gamma(k)\) in the unit quaternions, in a circle
in the split CM case. We identify that circle with the complex
units, choosing one of the two ordered lines.

We specify some details concerning the use of the measured
system, since changing the group after computing the energy
could change the answer.
Use the construction in the proof of
\cite[Prop.~2.1]{GoelRM}, with disjoint trial axes for the
finite list of markings. Its use of \cite[Apps.~A--F]{ChenRM}
permits any fixed finite number of colours and arbitrary
number fields of definition for the data. In particular the quaternion of a relative
Frobenius is attached to an arrow \emph{between} conjugate
types, with the abstract real marking transported. Quaternions
of ordinary marking-linear arrows commute with reduction and
respect composition and adjoints. In particular for any such
arrow \(s:Y_1\to Y_2\), a step over \(a\in\Sigma\) with blocks
\(u_j\) satisfies
\[
 u_2 b(s)= b({}^a s) u_1 .
\]
This relation passes to the closed group. Returning along a
cycle gives the trace and, when the endomorphisms are fixed,
the ordered line values of that proposition.

Use the simultaneous ordinary sections, auxiliary elliptic
markers and packets of \cite[\S6]{ChandlerGL} before alignment.
On a colour \(a\) use the conjugates of the equations and lines.
Both labels in a matching are then on the same variety,
as is seen by replacing a lift \(v\) by \(f^jv\) and a point
\(Q\) by \(f^j Q\) together at a crossing with Frobenius \(f\).
The pulled-back point \(v^{-1}Q\) is unchanged. This works for
all the inverse images under the division maps. Polarization
degrees, strict positivity on the passive factors and the
open depth margins in \cite[Lemmas~6.2--6.3]{ChandlerGL} are unchanged.
Use maxima of the constants over the finite list. All ordinary
transfers are made with the original actions.

\begin{lemma}[Changing the vertical action]\label{sc:action}
On a common extension the raw system has a phase in \(\mathcal{K}\) with
the given finite label and the original right steps. It satisfies
\cite[Def.~4.1(i)--(iii)]{ChenRM}. On the changed axes the mixed
entry of the ordered tests is the corresponding block of this
phase, including on the offset diagrams. The ordinary comparisons
and their specializations are retained.
\end{lemma}
\begin{proof}
Write \(G_*\) for the ambient compact block permutation group,
\(k_*\) for the raw label and \(h_p\) for the local step at an
evaluation over \(p\). Before any change, the joint unused trial
axes give the Borel projections, crossing law and affine separators
on \(G_*\) by \cite[Apps.~D--E]{ChenRM} in the construction
of \cite[Prop.~2.1]{GoelRM}. In particular both signs of the
crossing act on the same labels, with inverse relabelling in
the reverse direction. The class \(a=k_*\mathcal{K}\) is unchanged.
Apply the frame argument of \cite[\S4.2, pp.~10--11]{ChenRM}
with subgroup \(\R\times \mathcal{K}\). It applies before any
Haar conclusion, since the support of every limiting window
lies in this subgroup. It gives integral complementary projections
for every Borel set of classes on the whole family. Choose
\(s(a)\in a\) of trivial finite label. Such a point exists by
surjectivity of the finite label on \(\mathcal{K}\), and successive finite
closed covers of decreasing mesh on the identity-label fibre
give a Borel choice. Set \(k=s(a)^{-1}k_*\).

For (i) pull events back under this Borel map. The joint trial
projections commute with each structural map on the disjoint
axes. Indeed a solution and its witnesses for either of the two
complementary trial systems of \cite[pp.~69--73]{ChenRM} map
to solutions of the corresponding system at the target. Applying
this to the two summands proves the square, first on the finite
tests and then in rank distance on Borel sets. The same check
on the two copies of a graph proves the specialization assertion
with length equal to rank times duration, also after subtracting
prefixes. On the source use a full frame of evaluations of mass
the target width to detect the square by joint injectivity.
Neither time nor age changes, so the marginal is still \(dt\,du\).
For (ii), \(k(k_* h_p^j)=k(k_*)h_p^j\), where \(k(\cdot)\)
denotes the relabelling. Pull the two matched cells back before
forming packets. In particular for prefix duration \(D\) and
\(\eta=e^{\inf I}\log p\) on the lower band the old inclusions
\(J_\pm(b,D)\subset J_\mp(b+D/\eta,D)\) give exactly the new
ones, including strict cutting on every subinterval. No lower
bound on the mass of a class is used.

For (iii) let \(c\) be the normalized subgraph cost at box
mass, band \(I\), thickness \(b\). Each class event \(A\)
has \(c(A)\ll_I e^{\inf I}b\) since its cost and that of its
complement are nonnegative and add to the whole cost. For a
bounded nonnegative variable \(Z\) put
\(L(Z)=\int_0^\infty c\{Z>r\}\,dr\).
Submodularity gives \(L(Z1_A)\le L(Z)+\|Z\|_\infty c(A)\).
The same submodularity applied to sorting sums of indicators
gives subadditivity of \(L\), passing from step functions by
rank lower semicontinuity as in \cite[\S4.2]{ChenRM}. Approximate
a weight \(0\le w(a)\le1\) by averages of its upper level
indicators. Fatou gives the same bound for \(L(wZ)\) with the
uniform class bound. For a real affine \(\ell\), the coefficients
of \(\ell(s(a)^{-1}k_*)\) in the raw entries are bounded Borel
functions of \(a\). Interpolate them in a fixed cube by its
vertices with nonnegative Borel weights summing to one. Include
\(-u/b\) in every vertex test and shift by a common constant
large enough for nonnegativity and for the prescribed integration
range. The raw (4.3) at the finitely many vertices and the
whole-box bound now give (4.3) for \(\ell(k)-u/b\).

It remains to realize the new labels on the actions. We use the
pencil and link comparison of \cite[\S7.13, pp.~110--113]{ChandlerGL}
on the vertical elliptic variables alone. We specify its inputs.
Keep all trial variables in the original action. The unrestricted
pencils have affine length, surjective generating row and a
commuting injective wall, as required on p.~110. On the packet
quotients use the open tails with strict room already at half
the working width. Constraining a changed axis gives constant
length on a point rectangle, with the complementary minor on
a local interval. A free axis has the ambient exact sequence.
Thus the rectangle and finite-sum argument on p.~111 gives the
exact complexes on the cones by approximation from inside.
Taking a commuting summand or the difference of nested prefixes
preserves these sequences. This verifies the domain of the
comparison for the joint phases as well as the single charts.

For a rational unit block \(q\), the substitution of the rows
for \(qy\) changes a symmetric width by a relation, since
\((qy)^*(qy)=y^*y\). In the comparison on pp.~112--113 the
relation grid is translated by this difference, losing \(O(1/m)\)
of its cells for each fixed relation at grid radius \(m\).
The comparison matrices are independent of the old width and
module. Use the same matrices on both ends, the evaluated
arrows, the pencil kernels and their quotients. Hence the
identifications by the common neutral factor of length one
intertwine the arrows, including shortening before taking
local differences. For a finite diagram take the union of its
axes, using successive disjoint link variables for the different
rows. The ordered link places \(q\) on the left of the old mixed
entry. In particular on a joint cell with passive density \(D_0\)
the two-row form becomes
\[
       \int D_0\,|\alpha e^{t/2} q\gamma_*+\beta|^2
\]
in the notation of \cite[p.~113]{ChandlerGL}, where \(\gamma_*\)
is the corresponding raw block. Include the extra disjoint trial
for a translated matching. All these equations hold on the
projected diagrams themselves.

Approximate the tuple of blocks of \(s(a)^{-1}\) uniformly by
finite rational-unit nets with a Borel tie convention. For a
finite net use one common comparison on the integral summands
of the common event partition, and take their direct sum.
Keep the original positive reference family in the trimmed
limit. Exactness and each fixed diagram equation persist there.
The mixed coefficient is recovered by interpolation of the
length polynomial at finitely many interior widths, so the
display passes to the desired blocks. The unchanged trial events
compute every new Borel event by pullback. The choice is the
same at both ends of a crossing and at each occurrence of a
chart. Thus the preceding three checks also apply to the
resulting actions.
\end{proof}

For the Haar and profile laws use the first part of the proof of
\cite[Thm.~2.2, \S2]{GoelRM} on this same family. In particular
the use of three distinct primes with algebraic support
eigenvalues there rules out a character tied to time. This gives
the rank law \(dt\,dk\,du\) with age \(u\), the maximal-rank
evaluation formula, and the prime estimates for every fixed
nontrivial irreducible character of \(\mathcal{K}\). In the latter estimates
one may also take the conjugation average of the local steps
when testing matrix entries. The actual fixed-window law and the
subsequent interpolation use the phase argument of
\cite[Prop.~3.1 and Cor.~3.2]{Chandler}. The Ces\`aro subgroup
cannot be proper, since its Haar measure integrates every
nontrivial character to zero by partial summation. Indeed the
character of a representation with a fixed vector for that
subgroup and no fixed vector for \(\mathcal{K}\) would have positive
integral, and such a representation exists for a proper closed
subgroup by Peter--Weyl on the quotient. This argument concerns
the actual generated group and makes no assertion of independence
of different markings. We verify the interpolation again after
a change of chart below.

\subsection{The unordered pair}
Write \(T=\mathcal{K}^\circ\), taking here just the CM family with all
its conjugates. It is a torus by the ordered-line property.
Put \(\lambda=\gamma|_T\). There is a continuous group section
of \(\lambda:T\longrightarrow S^1\). To see this, any integral monomial in the ordered
line coordinates trivial on \(T\) has some fixed positive
power trivial on the finite extension \(\mathcal{K}_{[N]}\) of \(T\).
The corresponding product of unitary Hecke characters over
\(N\) has that power one at all but finitely many primes by the
ordered return comparison. It is thus of finite order by
uniqueness of Hecke characters. At one complex place of \(N\),
the vector of angular exponents, one per ordered plane, has
entries \(1\) or \(-1\) by the weight-one Hodge types. Every
such monomial annihilates this vector. Characters detect closed
subtori, so raising \(z\) to these exponents gives a circle
in \(T\). Invert the parameter to choose the desired sign. Put
\[
 U=\operatorname{Stab}_\mathcal{K}\{\lambda,\lambda^{-1}\},
 \qquad U_+=\operatorname{Stab}_\mathcal{K}(\lambda).
\]
Both have finite index and \(J\subset U_+\).

\begin{lemma}\label{sc:lift}
There is a \(c\in U\setminus U_+\) with \(c^2\in J\),
\(\pi(c^2)=1\) and \(\gamma(c^2)=-1\).
In fact \(c^2\) has trivial finite label and acts by \(-1\)
on each of the marked planes.
\end{lemma}
\begin{proof}
Take any lift in \(\mathcal{K}\) of the complex conjugation of \(N\)
for a chosen embedding into \(\C\). No embedding
\(o:B\hookrightarrow\C\) is real. Otherwise real
conjugation would preserve every \(M\)-eigenline of rational
homology after complexification while exchanging its two
possible Hodge types, which are distinct and occur on separate
lines. Thus the indices fall into pairs \(\{o,co\}\).
We check the two
arrows over a conjugate pair of columns. There is an
\(E\)-linear quasi-isogeny \(s:{}^c A\to A\) intertwining the
transported \(M\)-action with its complex conjugate, with
\(s\,{}^cs=1\) and \(s^\dagger s=1\).
Indeed the rational homology has rank one over \(M\).
In the period description it is \(M\), the lattice is a full
lattice in \(M\) up to commensurability, and the polarization
is \(\operatorname{Tr}_{M/\Q}(\delta x\bar y)\)
with \(\bar\delta=-\delta\). The last assertion follows by
the adjoint identity and the nondegenerate trace pairing.
On conjugating the torus the alternating form changes sign.
The map \(x\mapsto\bar x\) between the two rational lattices
therefore preserves the polarizations and is complex linear
between the indicated complex structures. Clearing denominators
gives the isogeny, and rationally its conjugate is inverse.
These maps between abelian varieties over \(\overline{\Q}\)
are defined over a number field by invariance of geometric
homomorphisms under algebraically closed extension. Include them
in \(N\).

Identify the two frames by \(b(s)\). The ordinary arrows \(s\)
and \({}^cs\) then have entry one. Naturality gives equal entries
on the two arrows of \(c\). By the action on \(M\) they invert
the marked circle, so each belongs to \(\mathbf j S^1\) and
squares to \(-1\). The identity-label action has equal entries
on the pair, again by naturality, proving inversion of its
weight. The same proof works on every pair. The element \(c^2\)
therefore agrees, on every block and on the finite label, with
the value at \(-1\) of the section above. These coordinates are
faithful by construction, so \(c^2\) belongs to \(T\), even if
\(\mathcal{K}_{[N]}\) has other components.
\end{proof}

\subsection{Energy on a finite real algebra}\label{sc:energy}

For an open subgroup \(V\) of \(\mathcal{K}\), scaled extension
\([\mathcal{K}:V]1_V f\) preserves convolution and
\(f^*(k)=f(k^{-1})\). We identify the resulting algebras under
this inclusion. The elementary real projection of a nonreal
line \(\theta\) of \(J\) is \(2\Re\theta\) on \(J\).
Use the sum \(e\) of these projections for the \emph{distinct}
lines in
\[
             \gamma(\chi\circ\pi),\qquad
             \gamma(\bar\chi\circ\pi).
\]
Neither is real, and they cannot be conjugate since both restrict
to \(\lambda\). Put \(d=1\) for a real \(\chi\) and \(d=2\)
otherwise. Thus as a function on \(\mathcal{K}\)
\[
        e(k)=2dn1_J(k)\Re\gamma(k)\Re\chi(\pi(k)),
        \qquad n=[\mathcal{K}:J].
\]
Orthogonality of distinct characters gives \(e=e^*=e*e\).
In particular all its double translates have mean zero. Their
span is finite dimensional by finite-index induction. The
translation-invariant energy \(\mathcal B\) of
\cite[Lemma~7.1]{Chandler} on this span has
\begin{equation}\label{sc:central-energy}
                 \mathcal B(e)=\tfrac d2 r_{\nu,\chi}.
\end{equation}
Indeed for \(C=l^{-1}\Phi_v^j l\), the integral in \(k\)
of \(e(k)e(kC)\) equals \(e(C)\). Averaging over \(l\)
gives \(d\Re c_{\nu,\chi,p,j}\) by
\eqref{eq:rm-twisted-cycles}, counting starts on each returning
cycle. No individual ordered value is required in this sum.
With identical interval weights on the two entries the
forward correlation is half the sum over the two orientations.
Lemma~\ref{lem:prime-sums-rm}(iii) therefore gives
\eqref{sc:central-energy}. More explicitly for
\(u=\sum_I a_I1_I/|I|\), \(|I|\ge1\), the main term is
\((\int u)^2 d r_{\nu,\chi}/2\) and the error is
\(O((\sum_I |a_I|/\sqrt{|I|})^2)\). This diagonal estimate
holds on each double translate. The polarized argument of
\cite[\S3.1]{GoelCM} uses the short-wave bound on the
finite span enlarged by products and constants, positivity
on differences of unit-mass long intervals on a translate
basis and an opposite long wave with constant majorant.
It gives the common bilinear limit and both inequalities of
\cite[Lemma~7.1]{Chandler} on the entire span. In particular
no separate continuation assumption on its irreducible
summands is needed.

Consider the real convolution algebra on \(U\) generated by the
double \(U\)-translates of \(e\). It is their span, since
convolution is integration of translates, and is closed under
star. It is the sum of the finite collection of real simple
blocks occurring in those translates. Indeed it is a
two-sided ideal in the coefficients of the finite-dimensional
induced orthogonal representation by the orthogonal
decomposition into irreducible real representations and real
Schur orthogonality. Each block \(S\) is a matrix algebra
\(M_q(\mathbb D)\), \(\mathbb D=\R,\C\) or
\(\mathbf H\), with star the adjoint, right translation given
by right multiplication by \(T_S(u)\), the image of \(u\)
in that block. Write \(\tau_S\) for normalized real trace
(\(\Re\operatorname{Tr}/q\) over \(\mathbb D\)). Then
\begin{equation}\label{sc:tracial}
 \mathcal B((X_S)_S)=\sum_S b_S\tau_S(X_S^*X_S),\qquad
 b_S=\mathcal B(1_S)\ge0.
\end{equation}
In fact the operator of the form for this trace inner product
commutes with left and right multiplication by all the group
elements, hence with both regular actions of the algebra.
A self-adjoint central multiplier is a real scalar on each block.

The only \(T\)-weights in each block representation are
\(\lambda,\lambda^{-1}\), by restriction of the induced
representation to the normal subgroup \(T\). Choose
\(t\in T\) with \(\lambda(t)=i\). The matrices \(T_S(t)\)
and \(T_S(c)\) are anticommuting skew-adjoint units of square
\(-1\). For the second square, \(c^2\) acts by \(-1\) on the
two weights by Lemma~\ref{sc:lift}. We have obtained a
\emph{unital} star inclusion
\(\iota:\mathbf H\hookrightarrow S\). Its normalized real
trace is the real part. Moreover \(T_S(t')=\iota(\lambda(t'))\)
for \(t'\in T\). We use these quaternion coefficients even
though actual connected translations give just the circle.

\subsection{Matrix blocks in the direction calculation}
\label{sc:blocks}
Fix \(S=M_q(\mathbb D)\) with \(b=b_S>0\) and put
\(\tau=\tau_S\). We use the centred volume of
\cite[Defs.~8.9--8.14]{OAIBSD} with the present translated
waves. Thus the volume is the limiting rank after the incident
masses are deducted from the widths, with vanishing forward
comasses in a fixed ordering. In a Hermitian array
\(D=(D_{ij})_{1\le i,j\le m}\) of blocks in \(S\), prescribe
moment \(D_{ji}\) on \(i\to j\) and scalar width
\(k_i=b\tau(D_{ii})\). Test positivity on the full array.
Only the value of the volume forgets traceless diagonal changes.
Write \([x]=xx^*\) and
\(D[x,t]=\left(\begin{smallmatrix}D&x\\x^*&(t/b)I_q\end{smallmatrix}\right)\).
Use \(\det_+\) for the product of the eigenvalues of a positive
Hermitian matrix over \(\mathbb D\), counted over \(\mathbb D\).
For quaternionic matrices it is the positive square root of the
complex determinant in the usual representation. Thus Schur
elimination is multiplicative and the logarithmic derivative
is \(\Re\operatorname{Tr}(C^{-1}dC)\).

\begin{lemma}[Volume of a real simple block]\label{sc:volume}
For empty background and \(D\ge0\), the volume is
\begin{equation}\label{sc:vol}
 V(D)=F(D):=[u_1\cdots u_m]\,
 \det_+\!\big(I+\operatorname{diag}(\sqrt{u_i}I_q)
                 D\operatorname{diag}(\sqrt{u_i}I_q)\big)^{b/q}.
\end{equation}
This identity uses the germ at zero for arbitrary \(b>0\).
Consequently \(b/q\) is a positive integer.
\end{lemma}
\begin{proof}
\emph{Variation.}
We give the reduction to the scalar rank comparisons, since an
integral dimension parameter in the volume formula would be
circular here. In \cite[\S7.3]{Chandler} and
\cite[pp.~92--95]{ChandlerGL} use the actual Haar mass of the
focus and the bi-invariant metric on \(\mathcal{K}\). The rectangle
inequality uses \(vu^{-1}\), unchanged by common right
translation. The focus, deletion and two-probe comparisons
of \cite[pp.~525--547]{OAIBSD} concern inclusions of the same
cuts, with no matrix labels on the projections. In passing to
moments, an added wave \(P\) costs at most a constant times
\((\|Q(P)\|+\delta)^2\) by \eqref{sc:tracial} and the wave
estimate above, where \(Q\) is its moment and \(\delta\) its
short-wave error. The opposite moment is available on each
edge, since the whole real span is available with either sign.
Thus the cancellation estimate of \cite[(8.35)--(8.38)]{OAIBSD}
gives existence, local Lipschitz continuity and the bounded
support secant estimate. In particular the secants in \(k_i\)
are between zero and \(V(D_{-i})\), where deletion also
removes incident conditions. Split arrays with empty
background give products by external tensoring.

Here are the entries in the layer argument of
\cite[Lemma~8.48]{OAIBSD}. For a probe choose incoming waves
of adjoint moments \(x_i\). Removing a layer \(L\) on \(i\)
convolves its moment on the right of \(x_j\), since its
integrand at \(u\) is \(x_j(uk^{-1})e^{t/2}L(t,k)\) in
function coordinates. Thus an increment of \(x_i^*\) gives
\(x_j\,\Delta x_i^*\) at \((j,i)\). The diagonal increment
is \(b\,\Delta\tau(x_i x_i^*)+O(1/L_0)\) at wave length
\(L_0\) by the energy estimate, including cancellation.
At fixed \(L_0\) truncate the width increments by their finite
first moment and apply the maximal partial sum estimate on
\cite[p.~546]{OAIBSD} in a real basis of the finite translate span.
The number of coordinates is fixed. Passing first in the step
count and then in \(L_0\) gives, for \(R_t(D,x)=tV(D)-V(D[x,t])\),
\[
 V(D+c[x])-V(D)=\int_0^c R(D+s[x],x)\,ds,\qquad
 R(D,x)=\lim_{t\to\infty}R_t(D,x).
\]
The limit exists by the probe width secant bound and the
bounded support estimate. Two uncoupled probes of widths
\(t,u\) give \(V_{12}\ge uV_1+tV_2-tuV\) by relaxing their
two cell lists separately and taking the intersection
\cite[(8.44)]{OAIBSD}. Using the integral identity on both
terms of \(R_t\) proves monotonicity along every square.
Every positive direction \(H\) is a sum \(\sum_l[x_l]\):
place a single column over \(\mathbb D\) in the first column
of a block column and pad the others by zero. Following these
increments from \(D-hH\) to \(D\) bounds the backward quotient
by the sums of the losses at the two endpoints. The bounds
coalesce by lower semicontinuity of the increasing limit.
Hence \(L_D(H)=\partial^-_H V(D)=\sum_l R(D,x_l)\).
This gives a positive linear functional by differences. It
annihilates traceless diagonal changes, since adding a sufficiently
large common scalar identity makes the two compared directions
positive with equal scalar widths.

\emph{The germ.}
In the logarithm expand by cyclic real traces. Each appearance
of vertex \(i\) supplies a whole \(u_i\), so extraction gives
a polynomial in the entries even for a fractional power.
For the new variable \(v\), elimination of the last block
gives the scalar factor \((1+vt/b)^b\) and changes the old
array to \(D-v[x]/(1+vt/b)\). Thus
\[
 F(D[x,t])=tF(D)-\partial_{[x]}F(D),\qquad
 \partial_{k_i} F(D)=F(D_{-i}).
\]
Here changing \(k_i\) by \(s\) adds \((s/b)I_q\) at \(i\).
A square-free monomial involving \(D_{ii}\) uses just its
linear trace.

\emph{Propagation.}
Induct on \(m\) in the open positive cone, starting with
\(V(\varnothing)=1\) and \(V(D)=k_1\) for one vertex.
Let \(f=V-F\), let \(\Delta_i\) increase \(k_i\) by \(s>0\)
and take the difference, and put \(g_i=-\Delta_i f\).
Deletion and induction give \(g_i\ge0\). As \(k_i\to\infty\)
the limit of \(f\) is zero by the loss on the smaller array
and the germ identity. Thus \(f\ge0\), and \(f=0\) exactly
when \(g_i=0\) for all \(s>0\), at any fixed \(i\).
For \(T'>t>0\) the projection inequality
\cite[(8.32)]{OAIBSD} gives
\[
 \Delta_i V(D[x,T'])\le (T'-t)\Delta_i V(D)
                 +s V(D_{-i}[x_{-i},t]).
\]
For \(F\) this is equality by deletion and the germ identity.
The left side after subtraction is
\(-T'g_i+\partial^-_{[x]}g_i+o(1)\).
Consequently
\[
 \partial^-_{[x]}g_i\le t g_i+s f(D_{-i}[x_{-i},t]).
\]
The last array has size \(m\). We explain how to make its
error zero without inducting at the same size.

For \(m=2\), let \(j\ne i\). Instead use
\cite[(8.45)]{OAIBSD}, which multiplies \(\Delta_i V(D)\)
by \(V(D_{-i}[x_j,T'])/k_j\). Its proof projects onto a smaller
edge profile and integrates the capacity at \(j\), using only
the scalar width, disjoint cells and deletion, available above.
The numerator is \(T'k_j-b\tau(x_jx_j^*)+o(1)\) by the
one-vertex loss. Substitution gives
\(\partial^-_{[x]}g_i\le b\tau(x_jx_j^*)g_i/k_j\).
On a compact positive definite segment this coefficient is
bounded. Whenever the differential inequality is \(g_i'\le Cg_i\)
almost everywhere, absolute continuity and the integrating
factor \(e^{-Cs}\) in the segment parameter propagate zero
from the start. Use this for each width difference separately.
Adding squares from a small scalar matrix proves the assertion
in size two.

For \(m>2\), first suppose vertex \(j\) is joined only to \(i\).
Subtract a square supported there with
\(x_j=(D_{jj}-\delta I_q)^{1/2}\) and \(x_i=D_{ij}x_j^{-1}\).
For small \(\delta>0\) the remainder is positive definite by
Schur complementation and splits off \(j\). While restoring
this square, deletion of \(i\) isolates the pair consisting
of \(j\) and the probe from a nonempty complement. One fixed
large \(t\) keeps the pair positive, so induction on the two
split blocks makes the error zero. This proves the leaf case.
It permits every two-index addition, since deleting one index
leaves the probe a leaf. Now attach a bounded column \(C_i\)
to a block \(A>0\) at a large diagonal \(u I_q\). Start at
\[
 \operatorname{diag}\left(A-\delta I,\,
            uI_q-\delta^{-1}\sum_i C_i^*C_i\right)
\]
and add the squares with entries \(\sqrt\delta I_q\) at \(i\)
and \(C_i^*/\sqrt\delta\) at the new vertex. The choice of
small \(\delta\) and large \(u\) is uniform for \(A\) in a
compact positive definite set. Thus on an arbitrary positive
definite square segment one fixed probe width works on the
deleted arrays. Propagate from a small scalar matrix along
successive squares and use continuity at the boundary.

Finally set every block equal to a fixed rank-one orthogonal
projection over \(\mathbb D\). The coefficient in \eqref{sc:vol}
is the falling factorial of \(b/q\) of length \(m\), since
the determinant is \(1+\sum_i u_i\). If \(b/q\) were nonintegral
then \(m=\lfloor b/q\rfloor+2\) would make this rank negative.
\end{proof}

\begin{lemma}[Spreading and ordinary tests]\label{sc:spread}
Write \(d(C)=\det_+(C)^{b/q}\). With an arbitrary background
on the old indices and a positive definite pivot \(C\) on new
ones, let \(U_0\) be a real isometry with disjointly supported
columns, tensored with \(I_q\). As its largest entry tends to
zero,
\[
 V\begin{pmatrix}D&B'U_0^*\\U_0 B'^*&I/b+U_0(C-I)U_0^*\end{pmatrix}
 \longrightarrow d(C)V(D-B'C^{-1}B'^*).
\]
The bound is uniform on compact positive sets of pivots of fixed
size with bounded \(\|B'\|_{\rm Frob}\) and
\(\mathcal M(D)=|B_0|\exp(\sum_i(k_i-1))\), where \(B_0\)
is the background spectator. On the quaternion subalgebra
the factor is the quaternion determinant to power \(b\).
\end{lemma}
\begin{proof}
Extend a column \(p\) by \(b\) identity entries to \(p'\)
and put \(X(u)=\operatorname{diag}(D,0)+u[p']\).
For empty background and \(D>0\), eliminating the old variables
in \eqref{sc:vol} leaves a determinant in the sum of the \(b\)
new variables, of degree at most \(q(b/q)=b\). Its top coefficient
by the rectangular determinant identity gives
\[
 V(X(u))=b!u^b V(D),\qquad
 V(X(u)[p',t])=(t-b/u)V(X(u))\quad(t\ge b/u).
\]
Indeed for a repeated diagonal \(uI_q\) and coupling \(c\)
the top coefficient replaces the old block \(A\) by
\(A-cc^*/u\), and extraction contributes \(b!\).
The same computation with the probe leaves its width \(t-b/u\).

To restore the background in the second identity, enlarge the
old diagonals to cover the old conditions and make their block
positive definite. Realize the restoration by a cut \(J_0\)
in the enlarged external product \(A'\), including the excess
width kernels. Use the projection of \cite[Lemma~8.49]{OAIBSD}
on disjoint probe cells of total mass \(t-b/u\). Order the
copies and probe first. At fixed external waves the internal
kernel at \(b/u\) tends to zero by the calculation with no old
vertices. Choose the internal waves so its rank times
\(1+|A'|\) tends to zero. Exhaust the profiles from within
with induced kernels disjoint from the excess kernels, so an
omitted rank \(\epsilon\) costs at most \(\epsilon\) after
imposing the cut. The enlarged equality gives negligible
cokernel, also on taking the inverse image of the restricted
target. Modulo the restored source that preimage injects into
the internal kernel tensored with \(A'/J_0\), because all
internal equations persist modulo \(J_0\). This proves the
second identity with background. It gives
\(\partial^-_u V(X(u))=bV(X(u))/u\).
Scale the repeated rows and columns by \(u^{-1/2}\) and let
\(u\downarrow0\). The copies split off with rank \(b!\),
proving the first identity in general.

In particular for \(h=t^{-1/8}\) we have uniformly
\[
 h^{-1}\{V(D)-V(D-h[p])\}-o(1)\le R_t(D,p)\le L_D([p])
\]
under the stated bounds with \(p\) in place of \(B'\).
Indeed use old block \(D+[p]\), repeated coupling \(p\) and
repeated block \(uI_q\). Its volume is
\(b!u^b V(D+(1-u^{-1})[p])\). At \(u=1\) the loss of the
probe \(-I_q\) on the copies alone at width \(t+b\) is
\(b!(bV(D)+R_t(D,p))\), by eliminating the repeated block.
The bounded support estimate \cite[(8.4)]{OAIBSD} now uses
only \(b\) vertices. Take the backward secant of step \(h\),
restore the lowered diagonals by deletion at cost
\(O(t^{-1/4}/h)\) and replace \(h/(1-h)\) by \(h\) at cost
\(O(h)\) in the quotient. The common \(bV(D)\) cancels.
Convexity and the exponential majorant bound the secants on
bounded steps.

For one spread column put \(C=I+K_0,\ G_s=I+sK_0\). With
\(y\) its first \(j\) entries, set
\[
 A_j=\binom{B'}{yK_0},\quad
 D_j(s)=\begin{pmatrix}D&B'y^*\\yB'^*&I/b+yK_0y^*\end{pmatrix}
             -sA_jG_s^{-1}A_j^*,\quad W_j(s)=d(G_s)V(D_j(s)).
\]
On a slightly larger interval than \([0,1]\),
\(P_s=-D_j'(s)=A_jG_s^{-2}A_j^*\) varies between multiplicative
factors \(e^{\pm C_1 l}\) over a step \(l\). Hence
\(e^{-C_1s} L_{D_j(s)}(P_s)\) decreases. These readings have
bounded variation uniformly by the secant bound, since every
free diagonal \(I/b\) contributes zero to the exponent in
\(\mathcal M\). Squeezing by the same ordered segments gives
right derivative \(-L_{D_j(s)}(P_s)\) for the volume.
For next squared entry \(m>0\) the new volume is
\(mtV(D_j(s))-mR_t(D_j(s),A_jG_s^{-1})\), where
\(t=m^{-1}+b\tau(K_0G_s^{-1})\), by scaling the last row.
The secant above bounds this loss between the current reading
and the reading at \(s+2h\) times \(e^{-2C_1h}\) up to \(o(1)\),
since \(D_j(s)-hP_s\ge D_j(s+2h)\).
Their integrated difference is \(O(m^{1/8})+o(1)\) by bounded
variation. The mean reading over the step \(m\) has the same
limit in this norm. Since
\(d(G_{s+m})/d(G_s)=1+mb\tau(K_0G_s^{-1})+O(m^2)\),
we get \(W_{j+1}(s)=W_j(s+m)+o(m)\) in \(L^1\).
Telescope near zero using \(\sum m=1\) and evaluate at zero
by uniform Lipschitz continuity. For several columns iterate
on the pivots of \(C\), which remain uniformly positive by
Schur complementation. Finally the logarithmic derivative of
\(d\) on the ordinary algebra is \(b\) times the sum of the
real quaternion traces by the unital inclusion. Equality at
the identity proves the asserted normalization.
\end{proof}

\begin{lemma}[Averaged placements]\label{sc:probe-lemma}
Use ordinary quaternionic columns by \(\iota\), and take the
connected scalar section in \(T\). For \(a\in U_+\) write
\(\mathcal D_a\) for the list of
\(v a^{\pm1}v^{-1}\), with fixed lifts \(v\) of \(U/T\)
and equal weights. Split an ordinary column \(x\) into two
groups \(x^{(1)},x^{(2)}\) extended by zero. For every ordinary
regular cut \(F'\), let \(h_u(F')\) denote the degree of its
saturation with the second group additionally translated by
\(u\) after its ordinary placement, and \(d_z\) the ordinary
recovered degree for a column \(z\). Then with
\(\alpha=\tau(T_S(a))\), in both placements,
\begin{equation}\label{sc:average}
 \mathbf E_{u\in\mathcal D_a} h_u(F')
 \ \ge\
 d_{x^{(1)}+\alpha x^{(2)}}(F')
       +d_{\sqrt{1-\alpha^2}\,x^{(2)}}(F').
\end{equation}
For a translation in the kernel of \(T_S\) one may also use
that translation alone with \(\alpha=1\).
\end{lemma}
\begin{proof}
The mean of \(T_S(u)\) commutes with \(T_S(U)\), because
\(T_S(a)\) commutes with \(T_S(T)\). Including the inverses
makes the mean self-adjoint, hence \(\alpha I_q\) by real
simplicity. For \(y(u)=x^{(1)}+x^{(2)}T_S(u)\) we obtain
\[
 \mathbf E[y(u)y(u)^*]=
 [x^{(1)}+\alpha x^{(2)}]+[\sqrt{1-\alpha^2}\,x^{(2)}].
\]
Unitarity retains the two diagonal parts, and only the cross
parts use the mean. We verify the degree inequality for any
finite list \(Y_j\) with \(\sum_j[Y_j]\) ordinary, then take
\(Y_j=y(u_j)/\sqrt{2[U:T]}\). It is important here that
individual variations need not be ordinary.

\emph{Comparing presentations.}
Use the template, meaning the projection of a system of
linear equations with witnesses, and the exit portions of
\cite[\S7.5]{ChandlerGL}. Take wave limits before spreading.
By Lemma~\ref{sc:spread}, for a displayed inverse block \(X\)
a column \(v\) of diagonal \(c\) with \(R=c-v^*Xv>0\)
multiplies rank by \(d(R)\) and changes \(X\) to
\(X+XvR^{-1}v^*X\). To see that the critical exits identify
the bases, put \(G_s=I+s(R-I),\ H_s=(R-I)G_s^{-1}\).
For \(n\) equal copies use lengths
\(1+(b/n)\tau(H_{i/n})\), \(0\le i<n\). They fit since
\(H_s\le c-I\), and their product tends to \(d(R)\)
by logarithmic differentiation. In descending deletion scale
the individual row by \(\sqrt n\). After the preceding block
\(G_s\) is eliminated the remainder is
\(H_s-\tau(H_s)I_q\), of scalar width zero. Equivalently
complete this individual diagonal by its Schur value before
a positivity test, since the difference is traceless. Thus
the relative kernel is \(o(1/n)\) uniformly by spreading,
using the split preceding copies at \(s=0\) when \(i\)
stays bounded. The partial length products are bounded.
Summation and the product limit prove the isomorphism.

For hidden columns take \(RR^*=I-X^{-1}\), padding the
factor by zero columns up to a multiple of \(q\). Use
\(\binom{R}{Z}L^{-1}\) with \(Z\) of full column rank on
fresh rows and \(L^*L=I+Z^*Z\). Eliminating those rows gives
the prescribed correction. For ordered increases append the
factor of the positive difference of the corrections.
For two presentations \(R_j\) of one correction choose a
minimal factor \(R_*\) padded as above. Identifying the
adjoint images gives \(R_j=R_*U_j^*\), \(R_jU_j=R_*\)
for isometries \(U_j\). They extend to the padded domain
because each original column count is a multiple of \(q\).
At rank zero the factors split. Otherwise put the \(Z_j\)
on disjoint rows and solve \(-Z_j^*Z_*=sU_j\) there by full
rank, adding private rows for \(Z_*\). After elimination
the joint hidden block has identity diagonals and off-diagonal
\(sU_j\), with eigenvalue \(1+s\) on the paired image.
Its displayed Schur complement \(I-2R_jR_j^*/(1+s)\) tends
to \(X^{-1}>0\) as \(s\uparrow1\).
In each comparison the exits inject the variable spaces into
the old spaces with exit factors. Equations commute with these
injections and the receiving maps are injective. Intersecting
the old solution with the new variable spaces therefore costs
at most the sum of their codimensions, witnesses included,
also after projection. The rank formulas make these errors tend
to zero. For agreement only on the explicit columns increase
that compression by \(\epsilon I\) and dominate both complements
by a large scalar, then let \(\epsilon\downarrow0\).
This also gives local Lipschitz bounds for the normalized ranks.

On a fresh query \(z\) put \(Q=z^*Xz\). The shift in addition
to comass is \(b\tau(Q)\). When the whole cross blocks vanish,
the detached residual at excess \(t>0\) has scalar width \(t\),
since it is \((t/b)I+\tau(Q)I-Q\). Letting \(t\downarrow0\)
bounds the positive tail by zero. For the other tail the
secant of the enlarged base has determinant ratio \(d(I+sQ)\)
of derivative \(b\tau(Q)\) at zero, and the inverse correction
\(-sXz(I+sQ)^{-1}z^*X\) vanishes on the remaining columns.
Thus the shifted absolute first moment vanishes by the two
capacity bounds of \cite[pp.~570--571]{OAIBSD}.
Match any two realizations of a query by adjoining independent
columns with self-pairings the differences from a common large
scalar. The whole compression then agrees and the independent
score errors vanish by convolution. This permits the same
finite-penalty tests on the original cut for all the columns.

\emph{The one-sided derivative.}
Write \(\rho(F';Z)\) for integrated normalized template rank
at covariance increment \(Z\). Let \(Y=(Y_1,\ldots,Y_d)\).
For clarity we give the loss comparison of
\cite[pp.~65--67]{Chandler} with this list. At penalties
\(r,s\) the loss is the infimum of
\(-h_{Y_j}(B)+r|F':B|+s|B:F'|\), with
\(|F':B|=|F'|-|F'\cap B|\). It is submodular, Lipschitz in
the target at fixed prices, and increases to
\(g_j=-h_{Y_j}(F')\) by upper semicontinuity.
Use \(N\) copies of each with squared scale \(u=\delta/N\),
fresh anchors, head length one and exit length \(1+6b/N\).
Projection to the heads is an isomorphism on every sublist
by the critical exit and its full residual rank. With preceding
length product \(L_0\le e^{6bd}\) and accumulated normalized
loss \(c_0\), the next loss divided by \(u\) is the test
at \(1/u,6b/\delta\) on the intersection with the target
cylinder. Its sum with the test on the join is at most
\(L_0g_j\). Reduce prices to \(v,v\) with value \(f_j\)
on \(F'\). The intersection projects onto the head with
deficit at most \(c_0\), and the join contains the kernel
cylinder with excess at most \(c_0\). Thus the respective
lower bounds are \(f_j-vc_0\) and \((L_0-1)f_j-vc_0\).
For finite losses \(c_0=O(\delta)\) by the upper bound.
Choose \(v\) so that \(f_j\ge g_j-\eta\) simultaneously.
Summing, taking \(N\) large before \(\delta\downarrow0\)
and then \(\eta\downarrow0\), the total loss divided by
\(\delta\) tends to \(\sum_jg_j\). An infinite term forces
an arbitrarily large quotient by the lower bound until any
prescribed multiple of \(\delta\) is reached.

To compare with the original template put
\(\epsilon=\delta^2,\ r'=1-\epsilon\) and \(C=\sqrt\delta B'Y\)
for the variation link \(B'\). Use the collected residual
\(\left(\begin{smallmatrix}r'&r'\\r'&r'+\epsilon\end{smallmatrix}\right)
\otimes I\) of \cite[p.~66]{Chandler}. Eliminating the first
entry adds \(CC^*/r'\) to the old covariance and cancels the
cross term \(CU_N^*+C(-r'U_N^*)/r'\), with \(U_N\) the
repeating isometry. The conditional pivot for the shorter
exit is \(r'\epsilon/(r'+\epsilon)\). Its rank comparison
factor is \((r')^{-bd}=1+O(\epsilon)\), since \(d(tI_q)=t^b\)
for the determinant factor of each column.
Projection to the independent exits carries each solution
with its witnesses into the old restriction. Thus
\(\rho(F';\delta YY^*/r')\) is at most the old rank minus
the total loss plus \(O(\epsilon)+o_N(1)\).
Lipschitz continuity excludes infinite loss and absorbs the
\(O(\delta^3)\) increment error. We obtain
\[
 \limsup_{\delta\downarrow0}
 \frac{\rho(F';\delta YY^*)-\rho(F';0)}{\delta}
       \le \sum_j h_{Y_j}(F').
\]
On the ordinary side \cite[Props.~9.28, 9.30]{OAIBSD}
apply with the quaternion determinant exponent \(b\) by
Lemma~\ref{sc:spread}. The derivative on the displayed
ordinary sum is the sum of the two recovered derivatives
on a common approximating chain. On the other side upper
semicontinuity bounds the limit by the degrees of the
saturations. Scaling a column by \(r>0\) scales the degree
by \(r^2\) by radial translation.

For the actual placements take the union of the anchor
requests for this finite list. Translate each constituent
of the second group by \(u\) after its ordinary translation
\(k\), so \(R_uR_k=R_{ku}\) gives the specified product on
the right. No quaternion entry has been commuted past \(T_S(u)\).
Keep the equations, witnesses and projections, placing the
query cylinders before projection. The variable quotient
bound above works with the same finite list on both sides.
At fixed word and outer selection the additional multipliers
form a bounded finite set. Thus the quadrature and horizontal
rank error \(O(e^{-j/2})\) of \cite[p.~67]{Chandler} are
uniform over that list. Approximate the cut at fixed penalties
before increasing them, so its rank error times the penalties
vanishes. This proves \eqref{sc:average} on the same cut in
both placements. The singleton assertion uses \([y]=[x]\).
\end{proof}

\begin{lemma}[The compressed trace]\label{sc:trace}
For each \(S\) with \(b>0\) the two placements yield a
real space \(V_S\) of dimension \(4b\) with isometric
translates by \(U\). The connected group acts on \(V_S\)
through the circle \(\lambda\). For the right action \(R\)
on the span of the translates,
\begin{equation}\label{sc:comp}
 \frac1{4b}\operatorname{Tr}_{V_S}
 \left(\operatorname{pr}_{V_S}
 \frac1{2[U:T]}\sum_{v\in U/T}
      (R_{vav^{-1}}+R_{va^{-1}v^{-1}})\bigg|_{V_S}\right)
   =\tau(T_S(a))\qquad(a\in U_+).
\end{equation}
\end{lemma}
\begin{proof}
\emph{The ordinary basis.}
Use the ordinary interval and path variation of
\cite[pp.~67--70]{Chandler}. The preceding lemmas give the
same quaternion determinant and variation at every ordinary
entry, with parameter \(b\). In particular the replicated
pair calculation uses \(b\) copies, the centring correction
has coefficient \(1/b\), and the connected translation
section acts by complex scalars. The two test columns \(x,x\mathbf j\)
recover the full quaternion norm. Thus the ordinary grading
and basis argument of \cite[Thm.~10.14, Prop.~10.76 and
Lemma~10.80]{OAIBSD}, with the parameter substitution on
p.~70 of \cite{Chandler}, gives the complex dimension bound
\(2b\) and moments \(b,b,b/2\) on entries \(11,22,12\).
The sign average bounds the squared deviation on \(m\)
active rows by \(O(1/m)\), while each missing dimension
costs \(2(b/(4b))^2=1/8\). Hence one can fix \(4b\) rows
with nonsingular real Gram matrix on a positive event and
restrict so both extreme singular values stay in a compact
positive interval. Consistency on adjoining an independent
successful group puts the unit multiples in the same real
span. Denote the resulting real basis matrices by \(Y_i\)
and the relative isometries by \(R_{ij}\).

\emph{Events for all translated tests.}
We justify use of Lemma~\ref{sc:probe-lemma} after grading.
On each unary factor actual common translation preserves the
degree. Thus on a downset of a product grid the inequality
is equality, since the tensor rule adds the unary terms
weighted by complementary ranks and \(\alpha^2+1-\alpha^2=1\)
on the second group. For one grade lift a cut by inverse
image in its rectangle and join the earlier downset. The
kernel of the map from the rectangle is the sum of its
proper faces. Meeting back therefore recovers exactly the
grade cut. Subtract the bottom equality and add over grades.
In flattening use the common ordinary representatives of
\cite[Lemmas~10.28--10.30 and Prop.~10.32]{OAIBSD}.
The errors on tensoring are bounded by the rank errors
times the complementary ranks, unchanged under translation.
The unary second moments are unchanged and the product
second moment is bounded by the word length times their
weighted sum. This supplies uniform tails on each fixed word.
Every extra degree has the upper bound of the ambient positive
first moment. Its finite weighted average has the lower bound
\eqref{sc:average}, giving individual lower bounds as well.
Relaxation to the flattened saturation increases these degrees.
On the ordinary side the error on replacing a cut is at most
the two tails past \(\pm t\) plus \(2t\) times rank distance
as on p.~70 of \cite{Chandler}. Take rank limits before
\(t\to\infty\). This proves the comparison on the grouped cut.

For an event of \((Y_1,Y_2,R_{12})\) the graph of the relative
projector in two whole copies has ordinary pole zero, as does
its complement. By \eqref{sc:average} the weighted mean of
the extra graph degrees is nonnegative. Each is nonpositive
by neutrality, hence zero. Projection to the neutral source
has zero defect and recovers the graph in each translated
placement. Idempotence and preservation of the saturated
evaluations follow by generic faithfulness, testing the
composite into the quotient. Rank closure gives all Borel
events. On such an event use the generating pencil for twice
theta on the sum and on the difference of two integral marks.
The kernel has degree minus twice the theta score times
the event rank. Thus \eqref{sc:average} bounds the two mean
scores above by the corresponding conditional values of
\[
 \|Y_1z_1\|^2+\|Y_2z_2\|^2
       \ \pm\ 2\alpha\langle Y_1z_1,R_{12}Y_2z_2\rangle .
\]
The sums agree by the parallelogram identity, since a unary
term with a neutral spectator is unchanged by common
translation. Both inequalities are equalities. This fixes
the conditional mean of the cross block by polarization.

\emph{The diagonal and duplicates.}
Split the relative cocycle as \(R_{12}=U_1^{-1}U_2\)
by \cite[Thm.~12.6]{OAIBSD} and put \(C_i=U_iY_i\).
For ordinary copies the positive degree density has conditional
mean \(C^*C\), \(C=(C_1,C_2)\), given the relative data.
Its pairing with the relatively measurable kernel projection
therefore vanishes. Positivity factors it through \(C^*QC\).
Each diagonal determines \(Q\), so independent copies make it
constant. We recall how the two identity placements force
\(Q=I\), so no pointwise equality of conditional means needs
to be assumed. In \cite[Lemma~12.15]{OAIBSD} the Gram columns
\(Q^{1/2}C_i\) on every finite product give the strict prefix
of the unary theta test \(z\) at a common nonatom \(u\)
as the event \(X=Q[U_iY_i z]>u\), in both placements.
The event projector is available on the outer base because
on adjoining a fresh positive neutral factor the identity
\(U_1=U_2R_{12}^{-1}\) expresses it using the relative
projectors. Tensoring multiplies rank distance by that positive
rank, hence reflects the equality of the prefixes.
The common strict-prefix comparison of
\cite[Lemma~7.2]{Chandler} applies to these two ordinary
placements and gives
\(\mathbf E(X-u)_+\le\mathbf E(\|Y_i z\|^2-u)_+\).
The conditional expectation given \(Y_i\) is \(\|Y_i z\|^2\),
giving the reverse inequality. Integrate in \(u\ge0\)
to obtain zero conditional variance. Polarizing the countable
integral tests and using invertibility gives \(Q=I\).

For a finite list of extra labels conjugate the density by
the block diagonal of the \(C_i^{-1}\). Its diagonal blocks
are \(I\), and copies with the same label have mutual block
\(I\) by common translation. Their difference has squared
length zero, so positivity identifies their full rows.
Holding one end fixed, two fresh copies of the other give
independent and almost surely equal conditional readings
of each cross block. Its conditional variance is therefore
zero. Repeating at the other end gives constant contractions
\(M_{u,v}=M_{1,vu^{-1}}\), the equality by common translation.
This argument compares different ordinary presentations too,
by inserting a fresh duplicate of each. The event calculation
now reads
\[
 \mathbf E\left(C_1^*
    (\mathbf E_{u\in\mathcal D_a}M_{1,u})C_2
           \mid Y_1,Y_2,R_{12}\right)=\alpha C_1^*C_2 .
\]
Right multiply inside the trace by
\(C_2^{-1}(C_1^*)^{-1}=Y_2^{-1}R_{12}^{-1}(Y_1^*)^{-1}\),
which is relatively measurable. Truncate on bounded inverse
norms first. Cyclicity cancels the bases and bounded convergence
gives trace \(4b\alpha\).

Quotient the positive block form by its radical. The original
copy is \(V_S\) and \(M_{1,u}\) is the compression of the
isometry into copy \(u\). Common right translation preserves
the form, so gives a right action and proves \eqref{sc:comp}.
For translations in \(\ker\lambda\subset T\) the singleton
test gives trace \(4b\), forcing the contraction to be \(I\).
Thus those copies coincide, also for sequences in that
kernel since the same test holds along the filter. The
connected scalar section now gives the action of \(T\) on
\(V_S\). Since \(T\) is open of finite index, the translates
span a finite-dimensional space. The group law on it can
equivalently be obtained using a dense countable list of
labels, representatives of all cosets and the scalar section.
Continuity at the identity holds on every translate by
normality of \(T\), so extends that law to \(U\).
\end{proof}

\begin{lemma}[Simultaneous realization]\label{sc:joint}
The finitely many positive blocks admit one realization
in a left quaternionic space with commuting isometric right
\(\mathcal{K}\)-action. It contains each of the preceding real spaces
with its translated Gram matrices. The corresponding families
satisfy the diagonal condition of \cite[Def.~12.16]{OAIBSD}
at every parameter.
\end{lemma}
\begin{proof}
Use disjoint axes and anchors on the same restriction system.
On any finite request choose the outer data of the blocks
first and the common inner accuracies for their union next.
Successive subsequences preserve the earlier limits. The
strong extension for the absolute isometries is made once
on that union. The inner index for the two placements is
retained through grouping. In particular all the products
of selected basis events on separate neutral factors have
the product rank fraction.

Choose a support basis in each block and take \(N=n!\)
at division. Restrict each block to the \(1/n\)-ball of its
support basis and normalize by its own reciprocal rank,
including the factor \(N^{2(4b)}\) from division. Take the
old limits at fixed \(n\) before letting \(n\) grow.
The translated isometries of Lemma~\ref{sc:trace} give
\cite[Lemma~12.15]{OAIBSD} on products within one block.
For each fixed symmetric width the rescaled score on that
event differs from its support value by \(O(1/n)\) uniformly
on compact parameter ranges. The bound is pointwise and
survives the reciprocal rank. Thus the bounded slope laws,
pullback of every fixed relation to all sufficiently divisible
levels and \cite[Lemma~10.6]{OAIBSD} give the two interval
diagrams and the single-block formula of
\cite[(12.16), p.~783]{OAIBSD}. In particular this applies
to sequences in \(T\), by factoring them into the scalar
section and kernel. For the trace comparisons retain the
finite extra tests at the same time.

A parameter selects a placement and a compact-range translation
sequence. Include every constant pretranslation \(h\in \mathcal{K}\).
For two copies of the same mark with the same parameter
and pretranslation, translate both on the right by the inverse
of the limiting unit component of their total translation.
The unit sequences then belong to \(T\) along the filter
and tend to the identity. The single-block formula gives
zero normalized degree at the square of their difference.
The common unit translation preserves this value since it
is the same exact equivalence on both factors, preserving
ranks, degrees and the completion from block widths. This
proves the diagonal condition, also on components outside
\(U\). It requires only two copies of a single mark.

Now take the union. In the joint interval category the shifts
add under products, each test has zero shift, and the two
identity realizations jointly reflect admissible inclusions
by \cite[Lemma~10.6]{OAIBSD}. Thus
\cite[Lemmas~12.17--12.18]{OAIBSD} apply. Adjoining another
family at width zero multiplies degree and normalizing rank
by the same number. Hence the positive quaternionic forms
on mixed products have the required principal submatrices.
A repeated mark has difference of norm zero and so pairs to
zero in the difference with every other mark. Dividing by
the radical realizes all lists at once. Common translation
fixes the neutral test diagrams and their clear graphs.
Consequently it preserves even the mixed contractions in
\cite[(12.17)]{OAIBSD} and acts by left-linear isometries.
The real spaces and their translates span after allowing
left quaternion multiples. There are finitely many \(T\)-cosets
and the action on each translated copy is continuous through
a circle. This proves finite dimensionality and continuity.
For a real multiplier \(c\), take \(2n\cos\theta=c\) and add
\(n\) copies of the two section translates at \(\pm\theta\)
before any common pretranslation. Together with the four
left units of Lemma~12.18 this realizes the required linear
combinations by the same diagrams at all parameters.
\end{proof}

\subsection{Counting the required directions}\label{sc:count}
Let \(1_S\) viewed as a function on \(U\) be the central
idempotent of the real block \(S\), and write \(s=\dim_{\R}S\).
Then
\[
        1_S(u)=s\,\tau_S(T_S(u)),\qquad
        s\int_U \tau_S(T_S(u))^2\,du=1 .
\]
Indeed left translation by \(u\) on the regular block has
real trace \(s\tau_S(T_S(u))\), by its matrix columns.
On the other hand the same trace is the integral of the diagonal
of the finite-rank kernel \(1_S(u^{-1}xy^{-1})\) on \(U^2\).
It equals \(1_S(u^{-1})=1_S(u)\). Idempotence gives the
second identity. The trace
vanishes off \(U_+\), because the two weight spaces are exchanged.
Integrate \eqref{sc:comp} against \(1_S(a)\,da\), using
invariance under conjugation and inversion. The orthogonal
projection \(R(1_S)\) has compressed trace \(4b_S\) on \(V_S\).
It fixes \(V_S\) pointwise. It therefore fixes
\(W_S=\mathbf H(V_SU)\), since it is central and the left
action commutes. The \(W_S\) are mutually orthogonal as
\(U\)-spaces. On each the normalized real trace of the
action of \(S\) equals \(\tau_S\), by the matrix units or
by uniqueness of the irreducible real module of a real
simple matrix algebra. Consequently
\[
 \dim_{\R} R(e)\big(\bigoplus_{b_S>0} W_S\big)
  =\sum_{b_S>0}\dim_{\R} W_S\,\tau_S(e_S)
  \ \ge\ 4\sum_S b_S\tau_S(e_S)
  = 4\mathcal B(e)=2d r_{\nu,\chi}.
\]
Here \(e_S\) is the block of \(e\), a self-adjoint projection.
This uses the projection onto the requested character pair
only after establishing the entire block multiplicity.

On the image of each elementary summand of \(e\), let \(I\)
be the right action of a torus element with \(\lambda(t)=i\)
and let \(L_i\) be left multiplication by \(i\). The positive
and negative eigenspaces of \(-L_i I\) have equal dimensions,
since left multiplication by \(\mathbf j\) interchanges them.
On the positive space the right action of \(J\) agrees with
left multiplication by the specified line character. Thus
for real \(\chi\) we can take \(r_{\nu,\chi}\) orthonormal
real directions there. For nonreal \(\chi\) we have at least
\(r_{\nu,\chi}\) orthonormal complex directions in the sum
of these positive spaces, using \(L_i\) as the complex
structure. Choose them separately in the two summands.
Thus in the nonreal case all complex multiples of distinct chosen vectors
are orthogonal for the real inner product. For real \(\chi\)
ordinary real orthogonality suffices. For each such unit vector \(\xi_i\) write
\(\chi_i=\chi\) or \(\bar\chi\) for its twist. Put
\(\zeta_{i,a}=\chi_i(a)^{-1}\xi_i\) for \(a\in H\).
The conclusion, also for real characters, is
\begin{equation}\label{sc:gram}
 \xi_i k=\gamma(k)\zeta_{i,a}\quad
 (k\in J,\ \pi(k)=a^{-1}),\qquad
 \langle\zeta_{i,a},\zeta_{j,b}\rangle
       =\delta_{ij}\Re\chi(a^{-1}b).
\end{equation}
One can equivalently choose lifts of \((1,a)\) under
\((\gamma,\pi)\) and write \(\zeta_{i,a}=\xi_i a^{-1}\).
There is no requirement that these lifts multiply in \(\mathcal{K}\).

In the non-CM case use the quaternion and complex matrix
blocks of \cite[\S3]{GoelCM} directly. We recall the precise
inputs. The connected derived image over the finite label
kernel is a product of copies of \(\mathrm{Sp}(1)\), modulo
identification of coincident projective factors as established on the measured group in
Appendix~\ref{subsec:upper} following \cite[\S3]{GoelRM}. For the projection to the indicated factor
one may equivalently use its simply connected covering factor:
the homomorphism to \(\mathrm{Sp}(1)\) is an isomorphism
there. This supplies a group section and makes
\((\gamma,\pi)\) onto. In that proof the quaternion coefficient
at a returning column is used only through its real part
and the second moment \(I_4/4\) at each label. The former
is \(\cos((j/f_w)\theta_{w,\nu})\) here. The latter is Haar
orthogonality on the factor just specified. Even when the $\mathrm{Sp}(1)$ factor at $(o,\nu)$ is embedded diagonally across several conjugates or embeddings (so that distinct planes are not independent), the coordinate projection onto the single factor $(o,\nu)$ is a surjective group homomorphism from this diagonal $\mathrm{Sp}(1)$ onto $\mathrm{Sp}(1)$ and therefore pushes Haar measure forward to Haar measure on $\mathrm{Sp}(1)$ on each coset of $J_0 := \ker\pi$, preserving the exact conditional second moment $I_4/4$ at every label $a \in H$. Thus the energy
calculation there uses exactly Lemma~\ref{lem:prime-sums-rm}(iii).
For a field use scalar multiplier \(b=r_{\nu,1}\). For
nonreal \(\chi\) the block is \(M_2(\C)\) with
\(b=2r_{\nu,\chi}\), and the projector on
\(\{\chi,\bar\chi\}\) has full compressed trace as there.
This gives \eqref{sc:gram}, using the field case on the
quadratic twist for a real character if desired.

\section{Width changes without simultaneous vanishing}
\label{sec:prelim-charts}

In \cite[\S8.8, p.~134]{ChandlerGL} the proof uses the
vanishing of central values at all real coefficient embeddings.
Its argument uses a modular curve. For us only the last chart
will use a zero of the specified twist. We assume
\(r_{\nu,\chi}>0\) in constructing that chart. For order zero
the lower bound needs no construction.

\begin{lemma}\label{sc:auxiliary}
There is a fixed finite extension \(L_{\mathrm{aux}}/B\) on which
\(A\) has positive rank and for which the upper comparison
of Proposition~\ref{prop:upper-rm} is available at every
marking with trivial twist.
\end{lemma}
\begin{proof}
In Case (A) start with \(A_0/F\), before going to the possibly
mixed field \(B\). Apply Moret--Bailly in the formulation
\cite[Thm.~2.1]{Shimizu} over \(\Q\) to
\(X=\operatorname{Res}_{F/\Q}A_0\).
This is smooth, separated and geometrically irreducible, as
is seen from its geometric product description. Prescribe
splitting at the real place and one finite prime \(p\), using
the entire real locus and an open subset of
\(X(\Q_p)\) all of whose coordinates in
\(\prod_{v\mid p} A_0(F_v)\) are nontorsion.
For each coordinate take a sufficiently small formal group
neighbourhood, on which the logarithm is injective, and remove
the origin. These sets are nonempty and open. We obtain a
totally real field \(F_1\) and a point in \(X(F_1)\). In every
factor of \(F\otimes_{\Q}F_1\) its component is nontorsion
by the finite-place condition. Take the totally real Galois
closure \(F_1'\) of \(F_1\) and \(L_{\mathrm{aux}}=P_0F_1'\) in the
notation of Section~\ref{sec:analytic}. The intermediate field
\(RF_1'\) is Galois over \(F\) and totally real or CM. The group
over it embeds in \(\operatorname{Gal}(P_0/R)\). Thus the
field comparison applies, taking the trivial subgroup in
the enlarged extension. A quadratic twist over \(B\) under
consideration splits over \(P_0\) and so has the same property.

In Case (B) apply the same argument directly to
\(\operatorname{Res}_{B/\Q}A\) and take the compositum
of \(P\) and \(F_1'\). There is no signature restriction.
In both cases a nontorsion point gives a nonzero vector over
\(E\), proving strict positivity of the untwisted orders by
the upper comparison separately at each embedding.
\end{proof}

Fix the normal field \(N\) of Appendix~\ref{sec:directions}
large enough to include \(L_{\mathrm{aux}}\), before forming
any of the measured families. All preliminary charts have
access to the original \(J\), the field subgroup
\(J'=\mathcal{K}_{[L_{\mathrm{aux}}]}\) and every finite coset event. To use the
untwisted field direction on this same alphabet, use the
projection supported on \(J'\), scaled by \([\mathcal{K}:J']\).
The returning-cycle count is now over \(L_{\mathrm{aux}}\).
In particular, if several embeddings correspond to the
same variety, each start is still counted. We need no
independence of their phases. The circle section and the
lifting argument above work for \(J'\) since the finite
label of \(c^2\) is trivial. For Case (A) the connected
quaternion factor is unchanged on passing to an open subgroup.

Write \(\Omega=\{k\in J:\pi(k)=a^{-1}\}\) for the required
row. Since \(L_{\mathrm{aux}}\) contains \(P\), this is a disjoint
union of right cosets \(D_t=J't\) with \(t\in\mathcal T\),
where
\[
       |\mathcal T|=[\ker\pi:J']=[L_{\mathrm{aux}}:P]
          \le [L_{\mathrm{aux}}:\Q].
\]
For an untwisted field row use \(P=B\). Each \(D_t\) is a
union of finite labels of the original normal refinement.
We work throughout on the whole system, including for the
prime law.

In the following comparison \(N_0>0\) is the lower frequency,
\(\varrho\in[N_0,N_0e^\ell]\), \(e^\ell\le2\), \(h\) is
the age bound and \(w=\ell h\) the box mass. Use restriction
width \(w\). Take \(d\) pairs, a finite table of offsets
\(\eta\) with fixed packets \(K_\eta\) in a common neutral
register, and threshold \(e\). Write \(H_D(\mathbf v,\mathbf C)\)
for the join of the dual matching packets at zero centres
on the label set \(D\), tensored term by term with \(K_\eta\).
Explicitly take the rectangles of \cite[\S6.3]{ChandlerGL}
inside the total depth budget \((e-Lu)_+\) at age \(u\),
with the additional condition \(k\in D\), then take the rank
closure of the finite joins. Here \(L\) is the age price,
\(\mathbf v,\mathbf C\) the physical vertical and horizontal
widths at the embeddings. Put
\[
 C_D(\mathbf v,\mathbf C)=
 \frac{-\deg\operatorname{sat}H_D(\mathbf v,\mathbf C)}
      {|\mathcal A(\mathbf v,\mathbf C)|},
 \qquad C^{\rm raw}_t(U,C)=C_{D_t}(U\mathbf1,C\mathbf1)
\]
in the original system, with \(+\infty\) for a nonrational
cut. The ambient \(\mathcal A\) is the \emph{whole} dual box
including the register, even for small \(D\). A translated
cost has the same definition with the given centres and return.
Ambient normalizations will be taken in the system currently in
use. At box mass the primal ambient is generically the full
integral image of a neutral object. Thus every dual subobject
has nonpositive degree and the unnormalized cost \(f=-\deg\)
satisfies
\begin{equation}\label{sc:cost}
 0\le f(X\vee Y),\ f(X\cap Y),\qquad
 f(X\vee Y)+f(X\cap Y)\le f(X)+f(Y).
\end{equation}
This follows by supermodularity with saturation. In particular
an intersection with a mask must be charged.

\begin{lemma}[Calibration on one part]\label{sc:calibration}
At a preliminary embedding of \(E\), on each fixed \(D_t\)
the zero-centred comparison changing one pair from
\((b+\beta,c+\delta)\) to \((a,c)\) in active units satisfies
\[
 C_{D_t}(a,c)\le
   \frac{n(b+\beta)(c+\delta)}{ac} C_{D_t}(b+\beta,c+\delta)
\]
with all other widths fixed, whenever \(a=b+n\beta\),
\(n\ge2\) integral, the widths lie in the open tails, and
\(1/b-1/a<N_0(1/c-1/(c+\delta))\).
\end{lemma}
\begin{proof}
Use a unit untwisted field direction \(v\) for the current
embedding from Lemma~\ref{sc:auxiliary} and \eqref{sc:gram}.
Write \(\gamma\) for the corresponding unit coordinate.
For \(y\in J'\), \(vy=\gamma(y)v\).
Consequently \(v_t=\gamma(t)^{-1}(vt)\) is independent of
the representative, and \(vk=\gamma(k)v_t\) for \(k\in D_t\).
The order of these factors works even in the quaternion case.
Use \(v\) for the vertical mark, and \(v_t\) and its four
left multiples \(e_l v_t\), \(e_l=1,\mathbf i,\mathbf j,
\mathbf i\mathbf j\), for the horizontal and elliptic references.
Include all these references on one diagram before replacement.
For repeated pairs take external copies of the same one-mark
family. The Gram matrix on all copies can be singular. The
contraction test uses the four orthonormal real vectors of a
single pair, by \cite[Lemma~8.1]{ChandlerGL} and the substitution
rule of \cite[Lemma~12.17]{OAIBSD}.

We verify the two measure hypotheses in
\cite[(8.5), Prop.~8.4]{ChandlerGL} explicitly. With the other
marker widths frozen, let \(d\theta\) be the unit-active-width
ambient measure, including the passive determinants, and put
\[
 B_i(\varrho)=\frac1{\kappa\varrho^g}
      \prod_{\tau\ne\sigma}
      \frac{\varrho v_{i\tau}+C_{i\tau}}{v_{i\tau}C_{i\tau}},
 \qquad \kappa=\chi(A,\Theta),
\]
where \(\sigma\) is the present embedding and \(\Theta\) the
chosen polarization line. For \(p\) constrained pairs the
quotient rank on a grade is the integral there of
\[
 1_{D_t}\ \prod_{\rm free} b_l\
       \frac{(e-Lu)_+^{gp}}{(gp)!}
       \prod_{i=1}^p B_i(\varrho)(\varrho a_i+c_i)\,d\theta .
\]
Indeed the density in normal depth \(x_i\) has factor
\(x_i^{g-1}/(g-1)!\) for each pair, by
\cite[(D.11), Prop.~D.4]{ChenRM}. Integrating over the
simplex gives the factorial shown. The \(b_l\) are the active
widths of free markers. The additional indicator commutes with
every rectangle and passes through mesh approximation with
error at most the unmasked rank error. The same formula holds
with just pair \(i\) constrained, giving the larger cone.
Divide each density by \(\varrho a_i+c_i\) to obtain respectively
\(d\kappa_X,d\kappa_U\), independent of this pair of widths.
The ordered test on the latter quotient has value
\[
 \int s_l\,d\kappa_U,\qquad
 s_l=\sqrt{\varrho}\,\langle\gamma(k),e_l\rangle_{\R}.
\]
This follows from the changed mixed entry of
Lemma~\ref{sc:action} with the two test orders reversed on
dualizing, as in \cite[(8.8)]{ChandlerGL}.
For an offset include a disjoint trial at that offset and a
permanent trial at zero. Their equations give the translated
graph by subtraction. The vertical matrix
\(n[(1,\pm1)^t]+b[(1,0)^t]\) has determinant \(bn\),
where \([x]=xx^t\) here. The total-order bound of
\cite[Lemma~D.6]{ChenRM} is therefore \(O(1+n)\) also on
this mask, by imposing a commuting projection. The mixed
fourth derivative vanishes and \cite[(E.4)]{ChenRM} gives the same
pairing against every permanent trial. Averaging these trials
and using their unit norm and the two-row positive bound
forces equality for the extra trial by Cauchy--Schwarz.
This proves the displayed contraction with the offset.
Differences of age prefixes and rank approximation on a
finite interpolation set of widths give it on regular grades.

On the support of either measure the vector is
\(\sqrt{\varrho}\gamma(k)v_t=\sum_l s_l e_l v_t\).
Everywhere else the actual vector \(\sqrt{\varrho}\,vk\)
still has squared norm \(\varrho\).
For the upper form of \cite[p.~124]{ChandlerGL}, the two
rows with the vertical and horizontal references therefore
have density
\(\left(\begin{smallmatrix}\varrho^2&\varrho\\
\varrho&1\end{smallmatrix}\right)\)
against the upper measure with its spectator multiplicity.
The lower positive form has its null direction \((1,-\varrho)\)
by domination. The lower right entry determines it against
\(d\kappa_X\), giving \((\varrho a_i+c_i)^2\) on the width
vector. Thus the centre term cancels. Off the support, the
strict lift in that proposition still uses the full lower
bound \(N_0\) on the squared norm. The indicator has neither
reduced that bound nor altered the strict inequality in the
statement.

For flatness use the rectangle column test of
\cite[pp.~126--127]{ChandlerGL}. A moving generating row
misses vanishing length on each rectangle, hence on any
fixed finite sum. Exhausting the target from inside proves
the test on the cone. Projection onto the mask commutes with
the row, and the displayed rank formula gives separate
affinity there. Thus the exact complexes on the open tails,
the one-pair containment and the test with a fixed spectator
quotient all hold. At zero centres the ambient call equals
the degree by the neutral source and is separately affine.
The deficit of the primal annihilator is exactly \(f\) of
the dual join. \cite[Proposition~8.4]{ChandlerGL} now gives the unnormalized
factor \(n\). The active ambient rank ratio gives the displayed
factor. The references are absent at both zero-centred ends.
\end{proof}

\begin{lemma}[Retention of the remaining charts]\label{sc:retain}
After replacing one marginal by \cite[Thm.~11.16]{OAIBSD},
each unused marginal at elliptic width zero retains its
profiles, slot degrees and crossings. Every finite upper
bound on a zero-centred \(C_D\), including a bound with
spectators, passes to the replacement.
\end{lemma}
\begin{proof}
Let \(i\) be the replaced marginal and \(j\) an unused one.
Use the identification at width zero in part (iii) of that
theorem with a neutral rank-one factor \(J_*\).
Transport \(P_E^j\) as \(1_{J_*}\otimes P_E^j\).
For the restriction of a compatible isomorphism to a cut,
the specialized graph is contained in the full specialized
graph on the specified endpoints and has the entire length
of the specialized source cut. Projection to the source on
the full graph is an isomorphism, so this containment is
equality. Apply this also on two copies for projections and
to the two complementary masks. Thus the local diagrams
retain the \(j\)-labels and the duration factors. The maps
of the other charts intertwine the \(i\)-masks by the joint
trial construction. Part (iv) transports those maps and
generic faithfulness retains their equations.

For a regular \(j\)-profile \(P\) in the box \(\mathcal A_0\)
write \(L_P=\ker(S_{\mathcal A_0}(w)\to S(w;P))\) on the
primal side. For a simple profile it is built from prefix
kernels on the \(j\)-events. The \(i\)-masks preserve each,
and simultaneous radix maps carry each to its counterpart
at raised width. With multiplier \(\rho_0\), a profile
approximation has rank error at most \(\rho_0\|P-P'\|_1\)
at both ends. Thus \(L_P\) is stable in the sense of
\cite[(11.1)]{OAIBSD}. The same argument on the finite
rectangles, then intersection and rank closure, applies to
the primal annihilator of the prescribed zero-centred join.
The coset condition uses a finite label projection commuting
with the \(i\)-masks. Radix transport uses the full inverse
images of the offsets and the same spectator. Finiteness
gives rationality. Parts (i) and (iv) now give
\[
 \deg S'_{\mathcal A_0}(w)=\deg S_{\mathcal A_0}(w),\qquad
 \deg L'_P\ge\deg L_P,\qquad
 \deg S'(w;P)\le\deg S(w;P)
\]
by subtraction for saturated quotients. This last inequality
for the annihilator quotient proves the cost assertion,
without requiring equality of degrees on arbitrary joins.

For clarity we check the interpolation hypotheses used to
recover equality on profiles in \cite[Lemma~8.7]{ChandlerGL}.
First forget all masks. The replacement has the same unmarked
crossings, local lengths and radix loss. The unmarked
fullness argument on \cite[pp.~749--750]{OAIBSD} applies
to the entire box, independently of the partition. For the
\(j\)-law the preceding inequality retains all original
separators with their upper bound. For a continuous compactly
supported \(P\) of mass \(\mu(P)>w\), the distant prime sums
of its inverse translates tend uniformly to \(\mu(P)\).
Indeed the translates form a compact set in the sup norm,
the window weights have bounded total mass and Haar measure
preserves the integral. A finite net thus gives a fixed
excess \(\epsilon>0\) over \(w\).
This uses the phase law on the full group \(\mathcal{K}\), without
conditioning prime steps to stay in a coset.

Cover \(P\ge\delta\) by finitely many inner bands and phase
neighbourhoods of oscillation below \(\delta\), using the
retained separators to approximate \(P\) from below within
\(\delta\). On a distant band \((Y,Y+l)\) of small thickness
\(h'\), a phase cell at \(k'\) sees vanishing through duration
\[
 e^Y\frac{\log p}{p}
       (P(Y-\log p,k'h_p^{-1})-2\delta-h')_+
\]
by crossing and suffix projection. Here the specialized kernel
is contained in the actual vanishing kernel. For normalized
image rank \(r'\), the summed lower bound on image degree is
\(r'e^Y(w+\epsilon/2)-O(1)\) for \(\delta\) small.
The separator at width \(lh'\) costs \(O(e^Y(h')^2)\)
and the return to \(w\) adds at most
\(r'e^{Y+l}(w+O(h'))\) by \cite[Lemma~6.55]{OAIRH}.
Choose \(l\) and then \(h'\) so the difference of the two
coefficients after division by \(e^Y\) is at least
\(\epsilon/4\). Thus \(r'=O((h')^2+e^{-Y})\).
On a fixed finite phase cover and \(\lceil w/(lh')\rceil\)
disjoint sufficiently distant bands the total loss tends to
zero. Unmarked interpolation kills the remaining kernel.
Approximation and adding mass to just above \(w\) now give
\(|K_w(P)|/\rho_0=(w-\mu(P))_+\) for the global kernel.

We spell out the last comparison. For disjoint regular
pieces below mass \(w\) the kernels are rational by generic
surjectivity. Their costs are bounded by the sum of the slot
bounds, hence \(O(e^{-n})\) at fixed accuracy when rebuilt on
bands shifted by \(-n\). Shrinking positive cores followed by
small heights makes the quadratic separator error negligible
relative to mass. For each fixed regular approximation the
local excess over its specialized kernel is the evaluation
cokernel on the saturated quotient. The sum of lengths is
bounded by the finite global degree loss, hence has vanishing
distant tail. A finite net on compact sets of translates
adds at most the mesh times duration at either end. Summing
on durations \(O((\log p)/p)\) in a bounded log window
therefore costs \(O(\text{mesh})\). The two actual crossings
and suffix rule hold before that replacement. These are
the approximation and local comparison hypotheses of
\cite[Lemma~9.42, Prop.~9.43, Thm.~10.19(iii)]{OAIRH}
used on \cite[p.~136]{ChandlerGL}. They give the common
regular profiles and common global kernel degrees. The
evaluation loss from a saturated quotient to the slot is
between zero and the whole-box loss at large width by
subtraction on its kernel. The latter tends to zero by
fullness. Subtracting the common linear frequency term and
letting the width increase gives equality of the constant
terms, hence of slot degrees at all widths. This argument
never identifies global kernels by tensoring.
\end{proof}

\begin{proposition}\label{sc:width}
Use the open tails, small thresholds and scalar endpoints of
\cite[Prop.~8.8]{ChandlerGL}. Let \(d\ge g\), \(A_*>0\)
be the rational horizontal width and \(W\) the vertical
power of four, sufficiently large compared with \(d^3 A_*/N_0\)
in terms of \(g\). Set
\[
 U_*=1000(1+g)d^2 A_*/N_0,\qquad C_*=(1+g/d)A_*.
\]
On the row \(\Omega\) of \eqref{sc:gram}, with a common return
of tolerance \(\eta_{\rm ret}\) for a finite list, one has
\begin{equation}\label{sc:width-cost}
 C^{\rm tr}_\Omega(W,A_*)\le
   C(g)\sum_{t\in\mathcal T} C^{\rm raw}_t(U_*,C_*)
          +\eta_{\rm ret}\varrho_+ ,
\end{equation}
where \(\varrho_+\) is the upper frequency. In the range of
\cite[Lemma~8.6]{ChandlerGL} the mean bound on the sum is
at most \([L_{\mathrm{aux}}:\Q]\) times the uniform
one-part bound. There is one final alignment at \(\nu\).
\end{proposition}
\begin{proof}
\emph{The input cost.}
Fix the enlarged normal colour field at the outset. For clarity,
in the notation of \cite[Lemma~8.6]{ChandlerGL} take \(d=P_*^{100}\),
\(h=(N_0P_*)^{-1}\), \(L=2N_0\), \(T_*=2P_*^{-1/2}\),
threshold \(e\in[T_*/2,T_*]\), polynomially bounded \(A_*\),
and the stated horizontal prefix bound at \((1+1/d)C_*\).
For one part use the same offset list and register, forgetting
the colour first. The horizontal joins do not change. The grid
words of that proof are on one conjugate at a time, with the
same geometric constants after taking their finite maximum.
In particular the prefix bound and the wall pole sum are
unchanged by allowing the fixed larger field: the word
points still have field degree polynomial in the grid level
and log root discriminant \(O(1+\log k)\) at level \(k\)
by taking the compositum with that field.
The uncoloured bound (8.12) is therefore
\[
 \ll 1+N_0 w+N_0h\{\log(2/\ell)+\log(2P_*)\}
                      +T_*\log(2P_*).
\]
The generating rectangles split by the commuting finite
label projection, so intersection with the \(D_t\)-mask
gives exactly the masked join. This holds first on each
finite sum by complementary projections and then by rank
continuity. Its extra normalized cost by \eqref{sc:cost}
is at most the empty-list mask bound
\(O(N_0(w+h(1+\log(2/\ell))))\) on
\cite[p.~133]{ChandlerGL}, included in the display.
One can also sum that bound over the finitely many labels
in \(D_t\), absorbing the fixed refinement in the constant.
Finiteness on the open tails for a single cone follows in
the same way from the last assertion of that lemma.
The raw costs are thus controlled separately before any
alignment.

\emph{One bridge.}
At strictly separated physical widths take the dual of the
common ordinary multiplication on \cite[pp.~137--138]{ChandlerGL},
acting identically on the register. To check its image with
the extra condition, use the same primitive wall on every
finite conjugate table. Pullback by a last multiple \(L_0\)
prime to the characteristics in the request is \'etale.
At order scale \(n\) the reduction order of the powered wall
is \(e_0=O(n/L_0^2)\). On depth \(a_0\) jets its rank is
\(\binom{(a_0-e_0)_++g-1}{g}\), by the nonzero initial form
in the polynomial graded ring. A unit minor gives the same
lower bound times duration locally. Thus relative loss and
normalized pole vanish on increasing \(L_0\) at each fixed
approximation. Complete the target packets, lift the completing
packets with the wall kernel, and use the two endpoint
identities of \cite[Lemma~6.3]{ChandlerGL}. This gives
surjectivity on each graded vertical packet, with the same
prefix. Horizontally choose the difference section nonzero
on the whole finite offset table, so multiplication is a
unit on the corresponding jets. All these arrows commute
with the label projection on the disjoint trial axes.
Consequently the limiting integral arrow \(u\) takes each
rectangle onto the corresponding rectangle with the same
mask. Finite joins map onto finite joins. For the full joins
take the union of two finite lists approximating the two
ends and use rank contraction of image.

Thus \(uH=H'\) for the given part. When its old cost is
finite, apply the integral image inequality of
\cite[(5.3)]{OAIRH} to the saturated source. It gives
\[
 \deg\operatorname{sat}H'\ge
 \deg\operatorname{sat}H-\deg\ker(u|_{\operatorname{sat}H})
 \ge\deg\operatorname{sat}H .
\]
The second inequality uses nonpositivity on dual subobjects.
After normalization the only loss is the old to new whole
ambient rank ratio. The finite sublists were used for image
rank alone.

\emph{Tracking the constants.}
Order the embeddings with \(\nu\) last. At each stage \(i\)
use the endpoints on \cite[p.~138]{ChandlerGL}, with
\(s=1/(100gd)\), \(T_0=40(1+g)d A_*/N_0\),
\(W/U_*\ge100/s\). The processed vertical scales end at
\(W_i=W(1+4(g-i)s)\), the others at \(U_i=U_*(1-4is)\),
and the horizontal scales at \(A_i=A_*(1+(g-i)/d)\).
Work to relative error \(s/10\) on the passive targets.
For the norm-one change use \(x^g/N_{E/\Q}(x)\)
with \(x\) chosen by approximation also close to one at
each prescribed good prime. The squares \(Q_\tau\) of the
real values then have product one. At the last stage all
\(Q_\tau=1\). The gaps \(4s\) vertically and at least
\(A_*/(2d)\) horizontally permit the preceding bridges
on the same physical lines.

In the active coordinate choose \(Q_i b\) near \(T_0\),
\(Q_i a\) near \(W_i\), \(Q_i c\) near \(A_i\),
\(\delta=c/(4d)\), taking the final \(a=W,c=A_*\)
exactly. Since \(N_0 b>(4d+1)c\), the strict condition
of Lemma~\ref{sc:calibration} holds. Round
\((Q_i a-Q_i b)/(U_i-Q_i b)\) to the nearest integer
\(n\) and set \(\beta=(a-b)/n\). Then \(n>40/s\),
\(Q_i(b+\beta)\) is within relative \(s/10\) of \(U_i\),
and \(b/\beta<1/(20d)\), using \(T_0/U_*=1/(25d)\).
The cost multiplier for all \(d\) pairs is at most
\[
 A_i'=\left((1+b/\beta)(1+\delta/c)\right)^d
       \le(1+1/(2d))^d.
\]
Write \(B_i'\) for the bridge rank ratio into stage \(i\)
from the preceding end, starting at the scalar raw widths.
Each pair contributes the product of the \(2g\) physical
ratios since the \(Q_\tau\) cancel. Each ratio is at most
\(1+2/d\), so \(B_i'\le(1+2/d)^{2gd}\).

Keep the same \(D_t\) through all preliminary stages.
Let \(C_{i,t}^{-},C_{i,t}^{+}\) denote its costs at the
start and end of stage \(i<g\), and put
\(C_{0,t}^+=C^{\rm raw}_t(U_*,C_*)\). The bridge, retention
under replacement and calibration give successively
\[
 C_{i,t}^{-}\le B_i'C_{i-1,t}^{+},\qquad
 C_{i,t}^{+}\le A_i'C_{i,t}^{-},\qquad
 C_{g,t}^{-}\le B_g'C_{g-1,t}^{+}.
\]
At the last start the zero-centred joins have the original
labels, positions and offsets. The complementary masks
exhaust the row, so by \eqref{sc:cost}
\[
 C_{g,\Omega}^-\le\sum_t C_{g,t}^-
 \le B_g'\prod_{i<g}(A_i'B_i')\sum_t C_{0,t}^+ .
\]
The final alignment uses the original directions
\eqref{sc:gram} on \(\Omega\), with its original four
references per pair. Lemma~\ref{sc:retain} retained exactly
its profile data. Thus the same calibration on \(\Omega\)
costs \(A_g'\). Only now use the translated comparison of
\cite[\S8.5]{ChandlerGL}. Fix one return integer \(m\)
with \(\sum_i a_i t_i^2\le4m\eta_{\rm ret}\) on the
finite list of centres and use its pencils for every row and
width. Its pole contributes at most
\(\eta_{\rm ret}\varrho_+\) once per join. Since
\(\prod_{i\le g} A_i' B_i'\le\exp(g/2+4g^2)\), this proves
\eqref{sc:width-cost}. The only sum over the partition is
the displayed sum at the last start. For \(g=1\) one may
use the unsplit row from the outset.

Finally include the same finitely many parts and bridges
in every entry of the countable preparation of
\cite[pp.~138--139]{ChandlerGL}. Finish the preliminary
stages of each entry before the final alignment, carrying
all earlier bounds by Lemma~\ref{sc:retain}. Retain the
original positive reference family in every strong extension.
On finite rectangle diagrams the old identifications tensor
by neutral rank-one factors, preserving rank approximation
errors uniformly. Thus the fixed cuts and maps survive the
trimmed limit, and relaxation increases kernel degrees at
unchanged ambient degree. The stored quotient bounds pass
pointwise on the common full-measure threshold set. The
interpolation argument of Lemma~\ref{sc:retain} recovers the
final profiles there before the one last alignment. This
also justifies integrating the original raw majorants.
\end{proof}

\section{Degree-one crossings, higher-dimensional support, and Galois descent}\label{sec:descent-fusion}

We now convert the marked directions produced on the compact group $\mathcal{K}$ (Appendix~\ref{sec:directions}) into points of $A(P)$ whose projections yield at least $r_{\nu,\chi}$ independent $\chi$-isotypic vectors after complexification, establishing the lower bound
\begin{equation}\label{eq:lower-goal}
  \dim_\C \bigl((A(P)\otimes_\Z\Q)\otimes_{E,\nu}\C\bigr)^\chi \ge r_{\nu,\chi}
\end{equation}
for every real embedding $\nu : E \hookrightarrow \R$ and every $\chi \in \widehat{H}$ (in both Case~(A) and Case~(B), with $H = \{1\}$ for the untwisted field case and $A^\chi/B$ for real characters $\chi^2 = 1$). This fuses the degree-one placewise crossing and Galois descent engine of \cite[\S4]{GoelCM} with the higher-dimensional ($g = \dim A$) pencil support and bounded division machinery of \cite[\S9]{ChandlerGL}.

\subsection{Data, row masks, and placewise crossings}\label{subsec:row-crossings}

Keep the notation of Section~\ref{sec:analytic}: $A/B$ has dimension $g \ge 1$ with self-adjoint real multiplication by $E$ ($[E:\Q] = g$, $\mathcal{O} = E \cap \End_B(A)$) and fixed real embedding $\nu : E \hookrightarrow \R$; $P/B$ is cyclic with group $H$, $h = |H|$, $n = [B:\Q]$, $D = nh$; and $\chi \in \widehat{H}$ is a nonreal character (in the field case $(A, Y)$, set $B = P = Y$, $H = \{1\}$, $h = 1$, $D = d_Y$, $\chi = 1$). Fix a symmetric rigidified very ample line bundle $\Theta$ on $A$ over $B$ whose polarization induces the positive Rosati involution fixing $E$ pointwise, and let $\mathcal{L} = a_2 \Theta$ be a fixed high symmetric power equipped with canonical metrics and $g + 1$ $B$-rational global sections $X_0, \dots, X_g \in H^0(A, \mathcal{L})$ without common zeros such that only $X_0$ is nonzero at $0_A$ (obtained by a general projection and linear coordinate change over $B$).

Taking the enlarged normal closure $L = N$ over $\Q$ of Appendices~\ref{sec:directions}--\ref{sec:prelim-charts} (containing the auxiliary extension $L_{\mathrm{aux}}$) used for the $g - 1$ preliminary untranslated chart changes (Appendix~\ref{sec:prelim-charts}), let $\mathcal{K}$ be the compact phase group with stabilizer $J = \operatorname{Stab}_{\mathcal{K}}(o)$ of the distinguished embedding $o : B \hookrightarrow \overline{\Q}$, $\pi : J \to H$ the restriction of the finite label to $P$ with kernel $J_0$, and $\gamma_\nu : J \to \mathrm{Sp}(1)$ the unit-quaternion coordinate at $(o, \nu)$. Define the arithmetic row masks
\[
  \Omega_a = \{k \in J : \pi(k) = a^{-1}\}, \qquad \operatorname{Haar}_{\mathcal{K}}(\Omega_a) = 1/D \qquad (a \in H).
\]
From Appendices~\ref{sec:directions}--\ref{sec:prelim-charts}, on a single common marked restriction family (retaining the $E$-action and the $g - 1$ preliminary zero-centre chart changes on the auxiliary subcolors), we have $r = r_{\nu,\chi}$ vertical directions $\xi_1, \dots, \xi_r$ on the auxiliary curve $E_{\mathrm{aux}} : y^2 = x^3 - x$ and horizontal marks $\zeta_{i,a} = \xi_i a^{-1}$ ($1 \le i \le r$, $a \in H$) satisfying the Gram identity
\begin{equation}\label{eq:rm-gram}
  \langle \zeta_{i,a}, \zeta_{j,b} \rangle = \delta_{ij} \Re\chi(a^{-1} b),
  \qquad e^{x/2}\langle \xi_i k, e_\alpha \zeta_{i,a} \rangle = e^{x/2}\langle \gamma_\nu(k), e_\alpha \rangle \quad (k \in \Omega_a),
\end{equation}
where $e_1, \dots, e_4$ are the standard quaternion units. For $g > 1$, the preliminary width changes of Appendix~\ref{sec:prelim-charts} have already shifted the background matrices at the $g - 1$ non-visible embeddings $\tau \ne \nu$ of $E$ at a fixed total cost bounded independently of the experiment, leaving the target visible embedding $\nu$ with the exact projected packet costs on each $\Omega_a$.

\begin{lemma}\label{lem:rm-row-crossing}
On each mask $\Omega_a$ ($a \in H$), the projected packet and width-cost comparisons of \cite[\S8]{ChandlerGL} and \cite[Lemma~4.1]{GoelCM} hold with mass $m = t\ell/D$ for a box of physical thickness $t$ and logarithmic length $\ell$, with common vertical positions across all rows on a given axis $i$. At every good rational prime $q$ and every unramified degree-one place $w \mid q$ of $B$ with arithmetic Frobenius $\sigma_w \in H$, the downward crossing on the $w$-summand sends high row $a$ to low row $\sigma_w a$, with both horizontal lists available as spectators.
\end{lemma}

\begin{proof}
The proof of \cite[Lemma~4.1]{GoelCM} uses only the union-of-labels structure of $\Omega_a \subset J$, the maximal-rank rule on $\mathcal{K}$, the unrefined calibration identity on $J$ (supplied here by \eqref{eq:rm-gram} and the $\nu$-component calibration of \cite[\S8.5]{ChandlerGL}), and the commuting pencil matrices over $B$. Since $w$ has absolute degree one over $q$, a finer place $v \mid w$ in the normal closure $L$ has arithmetic $q$-Frobenius $f_v$ fixing $B$ pointwise and restricting to $\sigma_w$ on $P$. On arithmetic labels the downward step is $g \mapsto f_v g$, pulling back the low projector for $(\sigma_w a)^{-1}$ to the high projector for $a^{-1} = (\sigma_w a)^{-1}\sigma_w$ while keeping the evaluation place $w$ and the $E$-action fixed. The $g - 1$ preliminary chart changes on the auxiliary subcolors leave the target horizontal lists on $\Omega_a$ passive.
\end{proof}

\subsection{Common first-prime return and placewise second-prime bracket}\label{subsec:placewise-rm}

Here \(k\) denotes the divisible literal scale called \(K\) in
\cite[\S9]{ChandlerGL}. Write \(L_b(c_i)\) for the dual bundle
of physical width \(b\) on all embeddings with centre
\(c_i\zeta_{i,a}\) at the visible embedding on row \(a\).
For a point \(Q\) let \(J_Q(t)\) denote the packet of dual jets of
orders below \(kt\) in the indicated width. Use inside limits or
strict slack for the rounding of orders. Put \(\kappa=\chi(A,\Theta)\)
(the Euler characteristic) and
\(\Phi(x)=x^g/(g!\kappa)\). In the range of jet separation the
rank fraction of \(J_Q(xb)\) is \(\Phi(x)\), since the leading
ranks in units \(k^g\) are \((xb)^g/g!\) and \(\kappa b^g\).
Relative gap through a duration is length outside the given packet
divided by duration times rank, including the local weight on a
specified summand.

Choose the two transverse fibres through zero of
\cite[\S9.9]{ChandlerGL}, otherwise disjoint, using \(a_0\Theta\).
Use all \(l_0\) coordinates \(Y_0,\ldots,Y_{l_0-1}\) of a
\(B\)-rational closed embedding by \(a_1\Theta\), distinct in
purpose from the projection by \(a_2\Theta\). These choices exist
by very ampleness, Bertini and density of rational parameters
over the infinite field \(B\). All choices and the corresponding
finite prime exclusions are made before taking returns.

\begin{remark}[Step-by-step adaptation of {\cite[\S\S9.9--9.16]{ChandlerGL}} over the number field $B$]\label{rem:gl2-sec9-B}
Propositions~\ref{prop:rm-placewise-return} and~\ref{prop:rm-lower-bound}
import the higher-dimensional ($g = \dim A$) geometric engine of
\cite[\S\S9.9--9.16, pp.~157--171]{ChandlerGL} (originally stated over $\Q$)
to our $B$-rational abelian variety $A/B$ ($n = [B:\Q]$, $h = |H|$,
$D = nh$) and cyclic Galois extension $P/B$. For completeness, we record
the exact $B$-version of each subsection \S\S9.9--9.16 in order:
\begin{enumerate}[label=\textup{(\S9.\arabic*)},start=9]
\item \emph{Filling two fibres (\cite[\S9.9, pp.~157--159]{ChandlerGL}).}
By very ampleness, Bertini, and Zariski density of $B$-rational
parameters, choose the two transverse intersections $\Sigma_1, \Sigma_2 \subset A$
of $g$ divisors of $a_0 \Theta$ containing $0_A$ and otherwise disjoint,
together with the finite list of divisors $D'$ of $a_0 \Theta$ whose
paired translates $G_{D'}(y) = \prod_{P \in \Sigma'} d_{D'}(y+P) d_{D'}(y-P)$
have no common zero, all defined over $B$. Enlarge the excluded prime set
to cover bad reduction of $\Sigma_1, \Sigma_2, D'$ and their Koszul/Rees
resolutions. At a first-return prime $p$ split completely in $N$, every
place $w \mid p$ of $B$ has residue field $\F_p$ and local length
multiplier $1/n$ (summing to $1$ over the $n$ places $w \mid p$), so the
scored lattices $H_w(s)$, difference shortenings $s_i(x-y)^{ke/a_0}$,
Koszul removal of $h_j^{(g+1)m'}$, and two-fibre intersection yield
\eqref{eq:rm-fill} (\cite[(9.7)]{ChandlerGL}) on each mark $(i,a)$.

\item \emph{Comparison of the local tests (\cite[\S9.10, pp.~159--162]{ChandlerGL}).}
Fix a $B$-rational closed embedding by $a_1 \Theta$ with $l_0$ coordinates
$Y_0, \dots, Y_{l_0-1}$ and a general $B$-rational \'etale fibre $\Gamma$
of a $B$-rational projection by $2m_0 \Theta$. Because all sections and
projections are defined over $B$, at every good absolute degree-one place
$w \mid q$ of $B$ we have $\kappa(w) = \F_q$, so reduction modulo $w$
preserves Frobenius additivity on coefficients: the uniform replacement
\cite[Proposition~D.3]{ChenRM} runs over $A_B$ with its fixed Euler
characteristic $\kappa = \chi(A, \Theta)$, and the thick diagonal Rees
resolution, ideal containment $[G, H^q]_{il} \in I_{\mathrm{vert}} + I_{\mathrm{high}}^q + (q)$,
three-minor identity, and Koszul removal of $G_{r'}^{c_* N k}$ (using
$l_0 a_1 c_* < 1$) hold verbatim on each $w$-summand and every refinement
of $w$.

\item \emph{A common cut on the two slots (\cite[\S9.11, pp.~162--164]{ChandlerGL}).}
On the full tape, each row mask $\Omega_a$ has mass $1/D$, and the
uncentred cone cost bound $O_{\ell,t,\delta,A}(b)$ uses a $B$-rational
projection by $m_* \Theta$ composed with $r'$-th powers, gaining only the
fixed finite factor of Proposition~\ref{sc:width} and the fixed mask cost
$D$. Requiring whole-interval local error $\omega \le \alpha\tau_0^2/(10n)$
ensures that after restriction to a single degree-one place $w \mid q$
(weight $1/n$ by \cite[Corollary~5.55, (5.21)]{OAIRH}) the error is at
most $\alpha\tau_0^2/10$ in $w$-units, while every saturated rank term
scales identically by $1/n$, giving the placewise bracket bound
\eqref{eq:rm-place-bracket} with loss at most $\lambda_0$ on
$T_N(\sigma_w a) \otimes T_{qN}(a)$.

\item \emph{A test over the prime field (\cite[\S9.12, pp.~164--166]{ChandlerGL}).}
The cuts $S_b = T_b \cap H_b(4\beta b)$ ($|S_b| \ge \tfrac{7}{16}|T_b|$)
and wide cuts $B_{M_0}$ ($M_0 < m \le 2M_0$) are constructed on each mark
using the $2g$ $B$-rational sections cutting $\Sigma_1, \Sigma_2$ in
$x - z$ and the Rees resolution of $\Sigma_1 \cup \Sigma_2$ over $B$,
giving $S_b \otimes B_{M_0} \subset J_{x=z}(e_b)$ (\cite[(9.14)]{ChandlerGL}).
For any two $B$-linear combinations $P'_0, P'_1$ of $Y_0, \dots, Y_{l_0-1}$
with nonconstant ratio (scaled integrally in $\mathcal{O}_B$), at any
good absolute degree-one place $w \mid q$ of $B$ split in $P/B$ we have
$\kappa(w) = \F_q$, so $f' = [P'(x), P'(y')^q]$ reduces modulo $w$ to an
$\F_q$-linear combination of the $l_0^2$ coordinate minors; resolving
$I(x=z)^{k e_N}$ and $I(y'=z)^{k e_{qN}}$ over $\mathcal{O}_{B,w}$ and
tensoring with the divisor complex of $(f')^{(l_0^2 c_* + t)Nk}$ on the
geometrically integral fibre $A_{\kappa(w)}$ gives the $0.98$ kernel
fraction for $\Phi_q(P'(z))^{Nk/10}$ (\cite[(9.15)]{ChandlerGL}) on each
$w$-summand.

\item \emph{Support on a point (\cite[\S9.13, pp.~166--168]{ChandlerGL}).}
Using rational primes $q$ split completely in $N$ (so every $w \mid q$ of
$B$ has degree one and splits in $P/B$, hence the $0.98$ bound holds on
the whole interval over $q$, with $\sum (\log q)/q = \infty$ by
Chebotarev), form the integral binary form $F' \in \Z[u,v]$ of degree $H$
in $(\Phi_q^{r_q}, q^{r_q})$; the archimedean allowance $C_{P'}$ of
shortening by $F'(P')^{k/(a_1 H)}$ takes the maximum of the sup norms of
$P'_0, P'_1$ over all embeddings $B \hookrightarrow \C$, remaining
independent of $M_0$. Choosing $g$ $B$-rational pencils $P'_1, \dots, P'_g$
successively linearly independent on each positive-dimensional component
gives a finite reduced intersection $Z = \bigcap_{j=1}^g \{F'_j(P'_j) = 0\}_{\mathrm{red}}$,
and over the fixed finite extension defining $Z$ the $g$-axis Koszul
resolution on the small diagonal, two transverse complete intersections
containing $Z$, and $g$ parameter shortenings at a surviving point
$Q_{i,a} \in A(\overline{B})$ yield \eqref{eq:rm-onepoint}
(\cite[(9.17)]{ChandlerGL}).

\item \emph{The Galois action on the points (\cite[\S9.14, p.~168]{ChandlerGL}).}
Replaced over $B$ by the explicit field-of-definition and equivariance
arguments in Proposition~\ref{prop:rm-lower-bound}: testing the
prime-field multiplier $\alpha^q - \alpha$ at degree-one places $w \mid q$
of $B$ split in $P/B$ gives $0.98 d\,\pi_1(P;x) \le \pi_1(P(\alpha);x) + O(1)$,
forcing $d = 1$ and $Q_{i,a} \in A(P)$; testing the coordinate minors
\eqref{eq:rm-place-bracket} at degree-one places $w \mid q$ with
$\sigma_w = a^{-1}$ forces $Q_{i,a} = a Q_{i,1}$.

\item \emph{Division on the fixed variety (\cite[\S9.15, pp.~168--169]{ChandlerGL}).}
Using the $g + 1$ $B$-rational global sections $X_0, \dots, X_g \in H^0(A, a_2 \Theta)$
without common zeros (only $X_0(0_A) \ne 0$), the finite flat projection
$\pi \colon A \to \mathbb{P}^g_B$, the bundle injection
$\pi_*\mathcal{O}_A \hookrightarrow \mathcal{O}_{\mathbb{P}^g_B}(j)^{b''}$,
and the monic homogeneous Gr\"obner basis $A_r$ of the graded
$B[Z_0, \dots, Z_g]$-submodule $\bigoplus_{u \ge 0} H^0(A, \mathcal{L}^u)$
are all defined over $B$. The integral norm bounds hold outside a fixed
finite set of places of $B$, while at the finitely many bad finite places
and all archimedean places $v \mid \infty$ of $B$ we take the maximum of
the polydisc/Cauchy/Gr\"obner constants $C_v$ over all embeddings
$B \hookrightarrow \C$ (and bad places). Clearing the resulting $O(N)$
finite log excesses at the fixed finite set of underlying rational primes
by a single rational integer $d_N$ with $\log d_N = O(N)$ yields the
$B$-version of \cite[(9.18)]{ChandlerGL}:
$d_N W' = \sum_{j=0}^g H_j X_j^N$ with finite norms $\le 1$ and
archimedean log norm $O(N)$ at every embedding of $B$.

\item \emph{Lifting a relation and estimating its energy (\cite[\S9.16, pp.~169--171]{ChandlerGL}).}
For a nonzero relation $v \in \mathcal{O}^{s_0}$ with
$\sum_{i,a} v_{i,a} Q_{i,a} = 0$ on $A(P)$, the linear map
$s(z) = \sum_{i,a} v_{i,a} z_{i,a} \colon A^{s_0} \to A$ is defined over
$B$ (since $\mathcal{O} \subseteq \End_B(A)$). Both the generic inverse
$A$ (shortenings $X_j(s)^{h_{\mathrm{rel}} k}$) and the integral-quotient
subbundle embedding $M$ (pairs
$X_i([D_*]f_* s)^{l h_{\mathrm{rel}}} X_j([D_*]b_* s)^{l h_{\mathrm{rel}}}$)
are formed using the $B$-rational sections $X_0, \dots, X_g$, and the
$B$-version of \cite[(9.18)]{ChandlerGL} is applied to $W_{ij}(t')$ on
$A/B$ \emph{prior} to pullback along $s$. Since pulling back metrics
along $s$ does not increase archimedean norms at any embedding of $B$,
the resulting matrix $H'$ satisfies $H' A = M(d_N \mathrm{id})$ with
archimedean allowance $C h_{\mathrm{rel}}$ independent of $v$, producing
the generically injective map $B' \to L[Q + S](C h_{\mathrm{rel}})$
(\cite[(9.20)]{ChandlerGL}) and hence \eqref{eq:rm-relation-bound}.
\end{enumerate}
\end{remark}

\begin{proposition}\label{prop:rm-placewise-return}
For any sufficiently small fixed rational \(\delta>0\), there are
a common \(W>0\) and first returns at good primes \(p\) split
completely in \(L\), with rates \(R_*\to\infty\) and integer
centres \(c_i\) common to the rows of each direction, such that
\[
 \min_i c_i^2/R_*\longrightarrow\infty .
\]
Every \(L_W(c_i)\) has a positive-rank cut of slope at least
\(-o(R_*W)\) with relative gap \(o(1)\) to \(J_0(\delta W)\)
through \(R_*W\) at \(p\).

For a sufficiently small fixed bracket constant \(c_*>0\) and
prescribed common loss \(\lambda_0>0\), take the parameters in
the order specified below. For every sufficiently late such
return with sufficiently small initial \(\delta\), there are cuts
\(T_b\) on each mark at all large integer widths \(b\) with
\begin{equation}\label{eq:rm-fill}
\begin{gathered}
 \frac{|T_b|}{|L_b(c_i)|}\ge\tau_0=\tfrac12\Phi(\beta/a_0),
 \qquad\frac{-\deg T_b}{|T_b|}\le\epsilon R_* b,\\
 \operatorname{gap}_{p}(T_b,J_0(2\beta b/a_0))
      \le\epsilon\quad\text{through } bD_1,\qquad D_1=\beta R_*/4 .
\end{gathered}
\end{equation}
For each large fixed integer \(N\) there is \(\rho>0\) such
that for all sufficiently large primes \(q\), separately at
each absolute degree-one \(w\mid q\) of \(B\), the product of
\(T_N\) in row \(\sigma_w a\) and \(T_{qN}\) in row \(a\)
on one direction has relative gap at most \(\lambda_0\) through
\(\rho\log q\) to the common kernel of the shortenings
\begin{equation}\label{eq:rm-place-bracket}
    (Y_j(x)Y_l(y)^q-Y_l(x)Y_j(y)^q)^{c_*Nk}
           \qquad(0\le j,l<l_0).
\end{equation}
Here \(x,y\) are the low and high variables respectively.
\end{proposition}

\begin{proof}
Use \cite[\S\S9.1--9.11]{ChandlerGL}, with the following
changes for the rows and the local summands. At a crossing prime
\(q\) let \(d_q(f)\) count the degree-one places with \(\sigma_w=f\).
Their cumulative count is asymptotic to \(\operatorname{Li}(X)/h\)
through \(q\le X\) by Chebotarev for \(P/B\), since higher degrees
contribute \(O_B(\sqrt X)\). At each such place the length
multiplier is \(1/n\) by \cite[Cor.~5.55, (5.21)]{OAIRH}. Hence
for low and high bands of respective log lengths \(\ell_1>\ell_2\),
endpoints \(v_j^+=e^{\ell_j}v_j\) and thicknesses \(t_1>t_2\),
partial summation gives
\[
 (t_1-t_2)\!\!\sum_{v_2^+/v_1^+\le q\le v_2/v_1}
       \frac{d_q(f)\log q}{nq}
 \longrightarrow (t_1-t_2)(\ell_1-\ell_2)/D
 \quad(v_2/v_1\longrightarrow\infty).
\]
These are disjoint summands, including when several places lie
over one \(q\). With \(f=a^{-1}\) the low receiving row is
\(1\) for each high row \(a\). This gives the common receiver
of \cite[\S9.4]{ChandlerGL} by the single-receiver argument of
\cite[Prop.~4.2]{GoelCM}. The mask mass is \(1/D\).
All widths in the slot cost comparison have the additional fixed
factor of Proposition~\ref{sc:width} at most. The raw estimate
per part, including the empty-list term, retains the same
small-order bound after the fixed finite sum. At the first
prime all conjugates and their prescribed ordinary equations
have split reductions. For the horizontal grid of
\cite[\S9.1, pp.~142--143]{ChandlerGL}, although the special
fibres $A_{\kappa(w)}$ at different places $w \mid p$ of $B$
need not coincide, at each $w \mid p$ (with
$\kappa(w) = \F_p$) we select the local Taylor pivot list of
the common cardinality $\kappa(n_0 - b)^g$ (writing $n_0$ for the
bundle degree called $n$ in \cite[\S9.1]{ChandlerGL}, using it across all
sheets and $\mathrm{Pic}^0$-twists at $w$) and lift the
row-selector functionals simultaneously modulo $p$ in
$\mathcal{O}_B$ by the Chinese Remainder Theorem. Each global
row combines at most $[B:\Q]$ coefficients of the permitted
jet depth; since $p$ is fixed before the literal scale $k$
increases, this adds $O_B(1 + \log p)/k$ to the normalized
logarithmic allowance while keeping the selected minor a unit
at every $w \mid p$ and on every thickening, preserving the
row spaces, equal sizes, jet containment, and directness used
in \cite[\S\S9.1--9.7]{ChandlerGL}. The two-grid comparison, collision and
joint shortening of \cite[\S\S9.1--9.7]{ChandlerGL} give the
first assertion by (9.6) there. Only the rows of one direction
need the same integer. The two-fibre argument on each mark
gives exactly (9.7) there, namely \eqref{eq:rm-fill}.

We give the parameter choices to specify the uniformity in the
second comparison. Take \(0<\lambda_0<10^{-3}\), shrinking it
if needed, and \(c_*,\xi,t>0\) small in terms of the fixed
geometry as in \cite[\S\S9.10--9.12]{ChandlerGL}, with
\[
 t<c_*/12,\quad l_0a_1c_*<1,\quad
 l_0^2c_*+2\xi+2t<1/10,\qquad a_1(l_0^2c_*+t)<1/4 .
\]
Here \(\xi\) is small enough also for the two transverse lists
and residual twist bounds in \S\S9.12--9.14 there.
Set \(v=\Phi(t)\). Choose \(\gamma>0\) small compared with
\(\lambda_0/l_0^2\), then \(0<\delta'<1/20\) so small that
\[
 \Phi((1-\delta')t)\ge(1-\gamma)v,\qquad
 \frac{1+\gamma}{1-\gamma}\Phi((1+5\delta')t)\le(1+5\gamma)v .
\]
Take \(\beta\) sufficiently small after \(\xi\) with
\(2\beta/a_0<\delta't/4\). Choose
\(0<\alpha<\gamma^2v/100\), local errors below
\(\alpha\tau_0^2/(10n)\) in whole-interval units so that even
after restriction they are at most \(\alpha\tau_0^2/10\)
in the units of a single degree-one place, and
\(\epsilon(1+4/\beta)<\min(\alpha/100,\beta/4)\).
All these choices precede the accuracy required of the first
return, as in \S9.9 there. Take small log bandwidth \(\ell\)
as in \S9.11 there with \(e^\ell-1<\alpha\tau_0/100\).
After \(p\), take slot thickness \(h'<\ell\) small with
\(h'\log p<1/4\), using \((1-\gamma)h'\) on the high row,
and take \(0<\rho<\min(t,\gamma h')\).

In the local cone comparisons of \S9.10 there, at a matched
pair the low point is the Frobenius image of the high point.
The coordinate sections are defined over \(B\) and hence
their coefficients reduce over \(\F_q\) on \(w\). Thus each
low-high minor lies in the sum of the low point ideal, the
\(q\)-th power of the high point ideal and \((q)\) in local
frames. This is on the matching rectangles, before passing to
the common kernel. The three-minor identity and Koszul removal
on p.~162 there use all coordinates and the strict margin
\(l_0a_1c_*<1\). They apply on every refinement of \(w\).

For the passage to \S9.11 there fix the low arrow modulo the
common receiver before choosing \(q\). Its excess length is
bounded by \(2ND_1\) times low slot rank on the whole interval
and hence on each part. Dividing by the local duration times
rank gives an error at most \(2nND_1/(\rho\log q)<\gamma v\)
eventually. All terms given by ranks of saturated reductions
acquire the same factor \(1/n\) on \(w\). In the units on
p.~164 there the ambient preimage has fraction at most
\((1+5\gamma)v\). It meets the low and crossed high cones in
fractions at least \((1-2\gamma)v\) and
\((1-\gamma)(1-2\gamma)v-\gamma v\), respectively, using
(9.11)--(9.13) there. After the second local test and cancellation
of the common vertical factor the relative gap per minor is at most
\[
      1-\frac{(1-11\gamma)v-\alpha/10}{(1+5\gamma)v}.
\]
Our choices make the sum over all \(l_0^2\) minors smaller
than \(\lambda_0\). This proves the second assertion.
\end{proof}

\subsection{Higher-dimensional geometric support, Galois descent, and the relation bound}\label{subsec:higher-dim-descent}

\begin{proposition}\label{prop:rm-lower-bound}
In both cases, for every \(\chi\in\widehat H\) and every
\(\nu:E\hookrightarrow\R\),
\[
 \dim_\C ((A(P)\otimes_\Z\Q)\otimes_{E,\nu}\C)^\chi\ge r_{\nu,\chi}.
\]
\end{proposition}

\begin{proof}
For a real character replace \(A\) by \(A^\chi\) over \(B\)
and use the field case by the twisting identification. This
includes the trivial character. Set \(r=r_{\nu,\chi}>0\), the
other case being immediate. Use \(s_0=rh\) marks in the nonreal
case and \(s_0=r\) in the field case. Choose the parameters
as in Proposition~\ref{prop:rm-placewise-return} and take a
sufficiently late first return, with \(\mu_{i,a}=c_i\zeta_{i,a}\).

\paragraph{Geometric support.}
Set \(e_b=\xi b\). On each mark take the cuts of
\cite[\S9.12, (9.14)]{ChandlerGL}. For clarity, if \(H_b(u)\)
is the prefix of the origin-modified lattice at slope at least
\(-D_1u\), the modified mean slope on \(T_b\) is at least
\(-(2\beta+\epsilon+4\epsilon/\beta)D_1 b\) by
\eqref{eq:rm-fill}. Thus
\(S_b=T_b\cap H_b(4\beta b)\) has rank at least
\(7|T_b|/16\). On \(S_N\otimes S_{qN}\) the common bracket
loss is therefore less than \(0.009\). For each large \(M_0\)
the minimizing-prefix construction on p.~165 there gives a
nonzero wide cut \(B_{M_0}\) in width \(M_0<m\le2M_0\) of
slope at least \(-R_*m\). For each fixed large \(b\) and then
all sufficiently large \(M_0\), \(S_b\otimes B_{M_0}\)
lies in the difference packet of depth \(e_b\). The same holds
on reduction and after successive physical shortenings in the
wide variable as long as its width is at least \(m/2\).
This is an inclusion from two powered transverse lists, not a
minimum slope assertion on \(S_b\).

Fix \(N\) large and common to the marks, then \(\rho\) as in the
proposition. At a degree-one \(w\) split in \(P/B\), use the
same row twice. For any fixed two \(B\)-linear combinations
\(P_0',P_1'\) of the embedding coordinates with nonconstant
ratio, put \(\Phi_q(P')=P_0'(P_1')^q-P_1'(P_0')^q\).
At all large such primes the shortening by
\(\Phi_q(P'(z))^{Nk/10}\) has kernel fraction at least \(0.98\)
on the wide cut and on its indicated nonzero saturated images
through \(\rho\log q\), for large \(M_0\) after \(q\).
Indeed, modulo \(q\) the corresponding two-variable minor is a
linear combination of the \(l_0^2\) coordinate minors. At
truncation \(\lceil\rho k\rceil\) its power
\((l_0^2c_*+t)Nk\) kills their common kernel. The difference
ideals for \(x=z,y=z\) cost respectively \(ke_N\) and
\(ke_{qN}/q\) in the power count, leaving room since
\(l_0^2c_*+2\xi+2t<1/10\). The two independent difference
resolutions and the divisor complex in the proof of
\cite[(9.15), pp.~165--166]{ChandlerGL} apply on each
\(w\)-summand. In particular the divisor on the diagonal is
nonzero off a finite set depending on the pencil, and
\(a_1(l_0^2c_*+t)<1/4\) leaves the required positive narrow
widths. This proves the assertion by cancellation of the
fixed-width factors. The cuts precede the choice of pencil.

For the support argument take rational primes split completely
in \(L\), so the last estimate holds on the whole interval.
Their \(\sum_q(\log q)/q\) diverges by Chebotarev. The binary
form argument of \cite[\S9.13]{ChandlerGL} gives, for a
sufficiently large fixed finite collection of such primes,
a nonzero binary form whose powered shortening has a nonzero
kernel in a width at least \(m/2\) still aligned with \(S_N\).
Indeed on each block of \(a_1 b' N q\) successive steps,
\(b'=\lceil 10N/\rho\rceil\), the sum of the local kernel
fractions is at least \(0.98\). The resulting coefficient
\(0.98\rho/(a_1 b'N)-2/(a_1(b')^2)\) of the prime sum
is positive. The archimedean allowances use the maximum over
the finitely many conjugate pencils over \(B\).

Choose \(g\) such pencils successively, linearly independent
on each remaining positive-dimensional component. This open
condition has \(B\)-rational choices and guarantees proper
intersection regardless of the nonzero binary forms obtained.
Let \(Z\) be the reduction of that finite intersection. On
\(g\) independent wide axes the Koszul resolution on the small
diagonal of p.~167 there applies to the possibly nonreduced
intersection. A fixed power of the ideal of \(Z\) is contained
in the unpowered ideal by nilpotence, so a power linear in \(k\)
suffices for the powered ideal by expansion. Separating the
points and then using the \(g\) powered parameters at a surviving
point gives \cite[(9.17) and p.~168]{ChandlerGL}:
\begin{equation}\label{eq:rm-onepoint}
 S_N\subset J_{Q_{i,a}}(2e_N),\qquad
 B_{M_0}\subset J_{Q_{i,a}}(4e_N),\qquad
 S_b\subset J_{Q_{i,a}}(6e_b)\quad(b\ge N).
\end{equation}
The point is fixed before testing any other prime. The second
inclusion holds for all sufficiently large \(M_0\). The last
uses the same wide cut with its alignment at \(b\).

\paragraph{Field of definition.}
Choose a coordinate \(Y_{j_0}\) nonzero at \(Q_{i,a}\).
For each coordinate \(j\ne j_0\) (omitting the tautological ratio \(j=j_0\)) let
\(\alpha=Y_j(Q_{i,a})/Y_{j_0}(Q_{i,a})\) and \(d=[P(\alpha):P]\).
Exclude ramification, denominators, bad reduction and the index
of the power basis after clearing denominators. Use every large
degree-one place \(w\) of \(B\) split in \(P/B\). At a place
\(v'\mid w'\mid w\) of \(P(\alpha)\) with \(f(v'/w')>1\)
the residue of \(\alpha\) generates the extension of
\(\F_q\), hence \(\alpha^q-\alpha\) is a unit. The corresponding
prime-field multiplier is invertible on the thick point. For
the fixed \(q\) take \(M_0\) sufficiently large to interpolate
the fixed jets even after shortening. Thus the local kernel
there vanishes. The weights are \(f(v'/w')/(hd)\) inside \(w\).
The \(0.98\) estimate therefore forces at least \(0.98hd\)
absolute degree-one places of \(P(\alpha)\) over each such \(w\).
Every absolute degree-one place of \(P\) outside the exclusions
lies above such a \(w\), since \(P/B\) is Galois.
Thus \(0.98d\,\pi_1(P;x)\le\pi_1(P(\alpha);x)+O(1)\),
where both degree-one counts are asymptotic to \(\operatorname{Li}(x)\).
This gives \(d=1\), and the closed embedding gives \(Q_{i,a}\in A(P)\).

\paragraph{Equivariance.}
If \(Q_{i,1}\ne a^{-1}Q_{i,a}\), some coordinate minor separates
these points. At arbitrarily large absolute degree-one places \(w\)
with \(\sigma_w=a^{-1}\) the corresponding minor in
\eqref{eq:rm-place-bracket} is a unit on the product of the two
jets in \eqref{eq:rm-onepoint}, on every refinement of \(w\).
The remaining widths are \((1-a_1c_*)N,(1-a_1c_*)qN\).
Our choice of \(\xi\) permits interpolation at depths
\(2e_N,6e_{qN}\) there. Thus the shortening is injective on the
reduced product of these two \(S\)-cuts, contrary to their
common bracket loss below \(0.009\). This proves
\(Q_{i,a}=a Q_{i,1}\).

\paragraph{Relations.}
Use the finite flat projection by \(X_0,\ldots,X_g\) for
\cite[(9.18), \S9.15]{ChandlerGL}. The monic homogeneous
division works over \(B\), with the maximum of the archimedean
bounds over the embeddings and powers of a fixed finite set of
rational primes to clear the finite excesses. For a nonzero
relation \(v\in\mathcal O^{s_0}\) first clear its torsion.
Put \(V=\sum_{i,a,\tau}|\tau(v_{i,a})|^2\) over the real
embeddings, \(C_0=4(g+1)(g+2)\). For a common large \(M_0\)
the widths are \(M_0<m_{i,a}\le2M_0\) and the depths \(4e_N\)
are fixed. Taking \(h_{\rm rel}=2\lfloor M_0/(4 C_0 a_2 V)\rfloor\)
satisfies \(h_{\rm rel}>4 s_0 e_N\) for sufficiently large \(M_0\) and gives both conditions of (9.19) there by Cauchy--Schwarz at each embedding.
Applying the bounded division \cite[(9.18)]{ChandlerGL} on \(A\) prior to pullback along \(s\), the generic inverse and integral quotient of \S9.16 there
give the slope comparison on the tensor of the wide cuts
\[
 -2s_0 R_* M_0
 \le -\tfrac12 a_2 h_{\rm rel}
       \left\|\sum_{i,a}\nu(v_{i,a})c_i\zeta_{i,a}\right\|^2
       +C h_{\rm rel}
\]
with \(C\) independent of the relation. Taking the width limit
and then using arbitrarily large integral multiples yields
\begin{equation}\label{eq:rm-relation-bound}
 \left\|\sum_{i,a}\nu(v_{i,a})c_i\zeta_{i,a}\right\|^2
 \le 8s_0 C_0 R_* \sum_{i,a,\tau}|\tau(v_{i,a})|^2 .
\end{equation}
Clear denominators and use weak approximation on each coefficient
in an \(E\)-basis of the kernel, approaching the desired real
coordinates at \(\nu\) and zero elsewhere. The resulting bound
on the real kernel has just \(\sum_{i,a}w_{i,a}^2\) on the right
in place of the last sum. The Gram operator on block \(i\)
is \(c_i^2\) in the field case and
\(c_i^2(h/2)(e_\chi+e_{\bar\chi})\) in the nonreal case.
Choose the return so late that \(\min_i c_i^2>8s_0 C_0 R_*\).
The real kernel therefore intersects the indicated isotypic
space trivially. Complexification yields the required
multiplicity. For the quadratic twist return to the original
character by descent over \(P\).
\end{proof}

\vspace{-6pt}
\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\vspace{-6pt}
{\linespread{0.95}\selectfont
}
\end{document}